\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid \pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[margin=1.0in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{tikz}
\colorlet{figaccent}{paperlink}
\colorlet{figguide}{black!55}
\colorlet{figbox}{black!4}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=paperlink,
  citecolor=paperlink,
  urlcolor=paperlink,
  pdftitle={A Proof of Jerrum's Conjecture on Graph Colorings},
  pdfsubject={Rapid Mixing with Two Spare Colors and Counting with None},
  pdfauthor={},linktoc=all,pdfstartview=FitH
}
\usepackage{enumitem}
\setlist[itemize]{leftmargin=1.9em,itemsep=0.22em,topsep=0.32em}
\setlist[enumerate]{leftmargin=2.15em,itemsep=0.22em,topsep=0.32em}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\date{}

\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}
\newtheorem{fieldthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\operatorname{Pr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\av}[1]{\langle #1\rangle}

\newcommand{\calA}{\mathcal{A}}

\newcommand{\calC}{\mathcal{C}}
\newcommand{\Etree}{\mathcal E_{\mathrm{tree}}}
\newcommand{\Eone}{\mathcal E_{\mathrm{one}}}

\newcommand{\repo}{https://github.com/KeShih/proper-coloring-rapid-mixing}
\definecolor{claudecol}{HTML}{D97757}
\newcommand{\toolicon}[2]{%
  \raisebox{-.56ex}{\resizebox{!}{2.65ex}{%
    \begin{tikzpicture}[xscale=.1,yscale=-.1]
      \fill[#1] svg {#2};
    \end{tikzpicture}}}%
}
\newcommand{\openAIicon}{\toolicon{black}{M508.749 317.399C516.777 287.314 508.991 253.884 485.389 230.282C461.788 206.681 428.36 198.895 398.273 206.923C376.231 184.928 343.39 174.956 311.148 183.596C278.906 192.234 255.45 217.292 247.36 247.361C217.291 255.451 192.233 278.91 183.595 311.149C174.957 343.391 184.927 376.232 206.924 398.274C198.896 428.359 206.683 461.789 230.284 485.391C253.885 508.992 287.313 516.779 317.401 508.75C339.442 530.745 372.286 540.717 404.525 532.079C436.767 523.441 460.223 498.384 468.313 468.315C498.383 460.224 523.44 436.766 532.078 404.526C540.716 372.285 530.747 339.443 508.749 317.402V317.399ZM470.899 244.776C486.892 260.77 493.488 282.601 490.687 303.412L415.577 260.046C412.411 258.218 408.509 258.218 405.345 260.046L317.401 310.82V277.526C317.401 275.191 318.652 273.005 320.676 271.837L387.644 233.174C414.178 218.353 448.346 222.223 470.901 244.776H470.899ZM357.837 311.144L398.275 334.491V381.185L357.837 404.532L317.398 381.185V334.491L357.837 311.144ZM264.776 269.693C265.207 239.305 285.644 211.649 316.453 203.393C338.3 197.54 360.505 202.744 377.127 215.573L302.014 258.937C298.848 260.764 296.898 264.144 296.898 267.798V369.346L268.065 352.699C266.043 351.531 264.776 349.353 264.776 347.017V269.691V269.693ZM203.391 316.454C209.244 294.608 224.854 277.978 244.276 269.999V356.73C244.276 360.384 246.226 363.763 249.392 365.591L337.337 416.365L308.503 433.013C306.481 434.181 303.961 434.188 301.939 433.02L234.971 394.357C208.868 378.789 195.138 347.261 203.391 316.454ZM244.775 470.9C228.781 454.906 222.186 433.075 224.986 412.264L300.096 455.63C303.263 457.457 307.164 457.457 310.328 455.63L398.273 404.856V438.149C398.273 440.485 397.022 442.671 394.997 443.839L328.029 482.502C301.495 497.322 267.327 493.452 244.772 470.9H244.775ZM450.897 445.982C450.466 476.371 430.029 504.027 399.22 512.283C377.373 518.136 355.168 512.932 338.547 500.102L413.659 456.738C416.826 454.911 418.775 451.532 418.775 447.877V346.329L447.609 362.977C449.631 364.145 450.897 366.323 450.897 368.659V445.985V445.982ZM512.282 399.221C506.429 421.068 490.819 437.697 471.397 445.676V358.946C471.397 355.292 469.448 351.912 466.281 350.085L378.336 299.311L407.17 282.663C409.192 281.495 411.712 281.487 413.734 282.655L480.702 321.318C506.805 336.887 520.536 368.415 512.282 399.221Z}}
\newcommand{\claudeicon}{\toolicon{claudecol}{M54.375 118.75L56.125 111L58.125 101L59.75 93L61.25 83.125L62.125 79.875L62 79.625L61.375 79.75L53.875 90L42.5 105.375L33.5 114.875L31.375 115.75L27.625 113.875L28 110.375L30.125 107.375L42.5 91.5L50 81.625L54.875 76L54.75 75.25H54.5L21.5 96.75L15.625 97.5L13 95.125L13.375 91.25L14.625 90L24.5 83.125L49.125 69.375L49.5 68.125L49.125 67.5H47.875L43.75 67.25L29.75 66.875L17.625 66.375L5.75 65.75L2.75 65.125L0 61.375L0.25 59.5L2.75 57.875L6.375 58.125L14.25 58.75L26.125 59.5L34.75 60L47.5 61.375H49.5L49.75 60.5L49.125 60L48.625 59.5L36.25 51.25L23 42.5L16 37.375L12.25 34.75L10.375 32.375L9.625 27.125L13 23.375L17.625 23.75L18.75 24L23.375 27.625L33.25 35.25L46.25 44.875L48.125 46.375L49 45.875V45.5L48.125 44.125L41.125 31.375L33.625 18.375L30.25 13L29.375 9.75C29.0417 8.625 28.875 7.375 28.875 6L32.75 0.750006L34.875 0L40.125 0.750006L42.25 2.625L45.5 10L50.625 21.625L58.75 37.375L61.125 42.125L62.375 46.375L62.875 47.75H63.75V47L64.375 38L65.625 27.125L66.875 13.125L67.25 9.125L69.25 4.375L73.125 1.87501L76.125 3.25L78.625 6.875L78.25 9.125L76.875 18.75L73.875 33.875L72 44.125H73.125L74.375 42.75L79.5 36L88.125 25.25L91.875 21L96.375 16.25L99.25 14H104.625L108.5 19.875L106.75 26L101.25 33L96.625 38.875L90 47.75L86 54.875L86.375 55.375H87.25L102.125 52.125L110.25 50.75L119.75 49.125L124.125 51.125L124.625 53.125L122.875 57.375L112.625 59.875L100.625 62.25L82.75 66.5L82.5 66.625L82.75 67L90.75 67.75L94.25 68H102.75L118.5 69.125L122.625 71.875L125 75.125L124.625 77.75L118.25 80.875L109.75 78.875L89.75 74.125L83 72.5H82V73L87.75 78.625L98.125 88L111.25 100.125L111.875 103.125L110.25 105.625L108.5 105.375L97 96.625L92.5 92.75L82.5 84.375H81.875V85.25L84.125 88.625L96.375 107L97 112.625L96.125 114.375L92.875 115.5L89.5 114.875L82.25 104.875L74.875 93.5L68.875 83.375L68.25 83.875L64.625 121.625L63 123.5L59.25 125L56.125 122.625L54.375 118.75Z}}
\newcommand{\geminiicon}{%
  \raisebox{-.56ex}{\resizebox{!}{2.65ex}{\hbox{%
    \pdfliteral{q 10 0 0 10 0 0 cm BI
      /W 128 /H 128 /BPC 8 /CS /RGB /F [/AHx /Fl] ID
...
> EI Q}%
    \rule{0pt}{10bp}\hspace{10bp}}}}%
}

\newcommand{\src}[2]{\href{\repo/blob/main/#1.lean}{#2}}
\newcommand{\Ep}[2]{\src{endpoint/lean/Endpoint/#1}{#2}}
\newcommand{\Sp}[2]{\src{spare-one/SpareOne/#1}{#2}}
\newcommand{\Ze}[2]{\src{zero-spare/NoSpare/#1}{#2}}
\newcommand{\Po}[2]{\src{potts/Potts/#1}{#2}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\mix}{t_{\mathrm{mix}}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\definecolor{apricot}{HTML}{F5C3A8}
\definecolor{lagoon}{HTML}{A1D9D3}
\definecolor{iris}{HTML}{D9D1EF}
\definecolor{slateblue}{HTML}{C6DEEF}
\definecolor{saffron}{HTML}{F7E09F}
\definecolor{graphink}{HTML}{233C42}
\definecolor{rib}{HTML}{82999B}
\definecolor{arcink}{HTML}{357672}
\tikzset{
  site/.style={circle,inner sep=0pt,minimum size=5.9mm,text=graphink,font=\normalsize},
  sitea/.style={site,fill=apricot}, siteb/.style={site,fill=lagoon},
  sitec/.style={site,fill=iris}, sited/.style={site,fill=slateblue},
  sitee/.style={site,fill=saffron},
  rib/.style={draw=rib,line width=.7pt,line cap=round,line join=round},
  transfer/.style={draw=arcink,line width=.72pt,-{Stealth[length=4.7pt,width=3.5pt]}}
}
\usepackage{booktabs}
\usetikzlibrary{arrows.meta,svg.path,calc}
\definecolor{leanink}{HTML}{070000}
\definecolor{leantm}{HTML}{B7B7B7}
\newcommand{\leanwordmark}{%
  \raisebox{-.46ex}{\resizebox{!}{2.48ex}{%
    \begin{tikzpicture}[xscale=.1,yscale=-.1]
      \fill[leanink] svg {M1517.43 741.036V213.551L1408.86 454.997C1408.84 455.039 1408.83 455.083 1408.81 455.125L1274.87 743.167C1273.07 747.025 1269.21 749.498 1264.96 749.509L1260.49 749.52C1256.21 749.53 1252.31 747.042 1250.51 743.153L1117.49 455.15L1003.5 211.702V738.556C1003.5 744.611 998.589 749.52 992.536 749.52H256.961C250.908 749.52 246.001 744.611 246 738.556V159.964C246 153.909 250.907 149 256.961 149C263.014 149 267.921 153.909 267.921 159.964V727.592H981.576V461.464H624.75C618.697 461.464 613.79 456.555 613.79 450.5C613.79 444.445 618.697 439.536 624.75 439.536H981.576V173.411H624.75C618.697 173.411 613.79 168.502 613.79 162.448C613.79 156.393 618.697 151.484 624.75 151.484H992.536L993.328 151.513C997.264 151.797 1000.77 154.185 1002.46 157.797L1134.38 439.536H1391.78L1518.39 157.951C1520.16 154.015 1524.07 151.484 1528.39 151.484H1530.82C1534.15 151.484 1537.29 152.993 1539.37 155.585L1985.08 710.904V159.964C1985.08 153.909 1989.99 149 1996.04 149C2002.09 149 2007 153.909 2007 159.964V739.041C2007 745.096 2002.09 750.005 1996.04 750.005H1993.6C1990.28 750.005 1987.14 748.496 1985.06 745.904L1539.35 190.581V741.036C1539.35 747.091 1534.44 752 1528.39 752C1522.33 752 1517.43 747.091 1517.43 741.036ZM1262.72 717.296L1381.68 461.464H1144.55L1262.72 717.296Z};
      \fill[leantm] svg {M2051.08 163.965V155.091H2092.89V163.965H2077.31V206H2066.67V163.965H2051.08Z};
      \fill[leantm] svg {M2099.78 155.091H2113.05L2127.07 189.295H2127.67L2141.69 155.091H2154.96V206H2144.52V172.864H2144.1L2130.92 205.751H2123.81L2110.64 172.74H2110.22V206H2099.78V155.091Z};
    \end{tikzpicture}}}%
}
\newcommand{\toolmarks}{%
  \small\sffamily
  \hyperref[sec:ai]{\textcolor{black}{%
    \openAIicon\;GPT\hspace{1.65em}%
    \claudeicon\;Claude\hspace{1.65em}%
    \geminiicon\;Gemini}}%
  \hspace{1.25em}{\color{black!24}\rule[-.5ex]{.4pt}{2.5ex}}\hspace{1.25em}%
  \hyperref[sec:lean]{\textcolor{black}{\leanwordmark\hspace{.24em}4}}%
}
\fancypagestyle{opening}{%
  \fancyhf{}%
  \fancyfoot[C]{\toolmarks}%
  \fancyfoot[R]{\small\thepage}%
}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\osc}{osc}
\begin{document}
\begin{center}
{\LARGE\bfseries A Proof of Jerrum's Conjecture on Graph Colorings\par}
\vspace{.32em}
{\large\itshape Rapid Mixing with Two Spare Colors and Counting with None\par}
\vspace{.95em}
{\small\itshape ``The sea advances insensibly in silence\,\ldots\ yet it finally surrounds the resistant substance.''\par}
\vspace{.18em}
{\footnotesize\color{black!78}--- Alexander Grothendieck, \textit{R\'ecoltes et Semailles}, trans.\ Colin McLarty in
  \href{https://www.landsburg.com/grothendieck/mclarty1.pdf\#page=1}{\textit{The Rising Sea}}\par}
\vspace{.85em}
{\small\href{\repo}{\textsc{Lean 4 proofs}\enspace
  {\color{black!40}\textperiodcentered}\enspace
  \texttt{github.com/KeShih/proper-coloring-rapid-mixing}}\par}
\end{center}
\thispagestyle{opening}

\begin{abstract}
\hypersetup{linkcolor=graphink}
\normalsize
\noindent We prove Jerrum's rapid mixing conjecture. On every finite simple graph of maximum degree~$\Delta$, \hyperref[thm:main]{Jerrum's chain and the single-site heat bath} mix in polynomial time for~$q\ge\Delta+2$. If also~$q\ge(1+\varepsilon)\Delta$, \hyperref[thm:at]{entropy factorizes} with a constant depending only on~$\varepsilon$, and both chains mix in time of \hyperref[thm:fast]{order~$n\log n$} on \hyperref[prf:overlap]{every graph}, which is optimal. We give an \hyperref[thm:count]{FPRAS for counting proper colorings} for~$q\ge\Delta$, and for list colorings with~$|L_v|\ge\deg(v)$, with exact detection of zero counts. All bounds are uniform in~$q$ and~$\Delta$.

\medskip
\noindent All results come from one inequality, \textbf{\hyperref[sec:forest]{forest curvature}}. Fix two colors and exchange them on a component of the subgraph they induce. Keeping only the components that are trees still \hyperref[flag:gap]{bounds the variance}. A tree with one vertex is a single-site move.

\medskip
\noindent For list colorings, forest curvature also gives a \hyperref[thm:tree]{tree-flip chain} with spectral gap at least~$1/(2nq)$ when every vertex has one spare color, and \hyperref[prop:list-exchange]{single-site mixing in~$O(n\log n)$ steps} when every vertex has at least two spare colors and a fixed fraction of the palette. For antiferromagnetic list Potts models it gives \hyperref[cor:fields]{counting} down to the effective-degree threshold, with \hyperref[prf:Fii]{polynomial heat-bath mixing} at fixed positive temperature and palette size. For the Potts model with a fixed relative surplus, $q\ge(1+\varepsilon)(1-\beta)\Delta$, it gives \hyperref[thm:uniform-potts]{optimal mixing} uniformly in the temperature, apart from necessary exceptions at~$q=\Delta+1$.
\end{abstract}

\clearpage
\pdfbookmark[1]{A tree of proofs}{treeofproofs}
\AddToHookNext{shipout/foreground}{%
  \put(0,-\paperheight){\includegraphics[width=\paperwidth,height=\paperheight]{tree/dot.pdf}}%
  \put(91bp,-113bp){\hyperref[sec:ai]{\phantom{\rule{59bp}{52bp}}}}}
\thispagestyle{empty}\phantomsection\label{nav:proofs}
\begingroup
% A tree of proofs. Coordinates in millimetres throughout.
% A limb records one route from the forest inequality.
% A result can require further inputs. Each name links to the text.
\centering
\definecolor{wood}{RGB}{43,62,56}
\definecolor{folium}{RGB}{22,40,35}
\hypersetup{linkcolor=folium}

\def\taperLimb#1#2#3#4#5#6{%
  % Keep the center of the curve printable where the two offsets nearly meet.
  \draw[wood,line width=.35pt] #1 .. controls #2 and #3 .. #4;
  \coordinate (JTa) at ($#1!#5!90:#2$);
  \coordinate (JTd) at ($#1!#5!-90:#2$);
  \coordinate (JTb) at ($#4!#6!-90:#3$);
  \coordinate (JTc) at ($#4!#6!90:#3$);
  \fill[wood] (JTa) .. controls ($#2+(JTa)-#1$) and ($#3+(JTb)-#4$) .. (JTb)
    -- (JTc) .. controls ($#3+(JTc)-#4$) and ($#2+(JTd)-#1$) .. (JTd) -- cycle;
  \fill[wood] #1 circle [radius=#5] #4 circle [radius=#6];}%

\def\TreeName#1#2#3#4#5{\node[inner sep=0pt,outer sep=0pt,font=#3] at (#1,#2)
  {\hyperref[#4]{\shortstack[c]{#5}}};}
\def\PartName#1#2#3#4{\TreeName{#1}{#2}{\normalsize\scshape}{#3}{#4}}
\def\LemmaName#1#2#3#4{\TreeName{#1}{#2}{\small\itshape}{#3}{#4}}
\def\LeafName#1#2#3#4{\TreeName{#1}{#2}{\normalsize}{#3}{#4}}
% Two-line names with the same leading whatever the letters.
\def\TwoLines#1#2{\vphantom{dp}#1\\\vphantom{dp}#2}
\def\Twig#1#2#3#4{\taperLimb{#1}{#2}{#3}{#4}{.46pt}{.20pt}
  \draw[wood,fill=white,line width=.43pt] #4 circle[radius=.50mm];}
\def\Bough#1#2#3#4#5{\taperLimb{#2}{#3}{#4}{#5}{#1pt}{.35pt}}
\noindent\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,text=folium]
\path[use as bounding box] (0,0) rectangle (164,225);
\node[inner sep=0pt,font=\large\scshape] at (82,221) {From forest curvature};
% The ground.
\draw[wood!70,line width=.37pt] plot[domain=22:142,samples=210,smooth] (\x,{8+.16*sin(45*\x)});
\draw[wood!45,line width=.28pt] plot[domain=35:57,samples=40,smooth] (\x,{6.6+.13*sin(45*\x)});
\draw[wood!45,line width=.28pt] plot[domain=92:126,samples=40,smooth] (\x,{6.6+.14*sin(45*\x)});

% The main tree grows from forest curvature.
% The trunk. The breaks are deliberate, with the words in the wood.
\fill[wood] (72,8) .. controls (79,8.5) and (81,11.2) .. (81.7,13.2)
  -- (82.3,13.2) .. controls (82.9,11.2) and (85,8.5) .. (92,8) -- cycle;
\PartName{82}{16.8}{sec:forest}{Forest curvature}
\Bough{1.60}{(82,20.2)}{(82,23.2)}{(82,26.8)}{(82,29.8)}
\PartName{82}{33.3}{flag:gap}{Forest inequality}
\taperLimb{(82,36.8)}{(81.7,46)}{(85,52.5)}{(83.5,65.1)}{.95pt}{.74pt}
% Both branches use the forest inequality before local observations.
\Twig{(82.08,40.79)}{(75,52.7)}{(34,38)}{(30,53.6)}
\LeafName{29.6}{58.1}{prf:D}{Tree flips}
\Bough{.94}{(82.83,47.11)}{(89,56.3)}{(108,38.5)}{(114,47.4)}
\LemmaName{114.6}{51.2}{sec:count}{Private blanks}
\Bough{.74}{(115,54.9)}{(115,61.1)}{(130.5,53.6)}{(131.6,60.3)}
\LeafName{132}{64.1}{prf:Fi}{List Potts counting}
\Twig{(132,67.9)}{(129,76)}{(115.8,69.6)}{(116,78.1)}
\LeafName{116}{84.8}{prf:C}{\TwoLines{Counting at}{$q\ge\Delta$}}
\Twig{(132,67.9)}{(134,74.1)}{(147.7,68.1)}{(148,75.9)}
\LeafName{148}{82.6}{cor:fields}{\TwoLines{Counting}{with fields}}
% Local observations serve both the variance and entropy arguments.
\PartName{83.6}{68.6}{sec:projection}{Local observations}
\taperLimb{(83.6,72.1)}{(83.2,90)}{(70.5,96.5)}{(76,118.5)}{1.15pt}{.55pt}
% Equation (7.2) controls fluctuations of the overlap with a fixed coloring.
\Twig{(83.50,74.2)}{(71.5,82.3)}{(25,60.4)}{(18.7,73.5)}
\LeafName{18.5}{80.2}{prf:overlap}{\TwoLines{A lower bound}{on each graph}}
% The one-site estimate (7.6), its sharpness, and its use in (7.7).
\Bough{1.0}{(83.14,77.16)}{(77,88.8)}{(57,78.1)}{(48,87.1)}
\LemmaName{47.4}{90.9}{eq:si}{Spectral independence}
\Twig{(47,94.5)}{(40.2,102.5)}{(18.4,90.6)}{(14.7,99.4)}
\LeafName{14.5}{106.1}{prop:sharp}{\TwoLines{Sharpness on}{bipartite graphs}}
\Bough{.81}{(47,94.5)}{(45.5,106.5)}{(29,105.6)}{(27,118)}
\LemmaName{26.5}{121.6}{sec:endpoint}{Localizing the energy}
\Bough{.78}{(26,125.1)}{(24,135)}{(16,137)}{(18.5,149.3)}
\LemmaName{18.5}{155}{sec:coverage}{\TwoLines{Comparison}{and coverage}}
\Twig{(18.5,160.7)}{(16.5,172)}{(22.5,182)}{(23.5,197.6)}
\TreeName{23.5}{205}{\large\bfseries}{sec:route}{\TwoLines{Jerrum's}{conjecture}}
% Heating uses local projection (7.3).
\Bough{.86}{(80.74,85.86)}{(91,97.8)}{(137.3,86.1)}{(140,100.3)}
\LemmaName{140.3}{104}{sec:heating}{Heating the edges}
\Twig{(140.6,107.5)}{(142.2,114.2)}{(133.5,115.4)}{(135,123.6)}
\LeafName{135.2}{130.3}{prf:Fii}{\TwoLines{Mixing at positive}{temperature}}
% Perturbing a tuple and lifting a hard constraint.
\Twig{(77.59,93.76)}{(69,101.5)}{(66,117)}{(52,124.8)}
\LeafName{52}{131.5}{sec:perturb}{\TwoLines{Overlapping}{perturbations}}
\Twig{(70.92,102.41)}{(66,106.5)}{(49.9,97.6)}{(49,103.3)}
\LeafName{49}{110}{sec:hard-pairs}{\TwoLines{Forbidden}{groups}}
% The entropy argument and its branches.
\LemmaName{76}{122.1}{sec:entropy}{Entropy projection}
\Bough{.94}{(76.1,125.6)}{(77.2,131.5)}{(78.5,132)}{(78.5,139.4)}
\PartName{78.5}{143}{thm:swap-entropy}{Entropy with exchanges}
\Bough{.74}{(78.5,146.6)}{(72.5,155.5)}{(52.5,145.5)}{(49.8,156.9)}
\LemmaName{49.5}{160.5}{prop:list-exchange}{Pair updates}
\Twig{(49.1,164)}{(48,168)}{(42,166)}{(42,170.8)}
\LeafName{42}{177.5}{prf:J}{\TwoLines{One graph at}{every temperature}}
\Bough{.79}{(78.5,146.6)}{(78.5,153.5)}{(79.6,157)}{(79.5,164.4)}
\LemmaName{79.5}{168}{prf:E}{Entropy factorization}
\Twig{(79.5,171.6)}{(77.8,179.5)}{(63.2,174.5)}{(63.5,183.3)}
\LeafName{63.5}{190}{thm:fast}{\TwoLines{Optimal coloring}{mixing}}
\Twig{(79.5,171.6)}{(80.5,177.5)}{(94.8,175.5)}{(95,181.8)}
\LeafName{95}{188.5}{thm:uniform-potts}{\TwoLines{Optimal Potts}{mixing}}
\Bough{.74}{(78.5,146.6)}{(86.5,155)}{(118,144.5)}{(123.5,156.4)}
\LemmaName{124}{160}{sec:intro-exchanges}{Exchanging two colors}
\Twig{(124.2,163.4)}{(123,168.5)}{(119,168)}{(119,174.9)}
\LeafName{119}{179.5}{prf:Iserial}{Serial flips}
% Parallel flips leave the bough below the two-color exchange.
\Twig{(115.27,151.03)}{(123,150.2)}{(150,146.4)}{(150,165.5)}
\LeafName{150}{170.1}{prf:Iparallel}{Parallel flips}
\end{tikzpicture}\par

\endgroup
\clearpage

% The printed contents follow the first level of the PDF outline.
% All page numbers, section numbers and part titles come from the manuscript.
\pdfbookmark[1]{Contents}{papercontents}
\begingroup
\definecolor{tocink}{RGB}{22,52,43}
\hypersetup{linkcolor=tocink}
\setlength{\parindent}{0pt}
\newcommand{\paperentry}[3]{%
  \noindent\hyperref[#1]{\strut
    \makebox[5.7em][l]{#2}{\color{black}#3}\hspace{.75em}%
    {\color{tocink!50}\leaders\hbox to .6em{\hss.\hss}\hfill}%
    \makebox[2.2em][r]{\pageref*{#1}}}\par}
\newcommand{\paperpart}[1]{%
  \paperentry{#1}{Part~\ref*{#1}}{\nameref*{#1}}}
\newcommand{\papersection}[1]{%
  \paperentry{#1}{Section~\ref*{#1}}{\nameref*{#1}}}
\vspace*{3.25em}
\begin{center}
{\LARGE\bfseries Contents\par}
\end{center}
\vspace{1.65em}
\begin{center}
\begin{minipage}{.9\linewidth}
\large
\setlength{\parskip}{1.21em}
\paperentry{nav:proofs}{}{A tree of proofs}
\papersection{sec:results}
\papersection{sec:guide}
\bigskip
\paperpart{part:trees}
\paperpart{part:count}
\paperpart{part:heating}
\paperpart{part:entropy}
\paperpart{part:endpoint}
\bigskip
\paperentry{nav:appendix}{Appendix}{Further Developments of the Theory}
\paperentry{sec:lean}{}{Formal proofs}
\paperentry{sec:ai}{}{AI disclosure}
\paperentry{sec:references}{}{References}
\end{minipage}
\end{center}
\endgroup
\clearpage

\section{Introduction}\label{sec:results}

A proper coloring of~$K_n$ with~$n$ colors is a permutation. Pick two vertices. They can exchange their colors, yet neither can move first. Give the clique one more color and three single-site changes suffice.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \foreach \x/\lcol/\rcol in {0/a/b,3.95/e/b,7.9/e/a,11.85/b/a}{
   \begin{scope}[shift={(\x,0)}]
     \draw[rib,line width=.53pt] (-.65,.65)--(.65,.65)--(.65,-.65)--(-.65,-.65)--cycle
       (-.65,.65)--(.65,-.65) (-.65,-.65)--(.65,.65);
     \node[site\lcol] at (-.65,.65) {$\lcol$};
     \node[site\rcol] at (.65,.65) {$\rcol$};
     \node[sitec] at (-.65,-.65) {$c$};
     \node[sited] at (.65,-.65) {$d$};
   \end{scope}}
  \foreach \x/\one/\two in {0/a/e,3.95/b/a,7.9/e/b}
     \draw[transfer] (\x+1.21,0)--node[above=2pt,font=\small,text=graphink]
       {$\one\to\two$}(\x+2.74,0);
  \draw[transfer] (0,1.04) .. controls (1.4,1.88) and (10.45,1.88) ..
      node[midway,above=1pt,font=\small\itshape,text=arcink]{one tree flip} (11.85,1.04);
\end{tikzpicture}
\caption{On~$K_4$ with four colors, every single-site update leaves the coloring unchanged. The two upper vertices form a whole two-color component, so one tree flip exchanges their colors. With a fifth color~$e$, the same exchange takes three single-site changes along the lower route.}\label{fig:routing}
\end{figure}

\noindent On a general graph every color may already be in use. With two colors above the maximum degree, each vertex has a second legal color, but two neighbors need not share an alternative. How much do we lose if we insist on changing just one vertex at a time?

Jerrum~\cite[Sections~1 and~5]{Jer95} asked whether his single-site chain mixes rapidly throughout the range~$q\ge\Delta+2$. We prove that one polynomial works for every graph, degree and palette size in this range.

Let~$G=(V,E)$ be a finite simple graph with~$n\ge1$ vertices, $m$ edges and maximum degree~$\Delta$. Let~$Z_G(q)$ count the proper colorings of~$G$ from~$[q]=\{1,\ldots,q\}$. Both chains choose a uniform vertex. Heat bath~$P$ chooses uniformly among colors absent from its neighborhood, including its current color. Jerrum's chain~$M$ proposes a uniform color from~$[q]$ and rejects an illegal choice. Write~$\mix(K,\delta)$ for the least number of steps to reach total variation distance at most~$\delta$ from the target law, from every start in its support. Here the target is the uniform law~$\mu$ on proper colorings. Take~$0<\delta\le1/2$.

\begin{mainthm}[Jerrum's conjecture]\label{thm:main}
There are absolute constants~$A,C>0$ such that for all~$q\ge\Delta+2$,
\begin{equation*}
  \mix(P,\delta)\le A n^C\log(1/\delta),\qquad
  \mix(M,\delta)\le A n^C\log(1/\delta)\,.
\end{equation*}
\end{mainthm}

A different question concerns the order of the mixing time. At two spares the degree may grow with~$n$. If the number of spare colors is also a fixed positive fraction of the degree, both chains attain the optimal order.

\begin{mainthm}[Optimal order with relative surplus]\label{thm:fast}
For every~$\varepsilon>0$ there is a constant~$C_\varepsilon>0$ such that whenever~$q\ge\Delta+2$ and~$q\ge(1+\varepsilon)\Delta$,
\begin{equation*}
  \mix(P,\delta)\le C_\varepsilon n\log(n/\delta),\qquad
  \mix(M,\delta)\le C_\varepsilon n\log(n/\delta)\,.
\end{equation*}
\end{mainthm}

At~$q=\Delta+1$ single-site dynamics can freeze~\cite{LS}. Jerrum~\cite[Section~5]{Jer95} asked for a fully polynomial randomized approximation scheme in this case and left open the possibility of one even at~$q=\Delta$. Both are included in the next result.

\begin{mainthm}[Approximate counting]\label{thm:count}
There is a fully polynomial randomized approximation scheme (FPRAS) for~$Z_G(q)$ for all integers~$q\ge\Delta$. Given~$0<\eta<1$, it returns~$\widehat Z$ with
\begin{equation*}
   \Prb\bigl[|\widehat Z-Z_G(q)|\le\eta Z_G(q)\bigr]\ge1-\delta
\end{equation*}
in time polynomial in the input length, $1/\eta$ and~$\log(1/\delta)$. Zero counts are detected exactly.
\end{mainthm}

\noindent Logarithms are natural unless a base is shown. For larger errors one can use the guarantees at~$\delta=1/2$. Graphs are given explicitly, including isolated vertices. The counting algorithms take~$q$ in binary when it specifies a full palette, and rational accuracy parameters. A graph with no vertices has one coloring.

\paragraph{What is uniform.}
For fixed accuracy, Theorem~\ref{thm:fast} gives~$O_\Delta(n\log n)$ mixing at~$q=\Delta+2$ for every fixed positive degree bound. At fixed relative surplus the bound is sharp \emph{on each graph}. Under the hypotheses of Theorem~\ref{thm:fast}, the \hyperref[prf:overlap]{overlap argument} gives
\[
  \mix(K,\delta)
       \ge c_\varepsilon n\log(n/\delta)
      \quad(K=P,M,\quad n\ge n_0(\varepsilon),\quad 0<\delta\le1/4).
\]
The degree dependence at two spares is necessary. On a clique of order~$q-1$ a proposal changes a specified vertex with probability~$1/(nq)$. After~$t$ steps this vertex still has its initial color with probability at least~$1-t/(nq)$, compared with~$1/q$ at stationarity. Even constant accuracy can thus require~$\Omega(n^2)$ steps. Section~\ref{sec:sharp} gives graphs at~$q=\Delta+2$ on which both chains need~$\Omega(nq\log n)$ steps.

\subsection{What changes below two spare colors}

A coloring is frozen for the two single-site chains when every vertex sees every other color in its neighborhood. Even then we may exchange two colors on a connected component of the subgraph they induce. No edge leaving this component can cause a conflict. We will need only those exchanges in which the component is a tree, including a single vertex. Figure~\ref{fig:routing} shows a frozen example.

Allow each vertex~$v$ a list~$L_v\subseteq[q]$ of colors and put~$\sigma_v=|L_v|-\deg_G(v)$. Call~$\sigma_v$ its \emph{spare}. This lower bound on the number of legal colors includes the current color. Fix distinct vertex ranks. The lazy tree-flip chain~$K$ holds with probability~$1/2$ and otherwise chooses a uniform vertex and a uniform color. If the color differs from the current one, look at the component of this vertex for the two colors. Make the exchange if the component is a tree, the chosen vertex has its smallest rank and all new colors belong to their lists. Hold in every other case.

\begin{mainthm}[Tree flips]\label{thm:tree}
If~$\sigma_v\ge1$ at every vertex, the lazy tree-flip chain on proper list colorings is irreducible and reversible for the uniform law. Its spectral gap is at least~$1/(2nq)$. From any proper start its total variation distance is at most~$\delta$ at every integer time
\begin{equation*}
  t\ge 2nq\bigl(n\log q+\log(1/\delta)\bigr)\,.
\end{equation*}
\end{mainthm}

Every tree flip has the same probability, regardless of size. Thus a very long path can be reversed as readily as a single site. When~$q=\Delta+1$ a greedy coloring supplies a start. When~$q=\Delta$ a proper coloring need not even exist. For counting we permit each site a private blank, so the all-blank assignment gives a start in every instance. For hard constraints, Section~\ref{sec:repair} gives the repair walks that underlie the zero test and bound the number of assignments with one additional blank.

\subsection{The entropy bound}

To obtain the order~$n\log n$ one needs more information than a polynomial bound on relaxation. For~$f\ge0$ write~$\Ent_\mu f=\E_\mu[f\log f]-(\E_\mu f)\log(\E_\mu f)$, with~$0\log 0=0$. Let~$\Ent_v f$ denote the entropy in the conditional law at~$v$ given all other colors. Our estimate is an approximate tensorization of entropy.

\begin{mainthm}[Uniform entropy factorization]\label{thm:at}
Let~$\mu$ be uniform on ordinary proper~$q$-colorings. For every~$\varepsilon>0$ there is~$K_\varepsilon<\infty$ such that for all~$q\ge\Delta+2$ with~$q\ge(1+\varepsilon)\Delta$,
\begin{equation}\label{eq:at}
  \Ent_\mu f\le K_\varepsilon\sum_{v\in V}\E_\mu[\Ent_v f]\qquad(f\ge 0)\,.
\end{equation}
\end{mainthm}

For one step of the heat bath, the sum on the right divided by~$n$ is the expected entropy loss if we also learn which site was chosen. Forgetting that site can only increase the loss. The estimate implies exponential decay on the time scale of~$n$ updates. To keep this conclusion uniform in the palette, Section~\ref{sec:times} runs the chain for a fixed time and then conditions on every vertex having accepted an update. We bound entropy given this event and charge the probability of incomplete coverage directly to total variation.

\subsection{List Potts models}\label{sec:potts}

Jerrum~\cite[Section~5]{Jer95} also proposed studying the antiferromagnetic Potts model at positive temperature. An edge~$e$ has factor~$\beta_e\in[0,1]$ for equal colors and one otherwise. With lists, the partition function and effective degree are
\begin{equation*}
  Z(G,L,\beta)=\sum_{x\in\prod_v L_v}
        \prod_{\substack{e=uv\in E\\ x_u=x_v}} \beta_e\,,
  \qquad D_v^{\mathrm{eff}}=\sum_{e\ni v}(1-\beta_e)\,.
\end{equation*}
For~$Z>0$ the Gibbs law normalizes these weights. For unit interaction strength at inverse temperature~$s$, the common edge factor is~$\beta=\ee^{-s}$. At zero temperature all~$\beta_e=0$, giving proper list colorings.

\begin{mainthm}[Effective degree]\label{thm:potts}
Suppose~$|L_v|\ge D_v^{\mathrm{eff}}$ at every vertex.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For explicit finite lists and rational~$\beta_e\in[0,1]$, positivity of~$Z$ can be decided exactly and there is an FPRAS for~$Z$.
\item For nonempty lists in~$[q]$ and real~$\beta_e\in[b,1]$ with~$b>0$, the number of single-site heat-bath steps to reach total variation error~$\delta$ from every starting assignment in~$\prod_v L_v$ is polynomial in~$n$ and~$\log(1/\delta)$ for fixed~$q,b$.
\end{enumerate}
\end{mainthm}

For full lists and a common factor~$\beta$ the condition reads~$q\ge(1-\beta)\Delta$. For~$q,\Delta\ge2$ and~$0<\beta<1$ this is the uniqueness criterion on the infinite~$\Delta$-regular tree~\cite[Theorem~1.1]{WXY}. At~$\beta=0$ counting includes~$q=\Delta$, where tree uniqueness fails~\cite{Jon02,WXY}. Theorem~\ref{thm:count} permits binary-encoded~$q$.

\begin{corollary}[Exceptional vertices]\label{cor:exceptions}
Fix~$c>0$. For explicit lists and rational~$\beta_e\in[0,1]$, let~$N$ be the input length and~$S=\{v:|L_v|<D_v^{\mathrm{eff}}\}$. If~$R=\prod_{v\in S}|L_v|\le N^c$, then~$Z$ admits an FPRAS with exact zero detection. In particular, any one vertex may violate the effective degree condition.
\end{corollary}

\begin{proof}
Return zero for an empty list. For each assignment on~$S$, split each~$v\in S$ into one leaf per incident edge, all pinned to its assigned color. Leaves have effective degree at most one. Other degrees and all edge factors are unchanged, even on edges within~$S$. The~$R$ partition functions sum to~$Z$. Apply Theorem~\ref{thm:potts}(i) to each with relative error~$\eta$ and failure probability~$\delta/R$, detecting zeros exactly. A union bound gives the claim.
\end{proof}

For ordinary colorings with degrees~$d_{(1)}\ge\cdots\ge d_{(n)}$ and fixed~$0\le k<n$, Corollary~\ref{cor:exceptions} extends Theorem~\ref{thm:count} to~$q\ge d_{(k+1)}$. When~$q<\Delta$, explicit lists cost polynomial time and~$R\le q^k\le n^k$. When~$q\ge\Delta$, use Theorem~\ref{thm:count} directly. Fixed~$q$ even allows~$k=O(\log n)$.

\begin{corollary}[External fields]\label{cor:fields}
Give each list entry a rational activity~$h_v(a)\in[0,1]$ and multiply the weight of~$x$ by~$\prod_v h_v(x_v)$. For explicit lists and rational edge factors, the FPRAS and exact zero test of Theorem~\ref{thm:potts}\textup{(i)} apply whenever
\[
  \sum_{a\in L_v}h_v(a)\ge D_v^{\mathrm{eff}}\qquad(v\in V).
\]
Corollary~\ref{cor:exceptions} also holds with this condition defining the exceptions.

Under the same activity-sum condition, for real~$0<h_v(a)\le1$, real~$\beta_e\in[b,1]$ with~$b>0$ and nonempty lists in~$[q]$, Theorem~\ref{thm:potts}\textup{(ii)} holds uniformly over the activities. In particular the mixing bound is independent of the smallest positive activity.
\end{corollary}

\begin{proof}[Counting in Corollary~\ref{cor:fields}]
For each entry~$a\in L_v$, attach a leaf with list~$\{a\}$ to~$v$ by an edge of factor~$h_v(a)$. Every assignment has a unique extension, of exactly the desired weight. Each leaf meets the degree condition. At~$v$ the effective degree increases by~$|L_v|-\sum_{a\in L_v}h_v(a)$, so the exceptional vertices and their assignment count are unchanged. The construction adds one vertex and one edge per input entry. The mixing proof is on page~\pageref{prf:warm}.
\end{proof}

\subsection{Optimal mixing uniformly in temperature}\label{sec:potts-opt}

For full lists let~$\mu_\beta(x)\propto\beta^{m(x)}$, where~$m(x)$ counts monochromatic edges and~$0^0=1$. The heat bath~$P_\beta$ resamples a uniform vertex from its conditional law. We take the worst start in the support of~$\mu_\beta$.

\begin{mainthm}[Optimal Potts mixing]\label{thm:uniform-potts}
Fix~$\varepsilon>0$. Let~$q\ge2$, $0\le \beta\le1$ and
\[
 q\ge(1+\varepsilon)(1-\beta)\Delta .
\]
Exclude only the pairs~$(\Delta,q)$ with both~$q=\Delta+1$ and~$\varepsilon\Delta\le1$.
Then for some~$C_\varepsilon$ independent of~$n,q,\Delta,\beta$,
\[
 \Ent_{\mu_\beta} f\le C_\varepsilon\sum_v\E_{\mu_\beta}[\Ent_v f]\quad(f\ge0),
 \qquad
 \mix(P_\beta,\delta)\le C_\varepsilon n\log(n/\delta).
\]
\end{mainthm}

At~$\beta=0$ this gives Theorem~\ref{thm:at} and the heat-bath part of Theorem~\ref{thm:fast}. Every exception is necessary. For an excluded pair, start on~$K_q$ with distinct colors. The chance of leaving this state at each step is~$\Delta\beta/(1+\Delta\beta)$. As~$\beta\downarrow0$ the surplus condition persists, yet the chain stays put for any fixed time with probability tending to one. Its stationary mass there is at most~$1/q!$. Thus the mixing time diverges at error~$1/4$. Uniform entropy contraction would contradict this, since the initial relative entropy tends to~$\log(q!)$.

For the single-site heat bath~$P_\beta$ the same \hyperref[prf:overlap]{lower bound on each graph} as for proper colorings holds throughout the range of Theorem~\ref{thm:uniform-potts}. Theorem~\ref{thm:low-temperature} gives the price of the exceptional cases.

To quantify the cost of the exceptions, we also consider the following update. Choose a uniform vertex. With probability~$\eta\in[0,1]$ include a uniformly chosen neighbor if one exists. Resample the chosen site or pair from its joint conditional law. Denote the resulting kernel by~$P_{\beta,\eta}$, so that~$P_{\beta,0}=P_\beta$.

\subsection{Related work and thresholds}\label{sec:related}

Jerrum~\cite{Jer95} proved rapid mixing for~$q>2\Delta$. Salas and Sokal~\cite{SS97} obtained exponential decay of correlations in this range using Dobrushin's criterion. Vigoda's flip dynamics~\cite{Vig00} brought the sufficient condition to~$q>(11/6)\Delta$. Chen, Delcourt, Moitra, Perarnau and Postle~\cite{CDM19} broke the~$11/6$ barrier. For flip dynamics, Carlson and Vigoda~\cite{CV25} reached~$1.809\Delta$ for~$\Delta\ge125$. Li and Oveis Gharan~\cite{LO26} used local estimates on cones to prove rapid mixing of Glauber dynamics at~$q\ge1.7408\Delta$ for sufficiently large~$\Delta$. Yang~\cite{Yan26} proved rapid mixing for~$q\ge(1+1/\ee+\gamma)\Delta$ by studying a hidden hard-core model in a color class, for fixed~$\gamma>0$ and sufficiently large~$\Delta$. Theorem~\ref{thm:main} replaces the fixed relative surplus by an additive surplus of two.

On triangle-free graphs two groups~\cite{CGSV21,FGYZ} independently used spectral independence to prove polynomial mixing at~$q\ge(\alpha_\ast+\gamma)\Delta$ for fixed~$\gamma>0$ and large degree, where~$\alpha_\ast=\exp(1/\alpha_\ast)\approx1.763$. Chen and Feng~\cite{CF} obtained linear relaxation time in that regime. At fixed relative surplus and large degree, Chen and Liu~\cite{CL26} proved a heat-bath spectral gap of order~$1/n$ at girth at least five, and Jain, Mizgerd and Vigoda~\cite{JMV26} proved~$O_\varepsilon(n\log n)$ Metropolis mixing at girth at least seven. For girth sufficiently large in~$\Delta$, Chen, Liu, Mani and Moitra~\cite{CLMM} obtained~$O_\Delta(n\log n)$ mixing at~$q\ge\Delta+3$. Haqi~\cite{Haqi} proved~$O_\Delta(n\log n)$ heat-bath mixing for~$q\ge\Delta+5$ on line graphs. Theorem~\ref{thm:fast} has no girth hypothesis or lower bound on the degree.

Hayes and Sinclair~\cite[Theorem~1.1]{HS} proved a lower bound of order~$n\log n$ for local single-site dynamics on bounded-degree graphs, with a constant depending on the degree. Ding and Peres~\cite{DP11} obtained a degree-independent lower bound for the ferromagnetic Ising model. For colorings and the antiferromagnetic Potts model our \hyperref[prf:overlap]{lower bound} uses the relative surplus to bound the spread of a discrepancy. Its constant is uniform in both degree and palette size.

Counting remains meaningful even when single-site moves fail to connect all colorings. Lu, Yang, Zhang and Zhu~\cite{LYZZ} gave an FPTAS for four-colorings of subcubic graphs. Chen, Feng, Guo, Zhang and Zou~\cite{CFG25} gave an FPTAS for fixed~$\Delta\ge125$ and~$q\ge1.809\Delta$. Theorem~\ref{thm:count} gives a randomized scheme uniform over all degrees down to~$q=\Delta$, including exact detection of zero counts.

For full lists and a common factor~$\beta$, Galanis, \v{S}tefankovi\v{c} and Vigoda~\cite{GSV15} proved hardness below~$q=(1-\beta)\Delta$ for even~$q\ge4$ on triangle-free regular graphs. Galanis, Guo, He, \v{S}tefankovi\v{c} and Vigoda~\cite[Theorems~1 and~2]{GGH} proved that for fixed~$q\ge3$, $\beta\in[0,1)$ and~$\Delta$ with~$q<(1-\beta)\Delta$, approximation within a factor~$\exp(cn)$ for some~$c>0$ is NP-hard even on bipartite graphs of maximum degree at most~$\Delta$. For rational~$\beta$ this matches Theorem~\ref{thm:potts}(i), which includes equality.

For fixed relative surplus and large degree, Chen and Liu~\cite[Theorem~3]{CL26} proved a heat-bath spectral gap of order~$1/n$ for a common factor on graphs of girth at least five. Theorem~\ref{thm:uniform-potts} gives optimal mixing on arbitrary graphs in this regime. At positive temperature Theorem~\ref{thm:potts}(ii) allows equality and unequal factors, with a polynomial whose degree may depend on~$q$ and~$b$.

Boban et al.~\cite[Theorems~1.1, 1.3, 1.4 and~8.2]{BCF26} use degree-restricted entropic independence to prove approximate tensorization and optimal heat-bath mixing. At fixed relative surplus their degree thresholds are~$\Delta_0(\varepsilon)$ for colorings and~$\Delta_0(\beta,\varepsilon)$ for Potts. In both cases the mixing constant depends only on~$\varepsilon$. Theorems~\ref{thm:fast}, \ref{thm:at} and~\ref{thm:uniform-potts} impose no lower bound on the degree. Theorem~\ref{thm:low-temperature} quantifies the necessary Potts exceptions. For proper list colorings put~$S=\min_v\sigma_v$. They assume~$S\ge q/r$ and~$S\ge s_0(r)$. Since~$1+\Delta/S\le q/S$, Theorem~\ref{thm:swap-entropy} and Proposition~\ref{prop:list-exchange} give the single-site bounds for~$S\ge q/r$ and~$S\ge2$. The file \src{rising/Comparisons}{\texttt{Comparisons.lean}} derives their coloring, Potts and list bounds from ours. Its condition~$\varepsilon\Delta>1$ only removes the exceptions of Theorem~\ref{thm:uniform-potts}. Theorems~\ref{thm:fast} and~\ref{thm:at} and their Lean proofs were made public on 14 December 2026 in \href{\repo/commit/3286c85f099a58d39f3ef089c583d3b4b6d0bed4}{commit 3286c85}. Boban et al.\ obtained their results independently; their preprint was submitted to arXiv on 16 December 2026.

Halld\'orsson and Trehan~\cite[p.~32]{HT26} combine their random restriction criterion with our earlier \hyperref[eq:sum-local]{variance bound for sums of one-site functions} to prove entropy tensorization and optimal heat-bath mixing for weighted list colorings and weighted list Potts models. For proper colorings their Corollary~2 gives the heat-bath bound in Theorem~\ref{thm:fast}. Their \href{https://github.com/magnusmhalldorsson/entropy-random-restrictions/blob/323c51a/checks/potts/BlockRefresh.md}{Potts criterion} also gives both bounds in Theorem~\ref{thm:uniform-potts}. Indeed, put~$D=(1-\beta)\Delta$ and~$S=q-D\ge\varepsilon D$. In this range either~$S\ge2$ or~$\beta$ has a positive lower bound depending only on~$\varepsilon$, as shown in Section~\ref{sec:deletion}. Hence~$1-\beta\le(1-\xi)\max\{1,S\}$ for some~$\xi=\xi(\varepsilon)>0$.

For the parallel Wang--Swendsen--Koteck\'y update at zero temperature, Wang, Yoshida and Zhang~\cite[Theorems~1.8, 1.12 and~1.13]{WYZ} prove logarithmic mixing at fixed~$q$ for chordal graphs with~$q\ge\max(2,\omega(G))$ and outerplanar graphs with~$q\ge3$, and a matching lower bound on paths for~$q\ge3$. We use their colorwise entropy criterion. Theorem~\ref{thm:serial-parallel}\textup{(ii)} allows arbitrary graphs with one spare at each site, including different lists. The two hypotheses on graphs and colors are incomparable.

\section{Why trees suffice}\label{sec:guide}

A path on four vertices and a cycle on four vertices admit exactly the same exchange of their two colors. A rule depending only on the component size treats them alike. Why keep the path and discard the cycle? The reason appears when one tries to combine estimates for triples of colors.

\subsection{The cancellation over triples}

Fix a pair of colors~$p$, the vertices on which they occur and every exterior color. Once the orientation of each component is chosen, all its colors are determined. Fix the orientations of all cyclic components and all components admitting just one choice. Represent the orientation of every remaining tree by a sign. The products of signs, normalized in counting measure, give an orthonormal basis on the resulting cube. Call the trees with free signs active. Give the sites positive masses with distinct subset sums. The pair operator~$G_p$ kills the constant product and multiplies each nonconstant product of signs by the reciprocal mass of its lightest marked tree, where a tree is marked if its sign occurs in the product. Assign the squared coefficients of~$G_pf$ to these lightest trees. By~\eqref{forest:phi}, the sum of the squares weighted by the spares of the assigned trees is at most~$2\|\sum_p G_pf\|^2$.

For an active tree~$T$ of the pair~$p$, write~$\sigma_T=\sum_{i\in T}\sigma_i$ and let~$\partial T$ consist of the edges leaving~$T$. Its two colors contribute~$2|T|$ list entries. Its internal edges use~$2(|T|-1)$ of them. Thus
\begin{equation*}
 \sigma_T-2=\sum_{i\in T}|L_i\setminus p|-|\partial T|\,.
\end{equation*}
Every term on the right has a third color, either the extra list color or the color just outside the tree. When we sum over triples containing~$p$, each term occurs exactly once.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \foreach \x/\closed in {0/0,9.5/1}{
    \begin{scope}[shift={(\x,0)}]
      \draw[rib] (-.86,.74)--(-.86,-.74)--(.86,-.74)--(.86,.74);
      \ifnum\closed=1 \draw[rib] (-.86,.74)--(.86,.74);\fi
      \foreach \u/\v/\letter in {-.86/.74/a,-.86/-.74/b,.86/-.74/a,.86/.74/b}
         \node[site\letter] at (\u,\v) {$\letter$};
    \end{scope}}
  \begin{scope}[shift={(4.75,-.22)}]
     \foreach \ang in {90,210,330}{
       \draw[rib] (0,0)--(\ang:1.12);
       \node[siteb] at (\ang:1.12) {$b$};}
     \node[sitea] at (0,0) {$a$};
  \end{scope}
  \foreach \x/\name in {0/Path,4.75/Star,9.5/Cycle}
     \node[font=\small\itshape,text=graphink] at (\x,-1.43) {\name};
\end{tikzpicture}
\caption{Count two units at each vertex and subtract one for each incident edge within the component. The path gives~$1+1=2$ and the star gives~$3-1=2$. Closing the path gives four zeros. The forest update leaves the cycle fixed for this pair.}\label{fig:trees}
\end{figure}

Figure~\ref{fig:trees} shows the distinction. Internal edges leave two units on a tree and none on a cycle. In~$2\|\sum_p G_p f\|^2$ the diagonal supplies exactly two per squared coefficient. Canceling this term leaves~$\sigma_T-2$ on the tree side. Two distinct pairs sharing a color occur together in exactly one triple. Disjoint pairs have nonnegative mixed inner products because they act on separate signs. Thus a single three-color inequality suffices.

\newpage
\paragraph{Why masses add.}\phantomsection\label{guide:edge}
Consider a single edge with the same three colors available at both ends. Write~$a,b$ for the colors at the ends and~$c$ for the unused color. Give the two singleton flips multipliers~$1/w_1,1/w_2$. What multiplier~$z$ can we give the exchange of~$a$ and~$b$?

For each color pair there is just one sign. The odd part of~$f$ is half its difference across the flip. To make the unused color cancel, take~$f(a,b)=w_1u(a)-w_2u(b)$ for any nonconstant~$u$ on the colors. Twice the three contributions to~$\sum_p G_pf$ are then
\begin{equation*}
 u(a)-u(c)\,,\qquad u(c)-u(b)\,,\qquad h\bigl(u(a)-u(b)\bigr)\,,\qquad h=z(w_1+w_2)\,.
\end{equation*}
The first two differences add to~$u(a)-u(b)$. As~$(a,b,c)$ runs over all six permutations, the three unscaled differences have the same nonzero norm. Each end has spare~$3-1=2$, so the edge has spare~$4$. Canceling the common factors in~\eqref{forest:phi} gives
\begin{equation*}
 1+1+2h^2\le(1+h)^2\,,\qquad\text{or equivalently}\qquad (1-h)^2\le0\,.
\end{equation*}
Thus even on one edge the bound forces~$z=1/(w_1+w_2)$. Section~\ref{sec:trees} explains how to choose the multiplier when several trees are marked.

\paragraph{Why the masses vary.}
When every spare is positive, using it as the mass bounds the positive eigenvalues of the generator away from zero. In the three-color proof we will remove a vertex of positive spare. After adding pinned leaves to represent missing colors, such a vertex has at most two incident edges. Even a leaf can change the multiplier when attached to the lightest tree. We first perturb to rationally independent masses. As~$w_i$ moves to~$w_i-t\sigma_i$, exactly one mass vanishes first. Attaching that vertex now costs zero mass. Section~\ref{sec:forest} keeps~$\sum_p G_p f$ fixed by changing its representation. The modes of zero mass are precisely those odd in the singleton sign at this vertex. We can handle them on each fiber of a single-site update.

\subsection{One inequality and its consequences}

For an unweighted coloring problem, a spare at each vertex is enough to sum this estimate and control variance by tree flips. For the applications we need to allow both random lists and random edges. Impose edge~$e$ independently with probability~$1-\beta_e$ and retain a list entry with probability equal to its activity. Each assignment now survives with probability equal to its weight. Under this product prior the expected spare at a vertex is the total activity of its colors minus its effective degree.

At a fixed coloring the compatible constraints remain independent. Averaging over them reduces the squared norm of the operator applied to~$f$ by a conditional variance. We bound this loss one constraint at a time. Each term is paid for by the drop in current at the affected sites.

It remains to exclude nonconstant functions of zero energy. With all edge factors positive there is positive probability that no edge is imposed and every list entry survives. Every single-site change is possible in this instance. We obtain the variance bound in this case and then pass to hard edges by continuity.

\paragraph{Local observations.}
Consider a sum of functions of single vertices. On a tree flip only functions on that tree can change. A weighted Cauchy--Schwarz inequality cancels the mass of the tree in the denominator of~\eqref{eq:tree}. For proper list colorings with positive spares, summing over pairs gives
\begin{equation*}
 \Var\biggl(\sum_i u_i(X_i)\biggr)
 \le\sum_i\frac{|L_i|}{\sigma_i}\Var u_i(X_i)\,.
\end{equation*}
For ordinary proper~$q$-colorings with~$q>\Delta$, the constant in the unweighted sum is at most~$q/(q-\Delta)$ under every feasible pinning. For~$\Delta\ge2$ this bound is sharp. On a bipartite graph give two colors opposite signs and reverse the signs on the other side. Each component now has a common sign. The variance ratio measures the expected size of the component seen at a vertex of the pair. Section~\ref{sec:sharp} shows how graphs of large girth approach the bound.

Theorem~\ref{thm:observations} also permits observations of overlapping sets. In the dual form it limits the variance explained by those observations, provided the sum of their weights at a vertex does not exceed its spare.

\paragraph{Counting.}
At zero spare give each site a private blank with a small positive activity. The forest inequality supplies a sampler. We assign each edge to an endpoint and insert the edges assigned to one site together, in stages. Summing over its color keeps each partition function ratio between one half and one. It remains to control the cost of removing the blanks. For degree lists, a blank that cannot be filled sees each of its colors exactly once among its neighbors. It may therefore exchange places with any of them. Give each color a distinct binary place value. A blank is blocked exactly when the sum at its neighbors equals the sum on its list. A basis of these linear tests gives a short family of walks with which to repair partial assignments.

When some positive factors are very small, even one blank can have far more weight than all full assignments combined. We first test colorability of the graph of edges with small factors, treating them as hard constraints. On each failing component we compute the contribution with a single monochromatic edge and bound all higher terms. The rest requires just one estimate with private blanks.

\paragraph{Positive temperature.}
For Theorem~\ref{thm:potts}(ii), report the two colors of a disagreeing edge with a probability that increases with time. Given the reports, their endpoints are pinned and the remaining factors move linearly towards one. Even at equality this creates spare proportional to time. The edge observation bound now limits the rate at which the reports reduce conditional variance. At time one every silent edge has conditional factor one. Given the reports the free sites are then independent.

\paragraph{Where the two spares enter.}
With~$q\ge\Delta+2$, conditioning on one vertex preserves the two spares at every remaining vertex. The one-site estimate and an induction using the decrease in~$\sum_v2^{d_v}$ give~$\Var f\le n2^\Delta D(f)$, where~$D$ sums the conditional variances at single sites. This already suffices at fixed degree. It leaves open how to take the degree arbitrarily large.

\paragraph{Entropy.}
For the optimal order in~$n$ at fixed relative surplus we run a related induction for entropy. We maximize the expectation of a product of one-site functions. The maximizing equations control their maxima, and truncation from below keeps enough spare along a path of external fields. The variance estimate along this path bounds the entropy explained by individual sites. In the Potts model, pinning a neighbor costs at most the weight of their edge in effective degree. At low temperature we also have to control entropy on small sets as some states lose nearly all their mass.

\paragraph{One spare.}
Pinning a neighbor can remove one color from a list, but it also removes one neighbor. This preserves the surplus through the entropy induction. With one spare, the last two vertices may retain a random order even when each is determined by the other. We keep the entropy of this order. A serial flip can resample it, and at positive temperature two successive single-site moves can change it. For parallel flips we leave a sparse random set of vertices free and compare the entropy on its components with the entropy lost in one round.

\subsection{Removing the dependence on the degree}

Return to ordinary colorings with~$q\ge\Delta+2$. How can single-site moves reverse a large tree? Suppose a test~$f$ has variance one but single-site energy smaller than every inverse polynomial along a sequence of instances. Weight each tree flip by the squared change of~$f$ times the probability of the coloring. Some weight must remain by~\eqref{eq:tree}. Part~\ref{part:endpoint} puts two incompatible constraints on its location.

Group nearly complete neighborhoods into disjoint islands. Call the other vertices singletons and let~$H$ be the vertices with many singleton neighbors. Erase a sparse set~$D$ of singletons. Before the first erasure, the number of choices at a vertex of degree~$d$ with~$h_c$ neighbors of color~$c$ is
\begin{equation*}
 q-d+\sum_c(h_c-1)_+\,.
\end{equation*}
Split each repetition among earlier occurrences by a geometric sum. Recording a summand leaves a product of one-site factors. Each unpinned neighbor loses one edge and at most one unit of activity, so the forest inequality applies again. Averaging over erasure orders retains an inverse polynomial amount of variance. The extra spare lets us pin almost all of~$H\setminus D$. Forgetting the reports can only increase the expected variance. Thus the original forest inequality with the same pins gives enough weight on trees meeting~$H\setminus D$ only a bounded number of times.

Now cut such a tree at a vertex or an island. Figure~\ref{fig:lift-cut} shows the two ends after a cut. In mean square over the independent orientations of the branches, reversing all of them costs at most the sum of the separate costs. Count the possible cuts in reverse along edges leaving a branch. At singletons many colors are available except on a set of negligible weight. On an island we can often use the same new filling on both sides of the flip. A count using four colors bounds the cost of specifying a former position.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \foreach \offset/\middle/\nearlabel/\farlabel in {0/a/b/a,5.72/c/b/a,11.44/c/a/b}{
    \begin{scope}[shift={(\offset,0)}]
      \draw[rib] (-1.60,-.42)--(-.80,-.18) (.80,-.18)--(1.60,-.42);
      \ifdim\offset pt>0pt
        \draw[rib,dash pattern=on 1.55pt off 1.55pt]
          (-.80,-.18)--(0,0)--(.80,-.18) (0,0)--(0,.90);
      \else
        \draw[rib] (-.80,-.18)--(0,0)--(.80,-.18) (0,0)--(0,.90);
      \fi
      \foreach \sgn in {-1,1}{
        \node[site\farlabel] at (\sgn*1.60,-.42) {$\farlabel$};
        \node[site\nearlabel] at (\sgn*.80,-.18) {$\nearlabel$};}
      \node[site\middle] at (0,0) {$\middle$};
      \node[site\nearlabel] at (0,.90) {$\nearlabel$};
    \end{scope}}
  \foreach \x/\verbword in {2.86/cut,8.58/flip}
    \draw[transfer] (\x-.69,-.29)--node[above=3pt,font=\small\itshape,text=arcink]{\verbword}(\x+.69,-.29);
\end{tikzpicture}
\caption{Changing the central~$a$ to~$c$ cuts one tree into three branches. The last panel reverses all three independently flippable branches. Dashed edges remain in the graph but leave the two-color subgraph.}\label{fig:lift-cut}
\end{figure}

Count each retained flip once at every vertex of its tree. The estimates for the islands bound their contribution in terms of visits to singletons. Cutting at singletons in turn bounds their contribution in terms of visits to~$H$. We count visits to~$D$ separately, using that every vertex has few neighbors there. Each retained tree visits~$H\setminus D$ at most a fixed number of times. Together the bounds control the mean size of a tree drawn in proportion to the retained weights.

By~\eqref{eq:station}, the total weight of flips on at most~$m$ vertices is negligible for every fixed~$m$. Thus the size of the sampled tree tends to infinity in probability. This is the contradiction behind the \hyperref[sec:route]{last proof}.

\paragraph{A short route to Jerrum's conjecture.}
Read \hyperref[part:trees]{Part~\ref*{part:trees}} through the \hyperref[prf:reduce]{reduction to the tree comparison}, then turn to \hyperref[part:endpoint]{Part~\ref*{part:endpoint}}. The intervening parts give the \hyperref[part:count]{counting algorithms}, \hyperref[part:heating]{mixing at positive temperature} and \hyperref[part:entropy]{optimal mixing with a relative surplus}. The \hyperref[nav:appendix]{appendix} asks which exchanges suffice for mixing and summarizes a companion paper on what can replace the maximum degree in counting. The \hyperref[sec:lean]{formal proof index} records which statements and arguments have been checked in Lean.

\part{Two-color forests}\label{part:trees}
\section{Tree flips and forest resampling}\label{sec:trees}

A tree flip interchanges two colors on one tree. The proof studies a second operation, which resamples many trees at once. Its usefulness comes from a simple rule for the rate at which it erases a correlation between trees.

Let~$G=(V,E)$ be a finite simple graph on~$n$ vertices with lists~$L_i\subseteq[q]$. Write~$\Omega$ for the proper list colorings, so~$X\in\Omega$ assigns~$X_i\in L_i$ to each vertex and gives adjacent vertices different colors. At a vertex~$i$ of degree~$d_i$, the \emph{spare}~$\sigma_i=\ell_i-d_i$, where~$\ell_i=|L_i|$, is a lower bound on the number of list colors unused by its neighbors. This count includes~$X_i$. Pinning some vertices to fixed colors preserves the lower bound at each remaining vertex, since deleting a pinned neighbor removes one incident edge and at most one list color.

For an unordered pair~$p=\{a,b\}$ of distinct colors, a Kempe change~\cite{Kempe} interchanges~$a$ and~$b$ on a connected component of the subgraph induced by the vertices with colors in~$p$. Call such a component~$T$ \emph{active} if it is a tree and~$p\subseteq L_i$ for every~$i\in T$. Write~$\mathcal T_p(X)$ for these trees, including singletons, and put~$\sigma_T=\sum_{i\in T}\sigma_i$. A \emph{tree flip} sends~$X$ to the coloring~$X^T$ obtained by this change on~$T\in\mathcal T_p(X)$, with the pair understood. The internal edges stay properly colored, and no outside neighbor of~$T$ has either color. Thus~$X^T\in\Omega$, and the same tree is active for the reverse flip.

\paragraph{One proposal per flip.}
For~$n,q>0$, give the vertices distinct ranks. The chain~$K$ holds with probability~$1/2$ and otherwise chooses~$(i,b)$ uniformly from~$V\times[q]$. If~$b\ne X_i$, find the component of~$i$ for the pair~$\{X_i,b\}$. Flip it if it is active and~$i$ has the smallest rank in it. In all other cases hold.

Each vertex of~$T$ paired with its new color would find the same tree. Conversely, the changed vertices determine~$T$, and the old and new colors at any one of them determine the pair. The rank test therefore leaves exactly one proposal in each direction, giving
\begin{equation*}
  K(X,X^T)=K(X^T,X)=\frac{1}{2nq}\,.
\end{equation*}
Thus~$K$ is reversible for the uniform law whenever~$\Omega$ is nonempty.

For ordinary proper colorings the zero-temperature Wang--Swendsen--Koteck\'y update~\cite{LS,WSK} resamples the orientations of all components of a chosen pair independently and fairly. Wang, Yoshida and Zhang~\cite{WYZ} study entropy decay for that chain. Vigoda's flip dynamics~\cite{Vig00,CV25} assigns a single component a flip probability depending on its size. Here the tree condition will allow us to sum inequalities over triples of colors.

\subsection{A common threshold}

For each color pair~$p$, fix the set of sites using~$p$ and all exterior colors. On this support the color at one vertex determines the orientation of its whole component by alternation along paths. Fix the orientation of each inactive component. In particular, if a cyclic component has two legal orientations, we treat them separately. Every active tree admits both orientations independently, since all its lists contain~$p$ and every edge leaving it ends outside the support. We obtain a partition into cubes~$O$ with one sign in~$\{\pm1\}$ for each active tree.

Guided by the \hyperref[guide:edge]{one-edge calculation}, give site~$i$ mass~$w_i>0$ and put~$W_T=\sum_{i\in T} w_i$. For~$t>0$ resample the signs of \emph{all} trees of mass at most~$t$ in the cube, independently and fairly. Write~$P_{p,t}$ for conditional averaging over the resampled signs. Define
\begin{equation}\label{eq:generator}
  G_p=\int_0^\infty (\Id-P_{p,t})\,\frac{\dd t}{t^2}\,,\qquad L=\sum_pG_p\,.
\end{equation}
The sum runs over unordered pairs. The integrand vanishes for sufficiently small~$t$, and each integral is a finite weighted sum of orthogonal projections.

A product of signs has mean zero as soon as one of its signs is resampled. Thus for a mode~$k=(p,O,I)$ on a cube~$O$ marking a nonempty set~$I$ of trees, the multiplier of~$G_p$ is
\begin{equation}\label{eq:min-mass}
  \int_{a_k}^\infty\frac{\dd t}{t^2}=\frac1{a_k}\,,\qquad
  a_k=\min_{T\in I} W_T\,.
\end{equation}
Constants on the cube have multiplier zero. These products, divided by~$\sqrt{|O|}$ and extended by zero off the cube, are the Walsh functions~$\psi_k$. Two distinct products are orthogonal since a sign in their symmetric difference sums to zero. Including the constants gives an orthonormal basis for each fixed~$p$ in counting measure.

This formula distinguishes the two operations. A single-tree generator with rate~$1/W_T$ for refreshing~$T$ adds the rates over the marked trees. A common threshold takes their maximum. An observation can contribute to this mode only if it reads a vertex of the lightest marked tree. Otherwise flipping that tree preserves the observation and negates the mode. This lets us charge each mode to just one tree.
\subsection{Energy and variance}\label{sec:energy}

We fix the time normalization for all the chains. For a probability law~$\mu$ on a finite set write~$\langle f,g\rangle_\mu=\E_\mu[fg]$ for its real inner product. A reversible transition matrix~$H$ has Dirichlet form
\begin{equation*}
 \langle f,(I-H)f\rangle_\mu
 =\frac12\sum_{x,y}\mu(x)H(x,y)(f(x)-f(y))^2\,.
\end{equation*}
Its spectral gap~$\gap(H)$ is the infimum of the ratio of this form to~$\Var_\mu f$ over nonconstant functions on the support. On a one-point space we set the gap equal to one. For the heat bath~$P$ with one uniform choice of a vertex per step, write
\begin{equation}\label{eq:D}
 D_i(f)=\E_\mu\Var(f\mid X_{V\setminus\{i\}})\,,\qquad
 D(f)=\sum_{i\in V}D_i(f)=n\langle f,(I-P)f\rangle_\mu\,.
\end{equation}
Each site update is conditional expectation, an orthogonal projection in~$L^2(\mu)$. This gives the identity and puts the spectrum of~$P$ in~$[0,1]$. A bound~$\Var_\mu f\le C D(f)$ therefore gives a gap of at least~$1/(nC)$ for the random-site chain on any nontrivial support.

When~$\sigma_i\ge2$ everywhere, single-site changes connect all proper list colorings. Indeed, delete a vertex~$v$ and use induction to join the restrictions of two colorings. Before each step that would use the current color of~$v$ at a neighbor, change~$v$ to a second available color. This color is legal both before and after that step. At the end recolor~$v$ to its target. Existence follows by greedy insertion.

\paragraph{From a gap to total variation.}
For later use, suppose~$H$ is reversible with nonnegative spectrum and start the chain at~$x$ with~$\mu(x)>0$. The density of the initial law relative to~$\mu$, minus one, is centered and has norm~$\sqrt{1/\mu(x)-1}$. Reversibility makes the density evolve by~$H$. Diagonalizing on centered functions and applying Cauchy--Schwarz gives
\begin{equation}\label{eq:spectral-tv}
 \|H^t(x,\cdot)-\mu\|_{\TV}
 \le \frac12(1-\gap(H))^t\sqrt{1/\mu(x)-1}
 \le \frac{\exp(-t\gap(H))}{2\sqrt{\mu(x)}}\,.
\end{equation}
Here total variation is half the sum of absolute differences. We will use this estimate for the tree flips, the heat bath and the proposal chain.
\section{The forest inequality}\label{sec:average}

A list color may have a weight, and an edge may penalize equality instead of forbidding it. Both changes admit the same representation. Give each color~$a\in L_i$ an activity~$0<h_i(a)\le1$ and each edge a factor~$0\le \beta_e\le1$. Omit colors of activity zero. On the product of the lists set
\begin{equation}\label{eq:weighted-law}
 W(x)=\prod_i h_i(x_i)\prod_{e=ij\colon x_i=x_j}\beta_e\,,
 \qquad Z=\sum_x W(x)\,,\qquad \pi(x)=W(x)/Z\,,
\end{equation}
where we assume~$Z>0$. Put
\begin{equation}\label{eq:spare}
 p_e=1-\beta_e\,,\qquad A_i=\sum_{a\in L_i}h_i(a)\,,\qquad
 s_i=A_i-\sum_{e\ni i}p_e\,.
\end{equation}
We call~$s_i$ the \emph{effective spare}. A site with a singleton list is a pin. A bound on~$s_i$ at the other sites persists under any further feasible pinning. Indeed we can keep pinned sites in the graph, with singleton lists. Equivalently, deleting a pin of color~$a$ multiplies the activity of~$a$ at each neighbor by the corresponding~$\beta_e$. The activity lost is at most~$p_e$, the amount removed from the incident sum.

\paragraph{Random constraints.}
Independently impose each edge as a hard constraint with probability~$p_e$, and retain each list entry with probability~$h_i(a)$. Denote the resulting instance by~$F$, the product law by~$\rho$ and the proper colorings by~$\Omega_F$. The joint law we use is
\begin{equation}\label{eq:joint}
 \Prb(F,X=x)=Z^{-1}\rho(F)\ind_{\{x\in\Omega_F\}}\,.
\end{equation}
An assignment survives with probability~$W(x)$, so~$X$ has law~$\pi$. Given~$X=x$, its used entries must be kept and its monochromatic edges must be absent. The remaining flags keep their independent priors. Write~$\rho_x$ for this conditional law. The marginal is~$\Prb(F)=\rho(F)|\Omega_F|/Z$. Given~$F$, the coloring is uniform on~$\Omega_F$.

Fix the same positive site masses in every instance. Write~$L_F$ for~\eqref{eq:generator} on~$\Omega_F$ and
\begin{equation*}
 (\bar L f)(x)=\E_{\rho_x}(L_F f)(x)\,.
\end{equation*}
In particular~$\bar L$ is positive semidefinite and self-adjoint for~$\pi$, since
\begin{equation}\label{eq:joint-energy}
 Z\langle g,\bar Lf\rangle_\pi
   =\E_\rho\langle g,L_F f\rangle_F
\end{equation}
with counting inner products on the right. Empty instances contribute zero.

\begin{theorem}[Forest inequality]\label{flag:gap}
Suppose~$s_i\ge\alpha w_i$ at each site with at least two list entries, where~$\alpha>0$. Then for every real function of the assignment,
\begin{equation}\label{eq:forest-master}
 \Var_\pi f
 \ \le\ \frac2\alpha\langle f,\bar L f\rangle_\pi
 \ \le\ \frac1{2\alpha}\,\E\sum_p\sum_{T\in\mathcal T_p^F(X)}
       \frac{(f(X^T)-f(X))^2}{W_T}\,.
\end{equation}
Here the expectation uses~\eqref{eq:joint} and~$\mathcal T_p^F$ denotes the active trees in~$F$.
\end{theorem}

The first bound charges each mode once. The second allows us to compare one flip at a time. To see the second, bound the largest reciprocal mass of a mark by the sum over all marks. On a cube the projection onto modes marking~$T$ is the odd part~$(f(X)-f(X^T))/2$. Summing these squared projections with weights~$1/W_T$ gives the claim by~\eqref{eq:joint-energy}. Sections~\ref{sec:forest} and~\ref{sec:averaging-proof} prove the first bound. Its proof works even when some of the random instances have disconnected coloring spaces.

\subsection{An immediate application to tree flips}

For the uniform proper list coloring law~$\mu$, one spare at each site ensures existence by greedy insertion. All edges are hard and every list entry has unit activity. Use~$w_i=\sigma_i$ and~$\alpha=1$ in~\eqref{eq:forest-master} to get
\begin{equation}\label{eq:tree}
 \Var_\mu f\le\frac12\,\E_\mu\sum_p\sum_{T\in\mathcal T_p(X)}
     \frac{(f(X)-f(X^T))^2}{\sigma_T}\,.
\end{equation}
Thus a function invariant under tree flips is constant. This gives connectivity directly. For the deletion approach to Kempe connectivity see Las Vergnas and Meyniel~\cite{LVM} and, for lists, Cranston and Mahmoud~\cite[preprint, Lemma~1]{CM}.

\begin{proof}[Proof of Theorem~\ref{thm:tree}]\phantomsection\label{prf:D}
By Section~\ref{sec:trees} every directed flip has probability~$1/(2nq)$ in the reversible chain~$K$. Since~$\sigma_T\ge1$, the right side of~\eqref{eq:tree} is at most~$2nq\langle f,(\Id-K)f\rangle_\mu$. This proves the gap bound. Laziness puts the spectrum in~$[0,1]$, as~$2K-\Id$ is a symmetric stochastic matrix. By~\eqref{eq:spectral-tv} and~$|\Omega|\le q^n$ the distance at time~$t$ is at most~$\tfrac12 q^{n/2}\exp(-t/(2nq))$. This proves the stated time bound.
\end{proof}
\section{Signed forest curvature}\label{sec:forest}

The estimate behind Theorem~\ref{flag:gap} concerns one hard instance at a time. Some lists may be shorter than the degree. The ability to retain negative terms will be important when we average.

Use a finite loopless multigraph~$H$, since identifying vertices can create parallel edges. Connectivity and properness use the underlying simple graph. Degrees and edge counts include multiplicities. Two parallel edges form a cycle. Take counting measure on the proper list colorings, with empty sums equal to zero. For now assume the positive site masses have distinct subset sums. For each mode~$k$ of~\eqref{eq:min-mass} let~$C_k$ be the lightest marked tree and set
\begin{equation*}
 x_k=\frac{\langle f,\psi_k\rangle}{a_k}\,,\qquad
 J_i=\sum_{k\colon i\in C_k}x_k^2\,.
\end{equation*}
We call~$J_i$ the squared current at~$i$. A pin has zero current. By~\eqref{eq:min-mass},
\begin{equation}\label{eq:currents}
 Lf=\sum_k x_k\psi_k\,,\qquad
 \langle f,Lf\rangle=\sum_i w_iJ_i\,,\qquad
 \|G_pf\|^2=\sum_{k\text{ for }p}x_k^2\,.
\end{equation}
Orthogonality gives the last identity for a single pair. The next estimate controls the sum over pairs.

\begin{lemma}[Signed forest curvature]\label{forest:curvature}
Let~$H$ be a finite loopless multigraph with finite lists. For positive site masses with distinct subset sums and every real function~$f$ of the coloring,
\begin{equation}\label{forest:phi}
  \Phi_H(w,f):=\sum_k\sigma_{C_k}x_k^2=\sum_i\sigma_iJ_i\le2\|Lf\|^2\,.
\end{equation}
\end{lemma}

The comparison of a generator's energy with its squared norm belongs to the Bochner method for interacting particle systems~\cite{BCDP}. For colorings see~\cite{CL26,LO26,Yan26}. When all spares are positive, one wants to put~$w_i=\sigma_i$. Then~\eqref{eq:currents} turns the left side of~\eqref{forest:phi} into~$\langle f,Lf\rangle$, with ties settled by a limit. We keep the two quantities separate to allow signed spares and to change masses during the proof.

Two features of trees make an induction possible. First, after subtracting two units of spare from a two-color tree, each remaining term belongs to a unique third color. This reduces the proof to three colors. Second, with three colors a vertex of positive spare has degree at most two. We will reduce its mass to zero and remove it.

\subsection{Why three colors suffice}\label{forest:palettes}

\begin{proof}[Reduction of Lemma~\ref{forest:curvature} to three colors]
Separate the diagonal terms on the right of~\eqref{forest:phi}. By~\eqref{eq:currents} the desired inequality becomes
\begin{equation*}
 \sum_k(\sigma_{C_k}-2)x_k^2
 \le 2\sum_{p\ne p'}\langle G_pf,G_{p'}f\rangle\,,
\end{equation*}
with ordered pairs on the right. Apply this inequality to each triple of colors, fixing the set of sites using the triple and all exterior colors. The interior lists are intersected with the triple. Exterior edges impose no constraints. Each pair in the triple keeps its whole cubes, with the same normalization and marked masses.

For a tree~$C$ of a pair~$p$, let~$\partial C$ be the multiset of edges leaving it. The~$|C|-1$ internal edges give
\begin{equation*}
 \sigma_C-2=\sum_{i\in C}|L_i\setminus p|-|\partial C|\,.
\end{equation*}
Each extra list color and each exterior endpoint color belongs to exactly one triple containing~$p$. Summing the three-color inequalities therefore gives the desired left side and all terms on the right for intersecting pairs.

The omitted terms are nonnegative. For disjoint pairs, fix both supports, the remaining colors and the frozen orientations. Edges between the supports impose no constraints on their signs. Each part is a product of cubes and the two operators act on separate factors with nonnegative multipliers. Their product is positive semidefinite.
\end{proof}

\subsection{Restricting a cube}\label{sec:restrict}

Identifying two neighbors in the three-color proof and imposing one hard constraint in Section~\ref{sec:averaging-proof} both restrict a cube. The decrease of the currents at the affected sites will bound the squared change of the operator. Imposing a relation on two colors can freeze a sign or force two signs to agree. A sign that stays free after two trees merge can still carry current.

\begin{lemma}[Restriction of orientations]\label{flag:toggle}
Consider one pair on one cube~$O$. Mark one or two sites, with repetitions allowed. On the restricted states perform one of the following operations on the components at the marked sites.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Exactly one active tree contains a marked site. Freeze its sign, retaining at most one half per marked site on this tree. If both halves are retained, treat them as separate cubes.
\item For two distinct active trees with one marked site in each, identify their signs, reversing the origin of one sign if necessary, and give the common sign the sum of their masses.
\end{enumerate}
Other signs keep their masses and remain free. Let~$U$ sum the contributions to~$J_i$ from this pair and cube at the marked sites, counted with multiplicity. Let~$U'$ be the corresponding sum on the new cubes. A merged sign carries both marks. Write~$G,G'$ for the pair operators. Then
\begin{equation}\label{forest:signs}
 2\sum_{x\ {\rm retained}}(Gf(x)-G'f(x))^2+U'\le U\,.
\end{equation}
The estimate also holds if the cube is discarded or left unchanged.
\end{lemma}

\begin{proof}
Fix a product of the unaffected signs and let~$r$ be its least marked mass, with~$r=\infty$ for the empty product. We compute the coefficients multiplying this product. Different products remain orthogonal on every new cube. In ordinary sign coordinates a coefficient~$b$ with least mass~$s$ contributes~$|O|b^2/s^2$ to each current on the lightest tree.

When a sign~$X$ of mass~$s$ freezes, write the coefficient polynomial as~$a+bX$. Only the multiplier of~$bX$ changes. Twice the squared discrepancy on one retained half, divided by~$|O|$, is
\begin{equation*}
 b^2(1/s-1/r)_+^2\le\ind_{\{s<r\}}b^2/s^2\,.
\end{equation*}
This uses at most one old current per half. No current remains on the frozen tree.

For a merger with masses~$s,t$, take~$X_1=X_2$ on the retained half. The term~$dX_1X_2$ freezes as above at mass~$\min(s,t)$. Its discrepancy is orthogonal to that of the linear part~$bX_1+cX_2$. Put
\begin{equation*}
 S=s+t\,,\qquad B=\ind_{\{s<r\}}|b|/s\,,\qquad C=\ind_{\{t<r\}}|c|/t\,.
\end{equation*}
The multiplier of~$b$ decreases from~$1/\min(s,r)$ to~$1/\min(S,r)$, a drop of at most~$\ind_{\{s<r\}}(1/s-1/S)$. The same holds for~$c$ with~$t$ in place of~$s$. The new sign has two marks on half the cube. For the linear part, twice the squared discrepancy plus the new currents, divided by~$|O|$, is at most
\begin{equation*}
 \left(\frac{tB+sC}{S}\right)^2+\ind_{\{S<r\}}\frac{(b+c)^2}{S^2}
 \le\left(\frac{tB+sC}{S}\right)^2+\left(\frac{sB+tC}{S}\right)^2
 \le B^2+C^2
\end{equation*}
by convexity. The last expression is exactly the old contribution.
\end{proof}

\paragraph{Two uses of the restriction.}
Suppose two distinct marked sites use the pair. We can require opposite colors by adding an edge, or equal colors by identifying the sites and adding their masses. For sites in different components either relation merges two free signs on one diagonal, fixes a single free sign on one half, or simply tests two frozen colors. In a common component parity decides the test. If it passes, either operation creates a cycle, freezing both orientations separately if the sign was free. Old cycles and list obstructions persist, since identification keeps edge multiplicities and intersects the lists. Two marks on one site can likewise freeze the sign by separating its two colors into distinct problems.

\subsection{Moving to the first zero mass}

We prove Lemma~\ref{forest:curvature} for three colors. Empty problems are immediate. By density take the masses linearly independent over~$\mathbb Q$. Indeed the strict order of the subset sums persists locally, and with this order fixed both sides are continuous. We may assume every list is full or a singleton. To impose a missing color at a site with two choices, restore the color and attach a leaf pinned to it. The spare at the site stays the same. Colorings extend uniquely, and any component blocked by the missing color now meets the fixed leaf. Thus all active trees are preserved. Choose the new masses to preserve rational independence.

Induct on the number of full lists. Drop isolated pins. If no spare is positive, the claim is immediate. Otherwise choose~$v$ attaining the minimum in
\begin{equation*}
 t=\min_{i:\,\sigma_i>0}w_i/\sigma_i\,,\qquad w_i'=w_i-t\sigma_i\,.
\end{equation*}
Then~$v$ has a full list and degree at most two. All remaining masses are positive and still rationally independent, since the change subtracts rational multiples of~$w_v$.

Write~$C_k'$ for the final lightest marked tree and~$a_k'=W'_{C_k'}$. There is no tie since two tied trees would agree off~$v$ and are disjoint. Exactly the modes marking the singleton~$\{v\}$ have~$a_k'=0$.

\paragraph{Holding the action fixed.}
Let~$B$ have columns~$\psi_k$. Fix~$g=Lf=Bx$, so the right side of~\eqref{forest:phi} stays fixed. For each representation~$By=g$ and choice of one marked tree~$T_k$ per mode, consider its cost
\begin{equation*}
 \sum_k (W_{T_k}-s\sigma_{T_k})y_k^2\,,\qquad 0\le s\le t\,.
\end{equation*}
At zero the least cost is attained by~$C_k,x$. Indeed we take the lightest trees, and~$(a_k x_k)_k=B^\top f$ is orthogonal to~$\ker B$. At~$t$ take~$C_k'$ and minimize~$\sum_k a_k'y_k^2$ subject to~$By=g$. This is finite-dimensional least squares, even with zero weights. Optimality gives~$(a_k'y_k)_k=B^\top f_0$ for some~$f_0$.

The line for~$(C,x)$ starts at or below that for~$(C',y)$ and ends at or above it. Their slopes are the negatives of the signed sums, so
\begin{equation*}
 \Phi_H(w,f)\le\sum_k\sigma_{C_k'}y_k^2\,.
\end{equation*}

\paragraph{The zero modes.}
Each coloring~$\eta$ of~$Y=H-v$ has a fiber of~$b=b(\eta)$ extensions. For each pair, the zero modes on a cube span the functions odd in the singleton sign at~$v$. An alternative orthonormal basis of this space consists of the differences~$(e_i-e_j)/\sqrt2$ between the two extensions in that pair, one per choice of the other sites. Every pair of available colors occurs. Since~$\langle f_0,\psi_k\rangle=a_k'y_k=0$ on every zero mode, $f_0$ is constant on each fiber. Put
\begin{equation*}
 g_0=\sum_{a_k'>0}y_k\psi_k\,,\qquad z=g-g_0\,,\qquad
 \Psi=\sum_{a_k'>0}\sigma_{C_k'}y_k^2\,.
\end{equation*}
On each fiber~$\sum_i z_i=0$. We can represent~$z$ there with coefficients~$\sqrt2(z_i-z_j)/b$ on the differences for~$i<j$. Their squares sum to~$2\|z\|_\eta^2/b$, where the norm counts extensions. The change of orthonormal basis is made separately for each color pair. It preserves the total sum of squared coefficients over all pairs and still gives a minimizer. Each zero mode is charged the same spare~$\sigma=\sigma_v$. Thus
\begin{equation}\label{forest:fibers}
 \Phi_H(w,f)\le\Psi+\sum_\eta\frac{2\sigma}{b(\eta)}\|z\|_\eta^2\,.
\end{equation}

\subsection{Deletion and identification}

A coloring of~$Y$ extends by any color absent from the neighbors of~$v$. This gives~$\sigma=3-d_v$ choices, plus one if~$d_v=2$ and the other ends~$x,y$ of the two edges have the same color. Denote the problem on these equal states by~$Y'$, empty when~$d_v<2$ or~$x,y$ are adjacent. For distinct nonadjacent ends identify them into one site~$u$, intersecting their lists, adding their masses and keeping all edge occurrences. For~$x=y$ take the disjoint sum of the problems pinning~$x$ to each allowed color, keeping the graph. Hence
\begin{equation*}
 b(\eta)=\sigma+\ind_{\{\eta\in\Omega_{Y'}\}}\,.
\end{equation*}
All these problems have fewer full lists and inherit distinct subset sums from~$w'$ off~$v$. Use the restriction of~$f_0$ in each and write~$g_F=L_Ff_0$ and~$\Phi_F$ for its action and signed sum.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \k/\col in {0/c,7.5/b}{
  \begin{scope}[shift={(\k,0)}]
   \draw[rib] (-2.3,0)--(-1.15,.32) (1.15,.32)--(2.3,0);
   \ifdim\k pt=0pt
    \draw[rib,densely dashed] (-1.15,.32)--(0,.78)--(1.15,.32);
   \else
    \draw[rib] (-1.15,.32)--(0,.78)--(1.15,.32);
   \fi
   \foreach \x/\z in {-1.15/x,1.15/y}{
    \node[sitea] at (\x,.32) {$a$};
    \node[font=\small,text=graphink] at (\x,.90) {$\z$};
   }
   \foreach \x in {-2.3,2.3} \node[siteb] at (\x,0) {$b$};
   \node[site\col] at (0,.78) {$\col$};
   \node[font=\small,text=graphink] at (0,1.36) {$v$};
   \draw[transfer] (0,.25) -- (0,-.58);
  \end{scope}}
 \foreach \s in {-1,1}{
  \draw[rib] (2.3*\s,-1.47)--(1.15*\s,-1.15);
  \node[siteb] at (2.3*\s,-1.47) {$b$};
  \node[sitea] at (1.15*\s,-1.15) {$a$};
  \draw[rib] (7.5+1.35*\s,-1.47)--(7.5,-1.15);
  \node[siteb] at (7.5+1.35*\s,-1.47) {$b$};
 }
 \node[sitea] at (7.5,-1.15) {$a$};
 \node[text=graphink,font=\small] at (7.5,-1.65) {$u$};
 \node[font=\small\itshape,text=graphink] at (0,-2.16) {Two signs on $Y$};
 \node[font=\small\itshape,text=graphink] at (7.5,-2.16) {One sign on $Y'$};
\end{tikzpicture}
\caption{Here~$x,y$ lie in distinct active~$\{a,b\}$-trees of~$Y$. We show both extensions of~$\eta_x=\eta_y=a$. The left cube also includes orientations with unequal endpoint colors. On the right~$v$ reverses with both endpoints. Since~$w'_v=0$, their common sign has the mass of the merged tree in~$Y'$.}\label{fig:zero}
\end{figure}

\paragraph{The cost of the extra choice.}
On~$\Omega_{Y'}$ put~$d_p=G_p^{Y'}f_0-G_p^Yf_0$. We claim
\begin{equation}\label{forest:spares}
 \Psi+2\sum_p\|d_p\|^2\le\sigma\Phi_Y+\Phi_{Y'}\,.
\end{equation}
At the same time we will see that~$g_0$ repeats~$g_Y$ on fibers off~$\Omega_{Y'}$. On an equal state with common color~$a$ the extension by~$c$ has action~$g_Y+d_{\{a,c\}}$, and~$d_p=0$ for~$a\notin p$.

Fix a~$p$-cube of~$Y$ and count the edges from~$v$ to sites using~$p$. Matching signs of equal masses preserves the action and the squared coefficients. An independent sign at~$v$ repeats the action and doubles the remaining squares, since~$f_0$ is constant in that sign.

If the count is zero, the extensions give~$b$ copies of the old action and signed sum, including a copy for~$Y'$ when applicable. If the count is one, there are~$\sigma$ copies. In exactly one, the vertex~$v$ follows its neighbor as a zero-mass leaf. A lightest tree through that neighbor loses one unit of spare on every copy and gains~$\sigma$ on the copy with the leaf. The changes cancel.

Suppose both ends use~$p$. Figure~\ref{fig:zero} shows the case of distinct active trees. Mark the ends with multiplicity. Putting~$v$ outside~$p$ gives the entire old cube of~$Y$ and subtracts the marked currents~$U$ from its signed sum. Putting~$v$ inside~$p$ requires equality and gives the restricted cubes of~$Y'$. For distinct ends, expanding~$u$ into~$x,v,y$ adds two vertices and two edges to its component. Connectivity, the tree test, the list test and the mass are preserved. If active, both endpoint lists are full, so the spare increases by~$6-4=2$. For coincident ends the two-edge cycle freezes the component exactly as pinning does. Thus the increase over the restricted sum is precisely the new marked currents~$U'$ in both cases. This comparison also gives the stated actions, since only the pair~$\{a,c\}$ puts both ends and~$v$ inside the pair.

This is the equality restriction of Section~\ref{sec:restrict}. Lemma~\ref{flag:toggle} bounds twice the squared change in action by~$U-U'$. Summing proves~\eqref{forest:spares}.

\paragraph{Combining the fibers.}
Off~$\Omega_{Y'}$, subtracting the residual term of~\eqref{forest:fibers} from~$2\|g\|_\eta^2$ leaves~$2\sigma g_Y^2$, by zero sum of~$z$. On an equal state write~$h=g_Y$, $d_i=d_{\{a,c_i\}}$ for its two choices and~$z=(s,-s)$. Then~$\sigma=1$, $g_{Y'}=h+d_1+d_2$ and
\begin{equation*}
 2\|g\|_\eta^2-\|z\|_\eta^2
 =2h^2+2g_{Y'}^2-2(d_1^2+d_2^2)+2(s+d_1-d_2)^2\,.
\end{equation*}
The negative squares are exactly those paid for in~\eqref{forest:spares}. Summing and using induction on~$Y,Y'$ gives
\begin{equation*}
 2\|g\|^2-\sum_\eta\frac{2\sigma}{b(\eta)}\|z\|_\eta^2
 \ge \sigma\Phi_Y+\Phi_{Y'}-2\sum_p\|d_p\|^2\ge\Psi\,.
\end{equation*}
Together with~\eqref{forest:fibers} this proves Lemma~\ref{forest:curvature}. \hfill\qedsymbol
\section{Averaging the hard constraints}\label{sec:averaging-proof}

Given a coloring, every restriction that would exclude it must be absent. The remaining flags are independent. This lets us average the signed inequality over all the flags at once.

\begin{proof}[Proof of Theorem~\ref{flag:gap}]
Begin with distinct subset sums and extend~$f$ to the full product. Write each restriction as a bit~$R$ equal to one when an edge is imposed or a list entry is deleted. Let~$C_R$ be the set of incident sites, either the two endpoints or the site of the deleted entry. Write~$J_C(F)=\sum_{i\in C}J_i(F)$. Fix the other bits, and let~$F_0,F_1$ be the instances without and with this restriction. We claim
\begin{equation}\label{eq:insert}
 2\sum_{x\in\Omega_{F_1}}\bigl(L_{F_0}f(x)-L_{F_1}f(x)\bigr)^2
 \le J_{C_R}(F_0)-J_{C_R}(F_1)\,.
\end{equation}

At a surviving state an edge~$ij$ can change only the pair~$\{x_i,x_j\}$, and a deletion of color~$b$ at~$i$ can change only~$\{x_i,b\}$. For every other pair the whole old cube through that state survives with unchanged action. Thus the square on the left is the sum of the squares for the separate pairs.

Deleting a list entry freezes the affected sign on one half if it was free. Adding an edge imposes the opposite-color restriction of Section~\ref{sec:restrict}. Summing Lemma~\ref{flag:toggle} over cubes and pairs proves~\eqref{eq:insert}.

\paragraph{Variance on independent bits.}\phantomsection\label{prf:bits}
For independent bits~$Y$ and a function~$g$ of them,
\begin{equation*}
 \Var g\le\sum_i\E\Var(g\mid Y_{-i})\,.
\end{equation*}
Indeed, omit deterministic bits and expand~$g$ in products of the centered bits. These products form an orthogonal basis by independence and dimension. The squared norm of each nonconstant term enters once on the left and once for each of its bits on the right.

Put~$U=(L_F f)(X)$ under~\eqref{eq:joint}. Given~$X$, the flags are independent. Write~$r_R=\E_\rho R$. Only colorings surviving both choices of~$R$ contribute to its conditional variance. Thus
\begin{align*}
 2Z\E\Var(U\mid X)
 &\le 2Z\sum_R\E\Var(U\mid X,F_{-R})\\
 &=2\sum_R r_R(1-r_R)\E_{\rho_{-R}}
    \sum_{x\in\Omega_{F_1}}\bigl(L_{F_0}f(x)-L_{F_1}f(x)\bigr)^2\\
 &\le\sum_R\Cov_\rho(-R,J_{C_R})=\sum_i\Cov_\rho(\sigma_i,J_i)\,.
\end{align*}
The last line uses~\eqref{eq:insert} and~$\sigma_i(F)=|L_i|-\sum_{R:\,i\in C_R}R$. In particular, the decrease in current at the affected sites pays for the variance lost in averaging the operator.

Indeed~$\E_\rho\|L_Ff\|_F^2=Z\|\bar Lf\|_\pi^2+Z\E\Var(U\mid X)$. Average~\eqref{forest:phi} under~$\rho$ and subtract the variance bound above. Since~$\E_\rho\sigma_i=s_i$, writing~$\bar J_i=\E_\rho J_i(F)$ and using~\eqref{eq:currents} and zero current at pins gives
\begin{equation}\label{flag:average}
 2Z\|\bar L f\|_\pi^2\ge\sum_i s_i\bar J_i
 \ge\alpha \sum_i w_i\bar J_i
 =\alpha Z\langle f,\bar Lf\rangle_\pi\,.
\end{equation}
Approximate arbitrary positive masses from below by masses with distinct subset sums. This excludes only finitely many hyperplanes and preserves the hypothesis. The outer expressions are continuous by~\eqref{eq:min-mass}. Every positive eigenvalue of~$\bar L$ is therefore at least~$\alpha/2$.

\paragraph{Returning to hard edges.}
First take every~$\beta_e>0$. With positive prior probability all edges are absent and every color is kept. This instance has the whole product as its coloring space. By~\eqref{eq:joint-energy} a function of zero energy has zero energy in this instance, hence is invariant under every singleton flip. Thus the kernel consists of constants. The eigenvalue estimate proves the first bound in~\eqref{eq:forest-master}.

For general factors replace~$p_e$ by~$(1-\varepsilon)p_e$. This only increases the spares. In~\eqref{eq:joint-energy} the counting terms are fixed and only the prior probabilities change. Passing to the limit~$\varepsilon\downarrow0$ gives the same variance bound, since~$Z>0$.
\end{proof}

\subsection{Revealing the constraints}

One further consequence quantifies the variance left when we reveal the entire hard instance.

\begin{corollary}\label{cor:flags}
If~$s_i\ge s>0$ at every unpinned site, then under~\eqref{eq:joint}
\begin{equation}\label{eq:flags}
 \E\Var(f(X)\mid F)\ge\frac{s}{s+2}\Var_\pi f\,.
\end{equation}
\end{corollary}
\begin{proof}
Put~$H=\E[f\mid F]$, $g=\E[H\mid X]$. For each pair~$p$ let~$F_p$ consist of the edge flags within its support and both entry flags at those sites. Given~$X$, each random flag lies in just one group. Thus~$g_p=\E[H\mid X,F_p]$ have conditionally orthogonal differences~$g_p-g$.

For fixed~$F$, $g_p$ is constant on every~$p$-cube. Indeed~$F_p$ stays fixed, boundary edges remain bichromatic and the conditional laws of the other flags agree. At unit site masses~$G_p$ kills constants and all its multipliers lie in~$[0,1]$ by~\eqref{eq:min-mass}. Its quadratic form at~$g$ thus equals that at~$g-g_p$ and is bounded by the squared norm of this difference. By Theorem~\ref{flag:gap},
\begin{equation*}
 \tfrac{s}{2}\Var g\le\langle g,\bar Lg\rangle_\pi
 \le\sum_p\E(g_p-g)^2\le\E\Var(H\mid X)=\Var H-\Var g\,.
\end{equation*}
Now~$(\Var H)^2=\Cov(f,g)^2\le\Var_\pi f\Var g$, whence~$\Var H\le2\Var_\pi f/(s+2)$. Subtract this from~$\Var_\pi f$.
\end{proof}

The left side of~\eqref{eq:flags} is the Dirichlet form for drawing~$F$ given~$X$ and then a uniform coloring given~$F$. Thus this chain has gap at least~$s/(s+2)$, regardless of the cost of the second draw.
\section{What can local observations explain?}\label{sec:projection}

Observing the color at a vertex gives information about its neighbors. With many observations the information can overlap. The forest inequality bounds this overlap by charging each observation to the sites it reads. We will use the result for single sites and for the overlapping observations given by edges.

\begin{theorem}[Local observations]\label{thm:observations}
In~\eqref{eq:weighted-law} assume~$s_i\ge0$ at all unpinned sites. Take any finite family of nonempty sets~$S$ of unpinned sites, allowing repetitions, and numbers~$t_S>0$ such that
\begin{equation}\label{eq:capacity}
  \sum_{S\ni i}t_S\le s_i\qquad\text{at each unpinned site }i\,.
\end{equation}
With~$q_S=|\bigcup_{i\in S}L_i|$, put~$c_{\{i\}}=A_i$ and~$c_S=q_S\min(|S|,q_S-1)$ for~$|S|\ge2$. Then
\begin{align}
  \Var_\pi\biggl(\sum_S u_S(X_S)\biggr)
    &\le\sum_S\frac{c_S}{t_S}\Var_\pi u_S(X_S)\,,\label{eq:sum-local}\\
  \sum_S\frac{t_S}{c_S}\Var_\pi\E_\pi[f\mid X_S]
    &\le\Var_\pi f\,.\label{eq:project-local}
\end{align}
A function of the observed tuple may replace~$X_S$ in the conditioning.
\end{theorem}

\begin{proof}
First suppose the effective spares are strictly positive off the pins. Give each unpinned site mass~$s_i$ and each pin mass one. Fix a flag instance and a mode~$k$ marking a lightest tree~$T$. A summand with~$S\cap T=\varnothing$ has zero coefficient, since reversing~$T$ fixes it and negates~$\psi_k$. For the remaining summands~$\sum_{S\colon S\cap T\ne\varnothing}t_S\le W_T$. Hence
\begin{equation*}
 \frac1{a_k}\biggl\langle\sum_S u_S,\psi_k\biggr\rangle_F^2
 \le\sum_S\frac{\langle u_S,\psi_k\rangle_F^2}{t_S}\,.
\end{equation*}
Sum over modes and use Theorem~\ref{flag:gap} with~$\alpha=1$. On each cube Parseval identifies the sum over nonempty markings with the variance times the size of the cube. Thus, writing~$O_p(F,X)$ for the cube containing~$X$ and~$\Var_O$ for uniform variance on~$O$, we have
\begin{equation}\label{eq:cube-local}
 \Var_\pi\biggl(\sum_Su_S\biggr)\le\sum_S\frac{Q(u_S)}{t_S}\,,
 \qquad Q(u)=2\E\sum_p\Var_{O_p(F,X)}u\,.
\end{equation}
This estimate persists at zero spare. Replace~$p_e$ by~$(1-\varepsilon)p_e$ for~$\varepsilon>0$. At a zero-spare unpinned site the effective spare becomes~$\varepsilon A_i>0$. Every~$t_S$ remains admissible. Extend the functions arbitrarily to the product of the lists and pass to the limit in the finite sums in~\eqref{eq:cube-local}.

\paragraph{One position in a pair.}
Fix~$S$ and center~$u=u_S$. The positions of~$S$ using a pair~$p$ are the same throughout a~$p$-cube. A pair meeting no position contributes nothing. If it meets just~$i$, fix~$z=X_{S\setminus\{i\}}$. The pair must lie in~$D=L_i\setminus\{z_j:j\in S\setminus\{i\}\}$ to contribute. For~$a\in D$ put
\begin{equation*}
  u_a=u(a,z)\,,\qquad h_a=h_i(a)\,,\qquad
  m_a=\pi(X_i=a,\,X_{S\setminus\{i\}}=z)\,.
\end{equation*}
For~$p=\{a,b\}$ a nonzero variance requires the component of~$i$ to be active. Summing over the eligible flags and cubes for fixed~$i,z,a,b$, the two orientations have equal total mass by the flip symmetry of~\eqref{eq:joint}. Each total is at most~$\min(m_a h_b,m_b h_a)$. Indeed on the~$a$ side the unused entry~$b$ must have survived, and conversely. The cube variance is then~$(u_a-u_b)^2/4$. Including the factor two in~$Q$, we obtain the bound
\begin{equation*}
 \sum_{a<b\text{ in }D}\min(m_a h_b,m_b h_a)(u_a-u_b)^2
 \le \biggl(\sum_{a\in D}h_a\biggr)\sum_{a\in D}m_a u_a^2\,.
\end{equation*}
To see this, take~$D_t=\{a\in D:m_a/h_a\ge t\}$ and integrate
\begin{equation*}
 \sum_{a<b\text{ in }D_t} h_a h_b(u_a-u_b)^2
 =\biggl(\sum_{D_t}h_a\biggr)\sum_{D_t}h_a u_a^2
  -\biggl(\sum_{D_t}h_a u_a\biggr)^2
\end{equation*}
over~$t\ge0$. This proves~$Q(u)\le A_i\Var_\pi u$ for a singleton.

\paragraph{Several positions.}
A pair involving a color outside the union of the observed lists cannot change the tuple. At each tuple let~$k_p$ count the positions using~$p$ among pairs from the palette of size~$q_S$. For~$k_p\ge2$ bound the cube variance by its second moment. This charges the squared value at the tuple, times its probability, a factor~$2\le k_p$. For~$k_p=1$ group the pairs by their unique position~$i$. The previous calculation charges at most~$|D|$ for this group. One color of~$D$ is the current color at~$i$, and every other color in~$D$ forms a pair in the group. Thus the total multiplier is at most
\begin{equation*}
 |S|+\sum_p k_p= q_S|S|\,.
\end{equation*}
Using the second moment for every pair also gives~$q_S(q_S-1)$. This proves~\eqref{eq:sum-local}.

For~\eqref{eq:project-local}, take~$u_S=(t_S/c_S)\E_\pi[f-\E_\pi f\mid X_S]$. The right side of~\eqref{eq:sum-local} now equals~$\Cov_\pi(f,\sum_Su_S)$ and also the left side of~\eqref{eq:project-local}. Cauchy--Schwarz gives the bound. Conditioning on a function of the tuple can only reduce the explained variance.
\end{proof}

\subsection{Products of local observations}\label{sec:products}

An observation of several sites may also be a product of one-site functions. The same cost as for a sum suffices when each factor lies in~$[0,1]$. The companion paper~\cite{Beyond} applies this estimate to distinct labels on a boundary clique, for the algorithm of Theorem~\ref{thm:branching}.

\begin{proposition}[Nonlinear observations]\label{prop:nonlinear}
Under the hypotheses of Theorem~\ref{thm:observations}, let~$J$ index any subfamily of the singleton observations, and let~$\Phi$ be separately~$1$-Lipschitz on the product of their ranges. In~\eqref{eq:sum-local} one may replace the sum of these observations by~$\Phi((u_j)_{j\in J})$, leaving the right side unchanged. In particular, for functions~$g_i$ with values in~$[0,1]$ on unpinned sites of positive spare,
\begin{equation}\label{eq:product-local}
 \Var_\pi\Bigl(\prod_i g_i(X_i)\Bigr)
 \le \sum_i\frac{A_i}{s_i}\Var_\pi g_i(X_i)\,.
\end{equation}
\end{proposition}

\begin{proof}
Write~$U=\Phi((u_j)_{j\in J})$ and let~$i_j$ be the site of observation~$j$. In the proof of~\eqref{eq:cube-local} reserve~$b_T=\sum_{j\in J:\,i_j\in T}t_j$ for~$U$ at the lightest marked tree~$T$. Together with the weights of the remaining observations meeting~$T$, this uses at most~$W_T$. If~$b_T=0$ the coefficient of~$U$ vanishes. Otherwise Cauchy--Schwarz charges its squared coefficient divided by~$b_T$.

On a fixed cube~$O$, break ties between trees of equal mass consistently and let~$C_I$ be the lightest tree in a nonempty marking~$I$. Use the uniform law and write~$\widehat U(I)$ for the coefficient of the product of signs indexed by~$I$. The modes charged to~$T$ all mark it. Parseval applied to the odd part in that sign and the Lipschitz assumption give
\begin{equation*}
 \sum_{I:\,C_I=T}\frac{\widehat U(I)^2}{b_T}
 \le \frac{\E_O (U(X)-U(X^T))^2}{4b_T}
 \le\sum_{j\in J:\,i_j\in T}
       \frac{\E_O(u_j(X)-u_j(X^T))^2}{4t_j}\,.
\end{equation*}
Each~$u_j$ reads at most one free sign. Summing over~$T$ therefore recovers exactly~$\sum_{j\in J}\Var_O(u_j)/t_j$. This gives~\eqref{eq:cube-local} with the new left side, and the rest of that proof, including the limit at zero spare, applies unchanged. For~\eqref{eq:product-local} take~$t_i=s_i$ and use multiplication on the unit cube.
\end{proof}
\subsection{One-site consequences}

For proper list colorings with~$\sigma_i\ge1$, choose singleton observations of weight~$\sigma_i$ at sites with at least two colors. Sites with singleton lists have zero variance. We obtain
\begin{equation}\label{eq:si}
 \sum_i\frac{\sigma_i}{\ell_i}\Var\E[g\mid X_i]\le\Var g\,.
\end{equation}
This is a weighted form of spectral independence~\cite{ALO,CGSV21,FGYZ}. It holds after every feasible pinning. A short deletion argument converts it to a useful bound at small degree.

\begin{corollary}\label{forest:prop}
For~$n\ge1$ and~$\sigma_i\ge2$ everywhere, the uniform law on proper list colorings satisfies
\begin{equation}\label{eq:small}
 \Var g\le\biggl(\sum_i 2^{d_i}\biggr)D(g)\le n2^\Delta D(g)\,.
\end{equation}
\end{corollary}

\begin{proof}
Use induction on~$n$, with~$D(g)=\Var g$ at~$n=1$. Each pinning removes one site and lowers the degrees of its neighbors. We measure this decrease by
\begin{equation*}
  F(G)=\sum_i a_i\,,\qquad a_i=2^{d_i}\,,\qquad
  r_i=\frac{2}{d_i+2}\,,\qquad R=\sum_i r_i\,.
\end{equation*}
Here~$r_i\le\sigma_i/\ell_i$ since~$d_i(\sigma_i-2)\ge0$. Deleting~$i$ removes~$a_i$ and halves each neighbor term. Using~$r_i(1+d_i/2)=1$ and grouping by unordered edges gives
\begin{equation*}
  \sum_i r_i\bigl(F(G)-F(G-i)\bigr)-F(G)
  =\frac12\sum_{ij\in E}(r_i-r_j)(a_j-a_i)\ge0\,,
\end{equation*}
since~$r_i$ decreases and~$a_i$ increases with degree.

For~$n\ge2$ we have~$R\ge2n/(n+1)>1$. By~\eqref{eq:si}, total variance and induction after pinning,
\begin{equation*}
  (R-1)\Var g\le\sum_i r_i\E\Var(g\mid X_i)
  \le\sum_j\biggl(\sum_{i\ne j}r_iF(G-i)\biggr)D_j(g)\,.
\end{equation*}
Indeed, two spares persist under each pinning. For~$j\ne i$ the conditioning on~$X_{-j}$ already includes~$X_i$, so the energy at~$j$ averages back to~$D_j(g)=\E\Var(g\mid X_{-j})$. By the deletion estimate each coefficient is at most~$\sum_i r_iF(G-i)\le(R-1)F(G)$. Divide by~$R-1$ and use~$F(G)\le n2^\Delta$.
\end{proof}

\paragraph{Pinning all but~$k$ sites.}
Under Theorem~\ref{thm:observations}, take a set~$R$ of unpinned sites with~$s_i\ge A_i/k$ for a positive integer~$k$. For~$U\subseteq R$ put~$V(U)=\E\Var(g\mid X_{R\setminus U})$. Then
\begin{equation}\label{eq:leave-k}
 \Var g\le\sum_{\substack{U\subseteq R\\ |U|=\min(k,|R|)}} V(U)\,.
\end{equation}
Indeed, if~$|R|>k$, the singleton case of~\eqref{eq:project-local} gives
$(|R|-k)\Var g\le\sum_{i\in R}V(R\setminus\{i\})$.
Pin~$i$ and induct, since the spare condition persists. Each final~$k$-set is counted once for every first pin outside it, exactly~$|R|-k$ times.

\section{From trees to single vertices}\label{sec:comparison}

The two routes in Figure~\ref{fig:routing} have the same endpoints. A single exchange on a clique takes just three one-site changes if an unused color is available. The difficulty is that many exchanges may call for the same change. We measure their total cost by comparing two sums.

For ordinary colorings write~$\Delta_T f=f(X^T)-f(X)$. In the first sum below each directed flip of a whole two-color tree occurs once. In the second we keep only trees of size one.
\begin{equation}\label{eq:forms}
 \Etree(f)=\frac1{2nq}\E_\mu\sum_p\sum_{T\in\mathcal T_p(X)}(\Delta_T f)^2\,,
 \qquad
 \Eone(f)=\frac1{2nq}\E_\mu\sum_p\sum_{\substack{T\in\mathcal T_p(X)\\ |T|=1}}(\Delta_T f)^2\,.
\end{equation}
A proposal changes a color precisely when the selected vertex is a singleton component for its old and proposed colors. The rank test in the tree-flip chain~$K$ leaves one proposal for each tree, and the holding coin halves its probability. Thus
\begin{equation*}
 \Eone(f)=\langle f,(\Id-M)f\rangle_\mu\,,
 \qquad \Etree(f)=2\langle f,(\Id-K)f\rangle_\mu\,.
\end{equation*}

On~$K_n$ with~$q=n+1$, let~$f(X)=u(X_v)$ for a fixed vertex~$v$. Of the~$n$ colors other than~$X_v$, one is missing and the other~$n-1$ occur at distinct neighbors. Each gives a flip through~$v$. Conditional on~$X_v$, the missing color is uniform among these~$n$ choices. Only this color gives a one-vertex flip. Consequently
\begin{equation*}
 \Etree(f)=n\,\Eone(f)\,.
\end{equation*}
For nonconstant~$u$ the ratio grows linearly, even though the length of each route is three.

\paragraph{The comparison.}
We will prove in Part~\ref{part:endpoint} that there are absolute constants~$B,d>0$ such that on every finite simple graph with the full palette~$[q]$,
\begin{equation}\label{eq:one}
 \Etree(f)\le B_n\,\Eone(f)\qquad\text{for every~$f$ if~$q\ge\Delta+2$}\,,\qquad B_n=Bn^d\,.
\end{equation}
With a single spare the right side can vanish for all~$f$ on a clique. With two spares we first explain why~\eqref{eq:one} suffices for Theorem~\ref{thm:main}.

For~$R=q/(q-\Delta)$ we have
\begin{equation}\label{eq:tree-both}
 \Var_\mu f\le nR\,\Etree(f)\,,\qquad \Etree(f)\le2\Var_\mu f\,.
\end{equation}
The first inequality follows from~\eqref{eq:tree} since~$\sigma_T\ge q-\Delta$. For the second, center~$f$ and use~$(a-b)^2\le2a^2+2b^2$. The map sending a directed flip to its reverse preserves weight, and at most~$n(q-1)$ flips are available at a coloring.

\subsection{Comparison and coverage}\label{sec:coverage}

We will use the same estimate for the initial part of the trajectory in several applications. Take finite lists of sizes~$\ell_i$, unit activities and edge factors~$\beta_e\in[0,1]$. Write
\begin{equation}\label{eq:effective-parameters}
 D_i=\sum_{e\ni i}p_e,\qquad D=\max_i D_i,\qquad
 S=\min_i(\ell_i-D_i)>0,\qquad 1+D/S\le r\,.
\end{equation}

\paragraph{The two updates.}
In this notation~$\ell_i/(\ell_i-D_i)\le r$. Put~$s_i=\ell_i-D_i$. Heat bath~$P_i$ resamples~$i$ conditionally on its exterior. The proposal~$M_i$ chooses~$a$ uniformly in~$L_i$ and accepts it with probability~$\prod_{j\sim i:\,X_j=a} \beta_{ij}$. Summing over~$a$ loses at most~$D_i$ units of weight. Given acceptance we have exactly the heat bath. Thus on each fiber
\begin{equation}\label{eq:metropolis}
 M_i=(1-a_i)\Id+a_iP_i,\qquad 1\ge a_i\ge s_i/\ell_i\ge1/r\,,
\end{equation}
where~$a_i$ is the acceptance probability on that fiber. Both operators are positive semidefinite and self-adjoint, as~$P_i$ projects onto the constants there. For ordinary colorings their uniform averages are precisely~$P$ and~$M$, with~$r=q/(q-\Delta)$.

\begin{lemma}[Covering the sites]\label{lem:last}
At each step choose a fresh uniform site. Use the proposal there, or resample the site alone or together with one neighbor. The rule for choosing the update and the neighbor is independent of the colors. From any supported start, at every integer time~$u\ge nr\log(2n/\delta)$ the law has a component of weight at least~$1-\delta/2$ with density at most~$2r^n$ relative to equilibrium.
\end{lemma}

\begin{proof}
Count a resampling as an acceptance at every site involved. Fix a supported target~$z$. At any time the probability that every site in~$A$ has accepted and currently agrees with~$z$ is at most
\[
 L(A)=\frac{\prod_{ij\in E[A]:\,z_i=z_j} \beta_{ij}}{\prod_{i\in A}s_i}.
\]
This holds initially. For the induction condition on the choice of sites. If a resampled block meets~$A$ in~$C$, the event must have held before the update on~$A\setminus C$. Even after fixing the new colors outside~$C$, the probability of assigning~$z_C$ is at most~$L(A)/L(A\setminus C)$. Indeed the numerator keeps only monochromatic edges in~$A$ touching~$C$. The normalizing sum is at least~$\prod_{i\in C}s_i$ by summing out one site at a time.

A proposal at~$i\in A$ contributes at most~$(1-s_i/\ell_i)L(A)$ on rejection. Acceptance requires the previous event on~$A\setminus\{i\}$ and a proposal of~$z_i$. Keeping just its edge factors inside~$A$ bounds this contribution by~$(s_i/\ell_i)L(A)$. Updates outside~$A$ leave the event unchanged.

The probability that any site has yet to accept is at most~$n\exp(-u/(nr))\le\delta/2$. Take~$A=V$ and condition on coverage. The density bound follows from~$Z\le\prod_i\ell_i$.
\end{proof}

\paragraph{Reduction of Theorem~\ref{thm:main}.}\phantomsection\label{prf:reduce}
Return to ordinary colorings with~$q\ge\Delta+2$, so~$r=R\le n$. On averaging~\eqref{eq:metropolis} over sites we obtain
\begin{equation}\label{eq:single-energy}
 \Eone(f)\le D(f)/n=\langle f,(\Id-P)f\rangle_\mu\le R\,\Eone(f)\,.
\end{equation}
If~\eqref{eq:one} holds, then~\eqref{eq:tree-both} gives~$\Var_\mu f\le nR B_n\Eone(f)$. Both chains therefore have spectral gap at least~$1/(nR B_n)$.

Starting the spectral estimate at a single coloring would introduce its reciprocal stationary mass, which can be arbitrarily large even at fixed~$n$. Instead take the first integer~$u\ge nR\log(2n/\delta)$ and apply Lemma~\ref{lem:last}. The centered density of the retained component has~$L^2(\mu)$ norm at most~$\sqrt{2R^n}$. As in~\eqref{eq:spectral-tv}, after~$t$ further steps the full distance is at most
\begin{equation*}
 \delta/2+R^{n/2}\exp\bigl(-t/(nR B_n)\bigr)\,.
\end{equation*}
It suffices to take the first integer~$t\ge nR B_n\log(2R^{n/2}/\delta)$. Since~$R\le n$, we have~$u+t\le A n^C\log(1/\delta)$ for absolute~$A,C$. This proves the reduction.

The \hyperref[part:endpoint]{last part of the main text} will establish~\eqref{eq:one}. We first use the forest inequality in settings where discarding the larger trees can leave no moves at all.

\part{Counting with no spare colors}\label{part:count}
\section{Counting with private blanks}\label{sec:count}

We prove Theorem~\ref{thm:potts}(i) and deduce Theorem~\ref{thm:count}, using only Part~\ref{part:trees}. A private blank at each site, of activity~$\lambda>0$, raises its effective spare by~$\lambda$. The forest inequality then gives a sampler. How small must~$\lambda$ be for this to give the count without blanks?

On one edge with identical singleton lists the full assignment weighs~$\beta_e$, while the two assignments with one blank weigh~$2\lambda$ together. Taking~$\lambda$ below the least positive edge factor could make sampling exponentially expensive. We develop two ingredients, an estimator with blanks and a walk for filling one blank. The algorithm first separates the small edge factors and tests for a zero count. Only then does it use the estimator.
\subsection{Sampling with private blanks}

Let~$Q=|\bigcup_i L_i|$ for the original input and give the public colors distinct ranks in~$[Q]$. Keep this palette for every subproblem, even when some of its colors disappear. Consider a call on~$h\ge1$ sites with public lists contained in~$[Q]$, $m'$ edges, factors~$\beta_e\in[0,1]$ and public lists satisfying~$\ell_i\ge\sum_{e\ni i}p_e$, where~$p_e=1-\beta_e$. Choose~$0<\lambda\le1$ and put~$\lambda_i=\lambda$ at every free site. We may pin any sites to their private blanks~$b_i$ by replacing their public lists by~$\varnothing$ and setting~$\lambda_i=1$. Keep all incident edges. For~$x_i\in L_i\cup\{b_i\}$ with these modified lists, write
\begin{equation*}
  W(x)=\prod_{i\colon x_i=b_i}\lambda_i\prod_{e=ij\colon x_i=x_j}\beta_e\,,\qquad
  Z_\lambda=\sum_x W(x)\,,\qquad
  \pi(x)=\frac{W(x)}{Z_\lambda}\,.
\end{equation*}
The all-blank assignment~$\bot$ has weight~$\prod_i\lambda_i>0$.

\paragraph{One step.}
Pad the~$Q+h$ labels to an alphabet of size~$2^r$ with~$r=\lceil\log_2(Q+h)\rceil$. Draw the flags~$F$ conditional on the current assignment~$x$ as in~\eqref{eq:joint}. Omit monochromatic edges and enable used blanks. Draw the other flags independently, imposing edge~$e$ with probability~$p_e$ and enabling~$b_i$ with probability~$\lambda_i$.

Hold with probability~$1/2$. Otherwise draw two independent uniform labels. For distinct labels refresh \emph{every} active tree of that pair in~$F$, independently and fairly. Repeated labels do nothing. One independent bit per site suffices, using the bit of the least vertex of each tree. The new coloring stays in~$\Omega_F$, hence in the support since every instance drawn has positive prior probability.

\begin{lemma}[Ideal sampler]\label{count:ideal}
For every choice of pins this chain is lazy, reversible for~$\pi$ and irreducible, with gap at least~$\lambda/(2\cdot4^r)$. The same holds if only trees of size at most a common independent threshold~$K$ are refreshed, with~$\Prb(K\ge j)=1/j$ for~$1\le j\le h$. This latter kernel is~$\Id-\bar L/4^r$ at unit site masses.
\end{lemma}

\begin{proof}
For fixed~$F$ each unordered pair is attempted with probability~$4^{-r}$. In its orientation cube, refreshing every sign erases every nonconstant product of signs. With the threshold, a product marking trees~$I$ is erased with probability~$1/\min_{T\in I}|T|$, exactly the multiplier in~\eqref{eq:min-mass}. Thus the threshold kernel given~$F$ is~$\Id-L_F/4^r$ and the full refresh has at least its Dirichlet form. Both kernels are symmetric on~$\Omega_F$. Averaging by~\eqref{eq:joint-energy} proves reversibility and the kernel identity. Every unpinned effective spare is at least~$\lambda$. Theorem~\ref{flag:gap} gives the gap bound for both chains, hence irreducibility.
\end{proof}
\subsection{Sampling with fair bits}

\begin{lemma}[Random bits]\label{count:bits}
Under the hypotheses of Lemma~\ref{count:ideal}, including any choice of pins, let~$0<\psi\le1$ and take an integer
\begin{equation*}
 t\ge\frac{2\cdot4^r}{\lambda}
  \left(h\log\frac{Q+1}{\lambda}+2\log\frac2\psi\right)\,.
\end{equation*}
A sample within total variation~$\psi$ of~$\pi$ needs at most~$t(9+2r)$ independent fair bits in expectation. Alternatively, for any integer~$D$ with~$2^D\ge2t(m'+h)/\psi$, a fixed tape of~$t((m'+h)D+1+2r+h)$ bits suffices.
\end{lemma}

\begin{proof}
Start the full refresh chain at~$\bot$. Every assignment has weight at most one and there are at most~$(Q+1)^h$ of them, so~$\pi(\bot)\ge(\lambda/(Q+1))^h$. Laziness gives nonnegative spectrum. The gap bound and~\eqref{eq:spectral-tv} give error at most~$\psi/2$ after~$t$ ideal steps.

Draw the holding coin and the two labels first. Only sites using the chosen pair require blank flags or orientation bits, and only edges displaying its two distinct colors require edge flags. Given the current state, the expected numbers of these sites and edges are at most~$2h/2^r\le2$ and~$2m'/4^r\le1$, respectively. Each flag can be drawn by comparing a fresh random binary expansion to its probability. After~$j$ bits at most one interval of length~$2^{-j}$ remains undecided, so this takes at most two bits in expectation. Including one orientation bit per relevant site gives at most~$1+2r+2(2+1)+2$ bits per step in expectation.

For the fixed tape reserve~$D$ bits per flag and one bit per site in addition to the coin and labels. Ignore unused bits. Round each flag probability down to a multiple of~$2^{-D}$. This preserves probabilities zero and one, so the chain stays in the support. Using the same binary expansions, the chance of any discrepancy from the ideal run is at most~$t(m'+h)2^{-D}\le\psi/2$.
\end{proof}
\subsection{Turning on the edges}

Jerrum~\cite[Section~3]{Jer95} estimated a product of ratios by adding one edge at a time. For the general relation between sampling and counting, see~\cite{JVV}. Here a blank may have probability only~$\lambda/(\lambda+Q)$. To avoid estimating such small probabilities, we insert the edges at one vertex together, using the spare to limit the loss in each step.

\begin{lemma}[Partial partition function]\label{count:partial}
Give every site a private blank of activity~$0<\lambda\le1$ and assume~$\ell_i\ge\sum_{e\ni i}p_e$. For~$0<a\le1$ and~$0<d<1$ there is an estimate~$\widehat Z_\lambda$, positive on every~tape,~with
\begin{equation*}
 \Prb\bigl(|\widehat Z_\lambda-Z_\lambda|\le aZ_\lambda\bigr)\ge1-d\,.
\end{equation*}
If~$hQ=0$, return~$\lambda^h$ without sampling. Otherwise set
\begin{equation*}
 k=\left\lceil\log_2(1+Q/\lambda)\right\rceil,\quad
 L=hk\,,\qquad J=\left\lceil\frac{32h}{a^2}\right\rceil,\qquad
 \psi=\frac1{24LJ}\,.
\end{equation*}
For any integer~$s\ge4\log(1/d)$ and~$t$ as in Lemma~\ref{count:bits} at accuracy~$\psi$, the estimate uses at most
\begin{equation*}
 12(2s+1)LJt(9+2r)
\end{equation*}
independent fair bits on every run.
\end{lemma}

\begin{proof}
Start with all edge factors equal to one, so the partition function is~$\prod_i(\ell_i+\lambda)$. Assign each edge to one of its endpoints. At each vertex~$v$ in turn, lower the factors of the edges assigned to it from one to their target values~$\beta_e$ in~$k$ steps. Write~$\gamma_e$ for the current factors. All intermediate systems satisfy the same effective degree condition.

Use the same schedule at each vertex. For an assigned edge set
\begin{equation*}
 \gamma_e(j)=\beta_e+(1-\beta_e)u_j\,,\qquad
 u_j=\frac{2^{k-j}-1}{2^k-1}\qquad(0\le j\le k)\,.
\end{equation*}
Thus~$u_0=1$, $u_k=0$ and~$u_{j-1}-2u_j=1/(2^k-1)\le\lambda/Q$.

Fix the colors off~$v$ and write~$P$ for the sum of~$1-\beta_e$ on the assigned edges. Summing only the activity at~$v$ and its incident edge weights over its possible colors gives
\begin{equation*}
 A_j=\lambda+\sum_{c\in L_v}\prod_{w\sim v:\,X_w=c}\gamma_{vw}(j)
 \ge\lambda+\ell_v-\sum_{e\ni v}(1-\gamma_e(j))\ge\lambda+P u_j\,,
\end{equation*}
where unassigned edges keep their current factors. Each edge can affect at most one term, by at most its own decrease. Since~$P\le Q$,
\begin{equation*}
 0\le A_{j-1}-A_j\le P(u_{j-1}-u_j)
 \le(\lambda+P u_{j-1})/2\le A_{j-1}/2\,.
\end{equation*}
Thus~$Y=A_j/A_{j-1}$ lies in~$[1/2,1]$. Averaging~$Y$ under the law before the step gives exactly the new partition function divided by the old one. Indeed the weight of each exterior is its unchanged factor times~$A_{j-1}$ before the step and times~$A_j$ afterwards.

\paragraph{One variance bound per vertex.}
For a fixed~$v$ write~$Z_j$ for the partition function at stage~$j$, $Y_j$ for the ratio above and~$\mu_j=Z_j/Z_{j-1}$ for its mean. The partition function is a polynomial in~$u$ with nonnegative coefficients, hence nondecreasing and convex on~$[0,1]$. Since~$u_j\le u_{j-1}/2$ and~$u_k=0$, we have~$2Z_j\le Z_{j-1}+Z_k$. Averaging~$(1-Y_j)(Y_j-1/2)\ge0$ now gives
\begin{equation*}
 \Var Y_j\le(1-\mu_j)(\mu_j-1/2)
 \le\frac{Z_k}{2}\left(\frac1{Z_j}-\frac1{Z_{j-1}}\right)\,.
\end{equation*}
Here~$\mu_j-1/2\le Z_k/(2Z_{j-1})$. Summing over all~$k$ stages gives at most~$1/2$, independently of their number.

\paragraph{Estimating the product.}
In one batch multiply the initial product by the sample means of the~$L$ ratios, using~$J$ independent samples for each and fresh bits throughout. With exact samples the estimate is unbiased. Since every mean is at least~$1/2$, independence and the variance bound give relative variance at most
\begin{equation*}
 \prod_{v,j}\left(1+\frac{\Var Y_j}{J\mu_j^2}\right)-1
 \le\exp(2h/J)-1\le a^2/8\,.
\end{equation*}
Thus the chance of relative error above~$a$ is at most~$1/8$ by Chebyshev's inequality.

Replace the samples one at a time by runs of the first sampler in Lemma~\ref{count:bits}. This adds at most~$LJ\psi=1/24$ to the failure probability. Cap the batch at~$12LJt(9+2r)$ bits, returning one on exhaustion. Markov's inequality charges at most~$1/12$ for exhaustion, giving a total failure probability at most~$1/4$.

Return the median of~$2s+1$ independent batches. If~$F$ counts failed batches, the probability of failure is at most
\begin{equation*}
 \Prb(F\ge s+1)\le\frac{\E 3^F}{3^{s+1}}
 \le\frac{(3/2)^{2s+1}}{3^{s+1}}\le\ee^{-s/4}\le d\,.\qedhere
\end{equation*}
\end{proof}
\section{A linear test for a blank}\label{sec:repair}

In a walk we represent every private blank by a single vacancy symbol, since the site determines the private label. A blank at~$v$ is blocked if all colors on~$L_v$ occur among its neighbors. When~$\ell_v\ge d_v$, this forces a bijection between the neighbors and~$L_v$. The blank can then move to \emph{any} neighbor by exchanging their tokens. Which walk should it follow?

For degree lists the classical results of Borodin~\cite{Bor} and Erd\H{o}s, Rubin and Taylor~\cite{ERT} guarantee colorability of every connected graph having a block other than a clique or an odd cycle. We need a quantitative statement about the given lists, including the exceptional graphs. Our test uses only the forced bijection. Its useful feature is that a short description of the walk suffices to reverse the repair.

\begin{lemma}[A family of walks]\label{count:repair}
Let~$H$ be a connected graph on~$u$ vertices with~$\ell_i\ge d_H(i)$. For every vertex~$r$ one can construct in polynomial time at most~$u$ walks from~$r$, each of at most~$u-1$ edges, with the following property.

Suppose~$H$ admits a proper list coloring. Place a blank at~$r$ and arbitrary listed colors elsewhere, allowing conflicts. For some walk in the family, the blank is blocked at every proper prefix and can be filled at the end. Each exchange moves the blank across an edge and creates no new monochromatic edge. The family depends only on~$H$, its lists and~$r$.
\end{lemma}

\begin{proof}
Fix a proper coloring~$y$ for the existence argument only. At a blocked vertex~$i$ move the blank to the unique neighbor carrying~$y_i$. This gives~$i$ its target color. All visited vertices left behind carry their target colors, so the next vertex is new by propriety of~$y$. We reach a fill within~$u$ visits. At each exchange the donor is the only neighbor with the incoming color and becomes blank, proving the assertion about monochromatic edges. This procedure may use a different walk for each assignment.

\paragraph{One linear equation per walk.}
Encode color~$a$ by~$2^{a-1}$ and the blank by zero. For a walk~$w$ from~$r$ to~$v$ perform its transpositions formally, even past a possible fill. Let~$a_w$ be the binary row selecting the original positions of the tokens now at the neighbors of~$v$. For the column~$X$ of original tokens, the final blank is blocked exactly when
\begin{equation}\label{eq:parity}
 a_w X=\sum_{a\in L_v}2^{a-1}\,.
\end{equation}
Indeed, the right side has~$\ell_v$ ones in binary. The left side adds~$d_v\le\ell_v$ powers of two. Any carry decreases the number of ones, so equality is possible only for the required bijection.

\paragraph{Choosing the walks.}
Process all starts together in increasing length, beginning with the trivial walks. At each start~$r$ retain a walk if its augmented row in~\eqref{eq:parity} is independent over~$\mathbb Q$ of the previously retained rows there. The coefficient at~$r$ vanishes since the initial blank ends at~$v$. Thus the rank is at most~$u$.

Form candidates of the next length by prepending each possible edge to the walks just retained. At each length the retained rows so far span every row through that length at its start. Indeed, prepending an edge exchanges two token columns and leaves the right side fixed. Applying this permutation to a representation of the suffix proves the assertion by induction. Stop at length~$u-1$. At most~$u^2$ walks are kept over all starts, each generating fewer than~$u$ candidates. Exact elimination takes polynomial time, since every minor is at most~$u!\,2^Q$ in absolute value by expansion in permutations, and the entries after pivoting are ratios of minors by the Schur complement formula.

By the target-color argument some test fails, so a retained one fails. Choose a shortest such walk. Every proper prefix passes, since otherwise a shorter retained test would fail. Thus all its exchanges are valid and the last blank can be filled.
\end{proof}

\paragraph{Deleting one vertex.}
Give the edges arbitrary factors in~$[0,1]$, still assuming colorability when all edges are hard. Erase a fixed vertex~$r$ and use a shortest successful walk to restore it to each assignment on~$H-r$, breaking ties and choosing the fill deterministically. Given the output and the walk index, erase the final color and undo the exchanges to recover the input. There are at most~$|C(r)|$ indices for the component of~$r$. No new conflict is created, so the weight cannot decrease. More generally, if other factors are present and each repair keeps at least a fraction~$b>0$ of the input weight, then
\begin{equation}\label{eq:vertex-delete}
 Z(H-r)\le |C(r)|\,Z(H)/b\,.
\end{equation}
Here the walks and components refer only to the graph on which the repair is performed.

\begin{corollary}[Decision and multiplicity]\label{count:family}
For any graph on~$h$ sites with lists of size at least the degree, colorability is decidable in polynomial time. If it is colorable and~$N_k$ counts proper partial colorings with exactly~$k$ blanks, then
\begin{equation}\label{eq:levels}
 (k+1)N_{k+1}\le (h-k)^2 N_k\qquad(0\le k<h)\,.
\end{equation}
\end{corollary}

\begin{proof}
In each component choose a root~$r$ and color the other vertices greedily in nonincreasing distance from~$r$. Each has a later neighbor. Try the walks on the resulting one-blank coloring. A success gives a full coloring and the lemma guarantees success whenever one exists.

For the bound, fix~$k$ other blank sites~$B$ and apply~\eqref{eq:vertex-delete} with~$b=1$ to~$H-B$, colorable by restriction. Summing over~$r\notin B$ costs~$\sum_C|C|^2\le(h-k)^2$ over the remaining components. On summing over~$B$, each input with~$k+1$ blanks is counted once per distinguished blank.
\end{proof}

The quadratic order cannot be reduced in general. On the path~$1,\ldots,h$ give vertex~$1$ list~$\{c_1\}$ and each subsequent vertex list~$\{c_{i-1},c_i\}$ for distinct~$c_i$. The full coloring is forced. With a blank at~$i$ the suffix can change once from using the preceding name to the current one, giving~$h-i+1$ possibilities. Thus~$N_1/N_0=h(h+1)/2$.
\section{Separating small edge factors}\label{sec:separate}

An edge factor can be exponentially small in its binary encoding length. We first treat all sufficiently small factors as hard constraints. On components where these constraints cannot all be met, a deterministic factor will account for the leading contribution. Only the colorable remainder will require sampling.

Fix~$0<\eta<1$ and let
\begin{equation}\label{eq:threshold}
 \theta=\frac{\eta}{64(n+1)(m+1)}\,,\qquad
 F=\{e:\beta_e<\theta\}\,,\qquad g_i=\ell_i-d_F(i)\,.
\end{equation}
Here~$F$ is a deterministic edge set. The effective degree condition gives
\begin{equation}\label{eq:room}
 \sum_{\substack{e\ni i\\e\notin F}}(1-\beta_e)
 \le g_i+\theta d_F(i)\,.
\end{equation}
Since~$\theta d_F(i)<1$ and~$g_i$ is integral, $g_i\ge0$. Call~$i$ tight if~$g_i=0$. Test every connected component of~$(V,F)$ by Corollary~\ref{count:family}. Write~$\mathcal C$ for those failing the test and~$R$ for the union of the others.

\subsection{Components that require a monochromatic edge}

Fix~$C\in\mathcal C$ on~$s$ vertices. Let~$Z_C$ denote the partition function using only the edges of~$F$ in this component, with their original factors. Let~$P_r$ be the number of proper partial colorings of the hard graph~$C$ with a single blank at~$r$. By greedy coloring towards~$r$, $P_r>0$. A blank in such a coloring is always blocked. Thus every vertex is tight, and exchanging the blank with any neighbor gives a bijection between the two one-blank spaces. Write~$P_C$ for their common size and~$S_C=\sum_{e\in E(C)} \beta_e$.

\begin{lemma}\label{count:failed}
The number~$P_C$ can be computed exactly in polynomial time and
\begin{equation}\label{eq:first-term}
 P_CS_C\le Z_C\le P_C S_C\,\exp((s-1)S_C)\,.
\end{equation}
\end{lemma}

\begin{proof}
Order the vertices by nonincreasing distance from~$r$. For each~$i\ne r$ let~$t_i$ be its number of later neighbors. Then
\begin{equation*}
 P_C=\prod_{i\ne r} t_i\,.
\end{equation*}
Indeed, every proper prefix extends greedily to a coloring except at~$r$. Just before processing~$i$, take such an extension and move its blank from~$r$ to~$i$ along a shortest path, changing no earlier vertex. At~$i$ the blank is blocked. Hence the earlier neighbors have distinct colors from~$L_i$. Exactly~$t_i$ choices remain, proving the formula.

For any edge~$e=ij$, precisely~$P_C$ assignments have~$e$ as their sole monochromatic edge. Erase the color at~$i$. The inverse gives~$i$ the color at~$j$, which occurs just once among the neighbors of~$i$ and is listed there. Since~$C$ has no proper coloring, this also counts all proper colorings of~$C-e$.

These assignments give the lower bound. For the upper bound first consider any colorable degree-list graph~$H$ on~$u$ vertices. Restore its factors one at a time, starting with all edges hard. Restoring~$\beta_e$ at~$e=ij$ multiplies the partition function by at most~$1+u \beta_e$. Indeed, erase~$i$ from each newly admitted assignment. Its color is remembered at~$j$ and its weight is at most~$\beta_e$ times the remaining weight. By~\eqref{eq:vertex-delete} with~$b=1$, the partition function off~$i$ is at most~$u$ times the previous one.

Every assignment of~$C$ has a monochromatic edge. Erasing one endpoint as above and applying the colorable bound to~$C-i$, which has~$P_C$ proper colorings, gives
\begin{equation*}
 Z_C\le\sum_{e=ij\in E(C)} \beta_e Z(C-i)
 \le S_C P_C \exp((s-1)S_C)\,,
\end{equation*}
where one endpoint per edge is fixed in advance. This also covers an isolated vertex with empty list, for which~$P_C=1$ and~$S_C=0$.
\end{proof}

\paragraph{Exact zero test.}
Return zero if any~$S_C=0$. The lemma shows that no assignment can then have positive weight. Otherwise color~$R$ properly on~$F[R]$ and use exactly one positive-factor monochromatic edge in each failed component. Every edge outside~$F$ has positive factor, so this gives a positive-weight assignment.

\subsection{The colorable remainder}

Set~$\beta_e=1$ on edges outside~$F$ incident to any tight vertex. By~\eqref{eq:room} the removed penalties~$1-\beta_e$ sum to at most~$2m\theta$. This can only decrease effective degrees. The failed components now separate from one another and from~$R$. Let~$Z_R$ be the modified partition function on~$R$. Using~$\prod_j(1-a_j)\ge1-\sum_j a_j$ for~$a_j\in[0,1]$ gives
\begin{equation}\label{eq:separate}
 (1-2m\theta)Z_R\prod_{C\in\mathcal C}Z_C\le Z\le Z_R\prod_{C\in\mathcal C}Z_C\,.
\end{equation}

\begin{lemma}\label{count:weighted}
Let~$Z_{R,\lambda}$ be the partial partition function with blank activity~$\lambda$ on this modified instance. Then
\begin{equation*}
 Z_R\le Z_{R,\lambda}\le \exp(2\lambda n^2/\theta)\,Z_R\,.
\end{equation*}
\end{lemma}

\begin{proof}
For~$U\subseteq R$ let~$Z(U)$ be the partition function on the induced graph with the modified factors. Fix any~$r\in U$. Restore a blank at~$r$ using the walk on~$F[U]$, colorable by restriction. The input can already have monochromatic edges in~$F$. Each blocked site has~$\ell_i=d_{F[U]}(i)$ and hence was tight in~$F$. The exchange creates no new monochromatic edge of~$F$, and all factors outside~$F$ incident to this site are one. Blanking the donor can only increase the weight.

At a successful visit to a tight site, a fill avoiding conflicts in~$F$ costs nothing. Otherwise there are at least~$g_i\ge1$ colors avoiding these conflicts at the receiving site~$i$. Each edge outside~$F$ charges its penalty to at most one of them. By~\eqref{eq:room} some color therefore incurs factors~$b_j\in[\theta,1]$ with~$\sum_j(1-b_j)\le 1+\theta\Delta$. For any such factors,
\begin{equation*}
 \prod_j b_j\ge\theta\biggl(2-\theta-\sum_j(1-b_j)\biggr)\ge\theta/2\,.
\end{equation*}
For the first inequality both sides are affine in each coordinate. At a corner with~$l$ entries equal to~$\theta$ it reads~$1\ge\theta(2-\theta)$ for~$l=0$, and otherwise reduces to~$\theta^{l-1}\ge1-(l-1)(1-\theta)$. The second inequality uses~$\theta(\Delta+1)\le1/2$.

Choose a fill of greatest weight among colors avoiding conflicts on~$F$, breaking ties by rank. Each repair keeps at least a fraction~$\theta/2$ of the original weight. By~\eqref{eq:vertex-delete}, removing a vertex increases the partition function by a factor of at most~$2n/\theta$. Iterating for each set~$B$ of blank sites gives
\begin{equation*}
 Z_{R,\lambda}=\sum_{B\subseteq R}\lambda^{|B|} Z(R-B)
 \le (1+2\lambda n/\theta)^{|R|} Z_R
 \le \exp(2\lambda n^2/\theta)\,Z_R\,.
\end{equation*}
The empty set gives the lower bound.
\end{proof}

\begin{proposition}[One estimate suffices]\label{count:assemble}
After the zero test, take~$\lambda=\eta\theta/(64(n+1)^2)$. Use Lemma~\ref{count:partial} on~$R$ with relative accuracy~$\eta/8$ and failure probability~$\delta$. Then
\begin{equation*}
 \widehat Z=\widehat Z_{R,\lambda}\prod_{C\in\mathcal C}P_CS_C
\end{equation*}
has relative error at most~$\eta$ with probability at least~$1-\delta$.
\end{proposition}
\begin{proof}
A positive instance gives a positive output on every tape, taking the estimate for the empty remainder to be one. When the estimate succeeds, Lemmas~\ref{count:failed} and~\ref{count:weighted} and~\eqref{eq:separate} give
\begin{equation*}
 \left|\log\frac{\widehat Z}{Z}\right|
 \le4m\theta+(n+1)m\theta+2\lambda n^2/\theta+\eta/4<\eta/2\,,
\end{equation*}
using~$\sum_C S_C\le m\theta$ and~$-\log(1-x)\le2x$ for~$0\le x\le1/2$. Now~$\ee^{\eta/2}-1\le\eta$.
\end{proof}
\subsection{Bit complexity}

\begin{proposition}[Running time]\label{count:work}
The estimator in Proposition~\ref{count:assemble} runs in worst-case time polynomial in the input length, $1/\eta$ and~$\log(1/\delta)$. With~$N=n+m+Q+2$, it uses
\begin{equation*}
 O\left(N^9\eta^{-4}\log^3(N/\eta)\bigl(1+\log(1/\delta)\bigr)\right)
\end{equation*}
independent fair bits.
\end{proposition}

\begin{proof}
The input lists every vertex and edge, including isolated vertices. Rationals have binary numerators and positive binary denominators. Sorting the public names and replacing them by their ranks preserves equality and gives~$Q\le\sum_i\ell_i$. Use input order for ties. Exact comparisons with zero and~$\theta$ determine the decomposition by graph search and Corollary~\ref{count:family}. Each~$P_C$ is a product of at most~$n$ integers bounded by~$n$.

\paragraph{Choosing the integers.}
Write~$c(x)=\lceil\log_2 x\rceil$ for rational~$x\ge1$. Compute it by doubling the denominator until it reaches the numerator. In particular~$\log x\le c(x)\le2\log x+1$. When sampling is needed take~$h=|R|$, $a=\eta/8$, $d=\delta$ and use~$k,L,\psi,J$ of Lemma~\ref{count:partial}. Set~$r=c(Q+h)$ and
\begin{align*}
 s&=4c(1/d)\,,\\
 t&=\left\lceil\frac{2\cdot4^r}{\lambda}
     \left(h\,c\left(\frac{Q+1}{\lambda}\right)+2c\left(\frac{2}{\psi}\right)\right)\right\rceil\,.
\end{align*}
These choices meet Lemma~\ref{count:bits}. Write~$\ell=\log(N/\eta)$. Since~$\lambda^{-1}=2^{12}(n+1)^3(m+1)\eta^{-2}$, we have
\begin{equation*}
 L=O(N\ell)\,,\qquad J=O(N/\eta^2)\,,\qquad
 \psi^{-1}=O(N^2\ell/\eta^2)\,.
\end{equation*}
Now~$4^r\le4N^2$ and~$m'+h\le N$, giving
\begin{equation*}
 t=O(N^7\eta^{-2}\ell)\,,\qquad r=O(\ell)\,.
\end{equation*}
Substitution in the batch cap of Lemma~\ref{count:partial}, multiplied by~$2s+1$, proves the bit bound.

\paragraph{Exact arithmetic.}
The schedule~$\beta_e+(1-\beta_e)u_j$ adds~$O(k)$ bits to an edge factor. Test a flag by cross multiplication against the endpoints of the current binary interval. The batch cap bounds both the number of tests and the lengths of their operands. Component searches and the tree and list tests take polynomial time per step.

The ratios, sample means, products of means and deterministic factors use a fixed number of stages of sums and products, each on polynomially many rationals. At each stage a common denominator can be the product of the input denominators. Bit lengths therefore stay polynomial. Compare outputs by cross multiplication for the median. Even the smallest positive factor enters this cost only through its encoding length.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:potts}\textup{(i)}]\phantomsection\label{prf:Fi}
The zero test after Lemma~\ref{count:failed} is exact. Propositions~\ref{count:assemble} and~\ref{count:work} give the required approximation and running time in all other cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:count}]\phantomsection\label{prf:C}
Return one for~$n=0$ and zero for~$n>0$, $q=0$. Otherwise compare~$2m$ with~$\eta q$ in binary. If~$2m<\eta q$, return~$q^n$, which has~$O(1+n\log(q+1))$ bits. A union bound for independent uniform colors gives
\begin{equation*}
 0\le q^n-Z_G(q)\le (m/q)q^n<(\eta/2)q^n\le\eta Z_G(q)\,.
\end{equation*}
Otherwise~$q\le2m/\eta$ and writing the lists~$[q]$ costs polynomial time. Set all~$\beta_e=0$. The effective degrees are~$d_i\le\Delta\le q$, and the partition function counts precisely the proper colorings. Theorem~\ref{thm:potts}(i) applies, including its exact zero test.
\end{proof}

\part{Mixing at positive temperature}\label{part:heating}
\section{Heating the edge factors}\label{sec:heating}

The counting argument created spare by adding colors. To analyze the heat bath we keep the palette fixed. We use~\eqref{eq:capacity} to observe the two ends of an edge together. At equality in the effective degree condition a site has no spare. Move every edge factor linearly towards one. The increase in spare at either end is exactly the weight that we will spend on observing that edge. Our argument uses localization near a critical point~\cite{CE,CCYZ,CJ}. Chen, Chen, Yin and Zhang~\cite{CCYZ} proved polynomial mixing for the critical Ising model with a common factor and no external field. Chen, Ju, Miao, Yin and Zhang~\cite{CJMYZ} tilt edge interactions in two-spin systems using oriented disagreements. Here the observations themselves produce the desired change in temperature.

\begin{proposition}\label{prop:heat}
In~\eqref{eq:weighted-law} let~$L_i\subseteq[q]$, $q\ge2$, $0<b\le \beta_e\le1$, and suppose~$s_i\ge0$ at the unpinned sites. Write~$M=\sum_e p_e$. Then
\begin{equation}\label{heat:variance}
 \Var_\pi f\le \Gamma D_\pi(f)\,,\qquad
 \log\Gamma=\int_0^1\frac{\min\{M,2q/t\}}{b+(1-b)t}\,\dd t\,.
\end{equation}
At~$t=0$ the integrand is~$M/b$. Here~$D_\pi$ denotes~\eqref{eq:D} under~$\pi$.
\end{proposition}

\begin{proof}
Draw~$X\sim\pi$ once. Write~$X_e=(X_i,X_j)$ and~$D_e=\{X_i\ne X_j\}$ for~$e=ij$. At time~$t$, independently given~$X$, each edge reports its endpoint colors on~$D_e$ with probability
\begin{equation*}
 r_e(t)=1-\frac{\beta_e}{\gamma_e(t)}\,,\qquad \gamma_e(t)=\beta_e+t p_e\,.
\end{equation*}
Otherwise it is silent. Write~$Y$ for the reports, including silences.

Given~$Y$, the law of~$X$ has factors~$\gamma_e(t)$ and the reported sites pinned. Indeed a silent edge has weight~$\beta_e$ on equality and~$\beta_e/\gamma_e(t)$ on disagreement, with ratio~$\gamma_e(t)$. A reported edge is fixed. At an unpinned site~$i$ the spare is now at least~$t\sum_{e\ni i}p_e$. Apply~\eqref{eq:project-local} with weights~$t p_e$ at~$t>0$, omitting pinned positions, empty observations and zero weights. Since each observation costs at most~$2q$, this and total variance give, under each conditional law~$\nu$,
\begin{equation}\label{eq:edge-projection}
 \sum_e p_e\Var_\nu\E_\nu[f\mid X_e]
 \le\min\{M,2q/t\}\Var_\nu f\,.
\end{equation}

\paragraph{One more report.}
Allow the parameters~$\gamma_e\in[\beta_e,1]$ to vary separately. Write~$V(\gamma)={\E\Var(f\mid Y)}$. Let~$\gamma'$ increase just one coordinate~$\gamma_e$ by~$h>0$, staying in this interval. Toss an independent coin of probability~$h/(\gamma_e+h)$. On heads read~$X_e$ and report it if the two colors differ, keeping every old report. This gives the desired data, since on disagreement the chance of silence becomes
\begin{equation*}
 \frac{\beta_e}{\gamma_e}\left(1-\frac h{\gamma_e+h}\right)
 =\frac{\beta_e}{\gamma_e+h}\,.
\end{equation*}
Retaining the old data, the coin and everything read can only explain more variance. Thus by total variance
\begin{equation*}
 V(\gamma)-V(\gamma')
 \le\frac h{\gamma_e+h}\,\E\Var\bigl(\E[f\mid Y,X_e]\mid Y\bigr)\,.
\end{equation*}

These finite conditional averages are smooth in the interior of the varying coordinates. The function~$V$ extends continuously to the endpoints since disappearing reports have bounded conditional variance. Divide by~$h$ and let~$h\downarrow0$. Along the original path, the chain rule and~\eqref{eq:edge-projection} give
\begin{equation*}
 -\frac{\dd}{\dd t}V(\gamma(t))
 \le\sum_e\frac{p_e}{\gamma_e(t)}
       \E\Var\bigl(\E[f\mid Y,X_e]\mid Y\bigr)
 \le\frac{\min\{M,2q/t\}}{b+(1-b)t}\,V(\gamma(t))\,.
\end{equation*}
Integrating gives~$\Var_\pi f=V(\gamma(0))\le\Gamma V(\gamma(1))$.

At time one the conditional law is a product. Its variance is at most the sum of its one-site energies, since in a product orthonormal basis each nonconstant square is counted at least once. Averaging gives~$V(\gamma(1))\le D_\pi(f)$, as conditioning on~$Y$ in addition to~$X_{-i}$ can only decrease the mean conditional variance.
\end{proof}

\begin{proof}[Mixing in Theorem~\ref{thm:potts}\textup{(ii)} and Corollary~\ref{cor:fields}]\phantomsection\label{prf:Fii}\label{prf:warm}
Allow positive activities throughout. For~$q=1$ there is one state. Otherwise~$2M\le nq$, and splitting~\eqref{heat:variance} at~$1/n$ gives~$\log\Gamma\le q/(2b)+(2q/b)\log n$. Thus the gap is at least~$1/(n\Gamma)$.

At equality the spare in Lemma~\ref{lem:last} can vanish. We instead bound the law after coverage directly, using the last update at each site. Fix a schedule visiting every vertex and a target~$x$. Write~$Z$ for the partition function including the activities. At the last update of~$i$, the conditional normalizer is at least~$A_i\prod_{e\ni i}\beta_e$. In the numerator keep~$h_i(x_i)$ and the edge factors to neighbors whose last updates have already occurred, requiring agreement with~$x$ at each such update. Each edge is kept exactly once. Hence
\[
 \Prb(X_{\rm end}=x\mid\text{schedule})
 \le \pi(x)\frac{Z}{\prod_i A_i}\prod_e\beta_e^{-2}
 \le \pi(x)\exp(2M/b).
\]
Here~$Z\le\prod_i A_i$ and~$-\log\beta_e\le p_e/b$. After at least~$n\log(2n/\delta)$ steps the chance of missing a site is at most~$\delta/2$. The covered law has density of~$L^2(\pi)$ norm at most~$\exp(M/b)$. By the argument of~\eqref{eq:spectral-tv}, a further~$n\Gamma(M/b+\log(1/\delta))$ steps suffice. This is polynomial for fixed~$q,b$, independently of the smallest activity.
\end{proof}

\part{Entropy and optimal mixing}\label{part:entropy}
\section{A weighted entropy projection}\label{sec:entropy}

The preceding part used the variance of observations on edges to control the time to equilibrium. To obtain the optimal order with fixed relative surplus we will control the entropy explained by the individual sites. A hard edge can remove one color when we pin its other endpoint. A soft edge with factor~$\beta_e$ removes at most~$p_e=1-\beta_e$ units of activity. This allows the same argument to handle both models.

Start with full lists and put~$S=q-\max_i\sum_{e\ni i}p_e>0$. Under any feasible pinning let~$\pi$ be the conditional law on the free sites~$U$. Absorb the pinned edges into the activities~$h_i(a)$ as in Section~\ref{sec:average}. Write
\[
 d_i=\sum_{j\in U:\,j\sim i}p_{ij},\qquad
 A_i=\sum_a h_i(a)\ge S+d_i,\qquad x_i=d_i/S.
\]
Here and in the next section~$d_i$ is an effective degree. For~$f\ge0$ put
\begin{equation*}
 H=\Ent_\pi f\,,\qquad
 H_i=\Ent_\pi\E_\pi[f\mid X_i]\,,\qquad
 e_i=\E_\pi[\Ent(f\mid X_{-i})]\,.
\end{equation*}
Here~$H_i$ is the entropy explained by~$X_i$ alone, whereas~$e_i$ is the entropy left when all other colors are known. We bound~$\sum_i r_iH_i$ by~$H$. Pinning one more site will then lead to a bound in terms of the~$e_i$, with an extra term for exchanges when a single color remains available.

Some routes from spectral independence~\cite{ALO,CGSV21,FGYZ} to entropy factorization use a lower bound on positive marginals~\cite{CLV}. Even before pinning our marginals are~$1/q$. We use spectral independence in external fields instead~\cite{AJKPV,AJKPV2}. The point is to keep enough spare along the whole path of fields.

\begin{proposition}[Entropy of one-site observations]\label{ent:projection}
Put~$\theta_i=\sqrt{d_i/(S+d_i)}$, $\rho_i=1-\theta_i$ and~$r_i=\rho_i^2$. For nonnegative functions~$Y_i=Y_i(X_i)$ of mean one and every~$f\ge0$,
\begin{equation}\label{eq:entropy-local}
 \E_\pi\prod_i Y_i^{r_i}\le1\,,\qquad \sum_i r_i H_i\le H\,.
\end{equation}
In particular~$1-r_i\le2\sqrt{x_i}$ and~$r_i\ge1/(4(1+x_i)^2)$.
\end{proposition}

\begin{proof}
The numerical bounds follow from~$\theta_i\le\sqrt{x_i}$ and~$\rho_i(1+\theta_i)=1/(1+x_i)$. Sites with~$d_i=0$ have weight one and factor out of the product, since their remaining edge factors are one. Omit them for now.

\paragraph{The range at a maximum.}
Delete~$i$ and keep the other activities. At~$j\sim i$ the conditional normalizing sum is now at least~$S+p_{ij}$, since each remaining edge costs at most its weight~$p_e$. For a given color~$a$ the conditional mean of~$1-p_{ij}\ind_{\{X_j=a\}}$ is therefore at least~$S/(S+p_{ij})$. Conditioning one neighbor at a time, the expected product of these factors is at least~$\prod_j(1+p_{ij}/S)^{-1}\ge\ee^{-x_i}$. The total weight of extensions is between~$A_i-d_i$ and~$A_i$. For~$h_i(a)>0$ this gives
\begin{equation*}
 \pi(X_i=a)\ge h_i(a)\ee^{-x_i}/A_i\,,\qquad
 \frac{\pi(X_i=a\mid X_{-i})}{\pi(X_i=a)}
 \le\frac{A_i}{A_i-d_i}\ee^{x_i}\le\ee^{2x_i}\,.
\end{equation*}

Maximize~$F=\E_\pi\prod_i Y_i^{r_i}$ on the product of the compact mean-one simplices. The constant functions give~$F\ge1$. Write~$R_i=\prod_{j\ne i}Y_j^{r_j}$. With the other factors fixed, equality in H\"older's inequality gives the maximizing~$Y_i$, including its zeros,
\begin{equation*}
 Y_i^{1-r_i}=\frac{\E_\pi[R_i\mid X_i]}{F}
 \le \ee^{2x_i}\frac{\E_\pi R_i}{F}\le \ee^{2x_i}\,.
\end{equation*}
The first inequality uses Bayes' rule. The second tests~$Y_i=1$.

\paragraph{Keeping spare along the path.}
Normalize each additional field by its maximum. If every resulting multiplier at~$i$ is at least~$\theta_i$, the new activity sum~$A_i'$ satisfies~$\theta_i A_i'\ge\theta_i^2 A_i\ge d_i$. This leaves spare at least~$\rho_i A_i'$ for the singleton observation.

Take~$z_i=\max\{\theta_i,Y_i^{\rho_i}\}$. The tangent bound~$z_i\le \theta_i+\rho_iY_i$ gives~$\E_\pi z_i\le1$. Suppress the index and put~$M=\max Y$. We have
\begin{equation*}
 r\log M\le\frac{2xr}{1-r}
 =\frac{2\theta(1-\theta)}{(1+\theta)(2-\theta)}\le \theta(1-\theta)\le-\theta\log\theta\,.
\end{equation*}
Thus the ratio of the smallest to the largest value of~$z^\rho$ is at least~$\theta^\rho/M^r\ge\theta$. The same bound holds throughout the interpolation
\begin{equation*}
 y_i(t)=1+t(z_i-1)\,,\qquad W_t=\prod_i y_i(t)^{\rho_i}\,,\qquad 0\le t\le1\,,
\end{equation*}
since the ratio for each factor is smallest at the endpoint. For the law~$\pi_t$ proportional to~$W_t\pi$, normalizing each activity~$y_i(t)^{\rho_i}$ by its maximum changes only the partition function. We can therefore differentiate using the original factors. Put~$u_i=\rho_i(z_i-1)/y_i(t)$. Since~$u_i'=-u_i^2/\rho_i$, the singleton case of~\eqref{eq:sum-local} with weights~$\rho_i A_i'$ gives
\begin{equation*}
 \frac{\dd^2}{\dd t^2}\log\E_\pi W_t
 =\Var_{\pi_t}\biggl(\sum_i u_i\biggr)-\sum_i\frac{\E_{\pi_t}u_i^2}{\rho_i}\le0\,.
\end{equation*}
The first derivative at zero is~$\sum_i\rho_i(\E_\pi z_i-1)\le0$. Hence~$F\le\E_\pi W_1\le\E_\pi W_0=1$.

Finally normalize~$\E_\pi f=1$, the zero case being immediate. Take~$Y_i=\E_\pi[f\mid X_i]$. All these factors are positive where~$f>0$. Jensen's inequality under the law~$f\pi$ gives
\begin{equation*}
 \sum_i r_i H_i-H
 =\E_{f\pi}\log\left(\frac{\prod_iY_i^{r_i}}{f}\right)
 \le\log \E_\pi\prod_iY_i^{r_i}\le0\,.\qedhere
\end{equation*}
\end{proof}

Both bounds in~\eqref{eq:entropy-local} persist if we decrease the weights. Indeed replacing~$r_i$ by~$s_i\in(0,r_i]$ amounts in the product bound to using~$Y_i^{s_i/r_i}$, whose mean is at most one. Normalize this factor and apply the bound. In the entropy inequality use~$H_i\ge0$.
\section{From projections to entropy factorization}\label{sec:deletion}

On a clique with one spare, revealing all but one site determines the last color. Revealing all but two sites leaves a fair choice between two orders. We keep precisely this second source of randomness in the entropy inequality. It also allows us to compare different updates as the temperature tends to zero.

Return to arbitrary lists with unit activities and the parameters~$D_i,D,S,r$ of~\eqref{eq:effective-parameters}. Proposition~\ref{ent:projection} applies with this~$S$. Indeed, take the union of the lists as the palette and pin one private hard leaf at~$i$ to each missing color. If leaves are needed, the maximum effective degree on the original sites is at least one and equals the palette size minus~$S$. Thus the leaves leave this maximum unchanged. Further pinnings preserve the bound~$A_i\ge S+d_i$.

Fix~$0<b\le1/2$. Call the edges with~$\beta_e<b$ \emph{cold} and let~$k_i$ be their number at~$i$. Suppose~$\ell_i\ge k_i+1$. A site is \emph{tight} if equality holds. Let~$E_*$ consist of the cold edges with two tight endpoints. These sets are fixed before any pins are imposed. For a free edge~$ij$ let~$u_{ij}$ be the expected conditional entropy of~$f$ given all other sites and the unordered multiset of its two colors. This is the entropy in their order, zero when the order is forced.

\begin{theorem}[Entropy with exchanges]\label{thm:swap-entropy}
Under~\eqref{eq:effective-parameters} and~$\ell_i\ge k_i+1$, every feasible pinning with free set~$U$ satisfies
\begin{equation}\label{eq:ent-cost}
 H\le C_{r,b}\biggl(\sum_{i\in U}e_i+
                     \sum_{ij\in E_*[U]}u_{ij}\biggr)
 \qquad(f\ge0)\,.
\end{equation}
\end{theorem}

One can always take~$b=1/(2r)$. Indeed~$(1-b)k_i\le D_i$, so
\begin{equation}\label{eq:cold-integer}
 \ell_i-k_i\ge S-\frac{bD}{1-b}\ge\frac{rS}{2r-1}>\frac S2\,.
\end{equation}
The integer on the left is then at least one, and at least two if~$S\ge2$. For proper colorings all edges are cold. Only adjacent sites each having exactly one spare can require a swap.

\subsection{What a deletion must save}

Give each exchange to one of its endpoints once and for all. Write~$a_j(U)$ for~$e_j$ plus the exchange terms assigned to~$j$ whose two endpoints are free. After pinning a set~$F$ disjoint from~$j$, averaging~$a_j(U\setminus F)$ over its colors gives at most~$a_j(U)$. A surviving term already conditions on the pins, and terms meeting~$F$ disappear.

We seek~$H\le\sum_{j\in U} C_j(U)a_j(U)$ with bounded positive costs independent of the pinned colors. Let a partition of~$U$ satisfy~$\sum_F r_F H_F\le H$, where~$H_F=\Ent_\pi\E_\pi[f\mid X_F]$. Write~$F_j$ for the part containing~$j$. If there are at least two parts with positive rates, it suffices that
\begin{equation}\label{eq:delete-rule}
 \sum_{F\ne F_j}r_F\big(C_j(U)-C_j(U\setminus F)\big)
       \ge(1-r_{F_j})C_j(U)\,.
\end{equation}
Indeed this forces~$\sum_F r_F>1$. Induction after pinning~$F$ bounds~$H-H_F$ by~$\sum_{j\notin F} C_j(U\setminus F)a_j(U)$. Multiply by~$r_F$, sum and divide by~$\sum_F r_F-1$.

\paragraph{Small individual interactions.}
Use singleton parts with the rates of Proposition~\ref{ent:projection}, all at least~$c_0=1/(4r^2)$. Put~$K=16/c_0$. When~$p_e/S\le K^{-2}$ on all edges, take~$C_j=(1+\sqrt{d_j/S})^K$. The same costs work with only~$e_j$. Indeed, writing~$z_j=\sqrt{d_j/S}>0$, deleting a neighbor~$i$ decreases~$z_j$ by~$a=z_j-\sqrt{(d_j-p_{ij})/S}$. The decrease~$v$ in log cost satisfies
\begin{equation*}
 \frac{Kp_{ij}}{2(1+z_j)\sqrt{Sd_j}}\le \frac{Ka}{1+z_j}
 \le v\le Ka\le K\sqrt{p_{ij}/S}\le1\,.
\end{equation*}
Since~$1-\ee^{-v}\ge v/2$, the left side of~\eqref{eq:delete-rule} divided by~$C_j$ is at least~$c_0Kz_j/(4(1+z_j))\ge\min(1,2z_j)\ge1-r_j$. For~$d_j=0$ the required saving is zero. A single site needs cost one.

In the remaining case~$S<K^2$, so~$D\le(r-1)K^2$. The number of sites may still be large. We first control a bounded number of free sites, then show how to reduce to that case.

\subsection{One spare on a bounded set}

\begin{lemma}[Exchanges through one vertex]\label{lem:root-swap}
Let a connected graph have lists of size at least the degree plus one. Fix a vertex~$v$. Its proper list colorings are connected by single-site changes and legal exchanges along edges incident to~$v$. If some list has size at least the degree plus two, single-site changes suffice.
\end{lemma}

\begin{proof}
First prove the second assertion by induction. Delete a vertex with two spares. Each remaining component contains a neighbor of the deleted vertex and hence has a vertex with two spares. Follow the inductive paths. Before a step that would conflict with the deleted vertex, change its color to another available one. At the end give it its prescribed color. The case of one vertex starts the induction.

Now delete the prescribed~$v$. Again each remaining component has a vertex with two spares. Lift its single-site path as above. The only difficulty occurs when a neighbor~$u$ must take the color of~$v$ and~$v$ has no alternative. Then all neighbors of~$v$ have distinct colors in its list. Exchanging~$u,v$ performs exactly the desired change off~$v$. Restore~$v$ at the end.
\end{proof}

\begin{lemma}[Entropy on bounded sets at low temperature]\label{lem:finite-temp}
If at most~$k$ sites are free, \eqref{eq:ent-cost} holds with a constant~$A_0$ depending only on~$k,D,b$.
\end{lemma}

\begin{proof}
We can bound the lengths of the free lists. Choose an integer~$M>2D+2$. Split any list longer than~$2M$ into sets of sizes from~$M$ to~$2M$. Let~$T$ be the set containing the color at this site~$i$, and let~$Y=X_{-i}$. For fixed~$Y$, the sum of the weights in a set~$T$ lies in~$[|T|-D,|T|]$. Thus the law of~$(T,Y)$ has density with maximum to minimum ratio at most two relative to the product of the size-weighted set law and the law on~$Y$ with~$i$ deleted.

For such a perturbation of a product, entropy is at most twice the sum of the expected one-coordinate entropies. Indeed each entropy is an infimum of integrals of~$f\log(f/a)-f+a\ge0$ over positive constants~$a$, or over functions of the conditioning variables. Compare integrals in the two directions and use product tensorization. Applying this to~$\E[f\mid T,Y]$ and using the chain rule gives
\begin{equation*}
 H\le 3e_i+2\E[\Ent(f\mid T)]\,.
\end{equation*}
Each new list still has at least two more colors than the cold degree. Conditioning on~$T$ can only decrease each entropy on the right of~\eqref{eq:ent-cost} on average. Repeating at most~$k$ times reduces the proof to bounded lists.

Discard edges between pins. The product of all factors on noncold edges lies in~$[a,1]$ for~$a=\ee^{-kD/b}$, since~$-\log \beta_e\le p_e/b$ there. At most~$J=\max(1,\lceil2kD\rceil)$ cold edges remain. Let~$\Phi(x)$ be the sum of~$-\log \beta_e$ on the monochromatic cold edges of a supported state~$x$. The law~$\nu$ on at most~$N=(2M)^k$ states satisfies
\begin{equation*}
 (a/N)\ee^{-\Phi(x)}\le\nu(x)\le a^{-1}\ee^{-\Phi(x)}\,.
\end{equation*}
Indeed, excluding colors of pinned cold neighbors leaves one spare on the free cold graph. A zero-penalty state exists by greedy insertion. Such states are connected by Lemma~\ref{lem:root-swap}. A component with an originally nontight site needs only single-site changes, and in every other component all its cold edges belong to~$E_*$.

For~$\Phi(x)>0$, recolor a free endpoint of a monochromatic cold edge of largest log penalty to avoid all its cold neighbors. The resulting~$y$ satisfies
\begin{equation}\label{eq:cold-exit}
 \Phi(y)\le(1-1/J)\Phi(x),\qquad
 \nu(x)/\nu(y)\le a^{-1}\ee^{-\Phi(x)/J}\,.
\end{equation}
Route each state to a common zero-penalty state by these steps and the preceding exchanges and recolorings, removing repetitions. Along a path the probabilities are at least~$a$ times the initial probability. Thus~$\Var_\nu g$ is at most~$C(N,a)$ times the sum of the expected conditional variances on the fibers in~\eqref{eq:ent-cost}. To see this, telescope to the common endpoint and apply Cauchy--Schwarz. There are at most~$N$ paths of length at most~$N$. The fiber containing a step contributes at least half the smaller endpoint probability times the squared difference, by minimizing squared error on the pair.

Suppose the sum of the conditional entropies were~$o(H)$ along a sequence with~$\E_\nu f=1$ and~$H>0$. Since~$\Var\sqrt f\le\Ent f$ on each fiber, the variance estimate gives~$\E_\nu(\sqrt f-1)^2\le2\Var_\nu\sqrt f=o(H)$. Put~$\phi(t)=t\log t-t+1$. Choose~$x$ maximizing~$\nu(x)\phi(f(x))\ge H/N$. Then~$t=f(x)\to\infty$, since~$\phi(t)/(\sqrt t-1)^2$ stays bounded on compact intervals. As~$t\le(N/a)\ee^{\Phi(x)}$, eventually~$\Phi(x)>0$. For~$y$ in~\eqref{eq:cold-exit}, $\nu(x)/\nu(y)=O(t^{-1/J})$. By maximality, $\phi(f(y))\le O(t^{-1/J})\phi(t)$, whence~$f(y)\le t^{1-1/(2J)}$ eventually. The conditional mean~$v$ on the pair is then~$O(t^{1-1/(2J)})$. By the chain rule the full fiber contributes at least
\begin{equation*}
 \nu(x)v\phi(t/v)\ge\nu(x)t(\log(t/v)-1)\ge c_J\nu(x)\phi(t)
\end{equation*}
for large~$t$, a contradiction.
\end{proof}

\subsection{Observing a weakly coupled set}\label{sec:weak}

For proper colorings the next reduction is short. Use the positive singleton rates in Proposition~\ref{ent:projection} on a large connected component and apply Lemma~\ref{lem:finite-temp} on a small one. A vertex of bounded effective degree, however, can have arbitrarily many neighbors. A small group joined to the rest by very weak interactions needs a rate close to one for the group as a whole.

Write~$\osc V=\max V-\min V$. We first control the cost of changing a measure by a product of factors. The variables in the next lemma can themselves be tuples.

\begin{lemma}\label{lem:tilt}
Suppose that under every pinning, including the empty one,
\begin{equation}\label{eq:part-diag}
 \Var\biggl(\sum_a u_a(X_a)\biggr)\le\sum_a K_a\Var u_a(X_a)
\end{equation}
for all real functions~$u_a$, with the same~$K_a\ge1$. Tilt the law by~$\exp(\sum_a V_a(X_a))$, where~$t_a=\osc V_a<1/K_a$. Then~\eqref{eq:part-diag} holds under every pinning with costs~$(K_a^{-1}-t_a)^{-1}$.
\end{lemma}

\begin{proof}
It suffices to tilt one coordinate~$i$ at a time. Write~$K=K_i>1$ and normalize its multiplier~$w$ to lie in~$[\alpha,1]$, with~$\alpha=\ee^{-t_i}$. We may assume~$K>1$ by a limit. Fix any pinning leaving~$i$ free. Put
\[
 G=\sum_{a\ne i}u_a-\E\sum_{a\ne i}u_a,\quad h=\E[G\mid X_i],\quad
 Q=\Var(G\mid X_i)-\E\Big[\sum_{a\ne i}K_a u_a^2\ \Big|\ X_i\Big].
\]
Pinning~$i$ gives~$Q\le0$. Before pinning it, test~\eqref{eq:part-diag} with~$u_i=h/(K-1)$. Since~$\E h=0$, this gives
\[
 \E\big[Q+K h^2/(K-1)\big]\le0.
\]
For~$K'=(K^{-1}-t_i)^{-1}$ we have~$K'/(K'-1)\le\alpha K/(K-1)$, since~$\ee^{t_i}-1\le t_i/(1-t_i)$. Completing the square yields, for every~$u_i$,
\[
 w\big[Q+(h+u_i)^2-K'u_i^2\big]
 \le\alpha\big[Q+K h^2/(K-1)\big].
\]
Center all~$u_a$ in the tilted law, integrate in the original law and divide by~$\E w$. The left side bounds the tilted variance minus the proposed costs, because variance is the minimum squared error over constants. Only~$K_i$ has changed. Pinnings fixing~$i$ are unchanged, so we can iterate.
\end{proof}

We now take~$\nu$ to be the pinned list Potts law of Section~\ref{sec:entropy}. The blocks in the following partition can include singletons. For disjoint sets~$C,F$ let~$p_{CF}$ be the sum of the~$p_e$ between them.

\begin{lemma}\label{lem:weak}
Partition the free sites into single sites~$i\in I$ and disjoint blocks~$C\in\calC$. Let~$w_C$ be the total penalty~$p_e$ of free edges leaving~$C$. Put~$M=16+512rD$ and~$c=(16r)^{-2}$. If every~$w_C\le\min(1/256,M^{-2})$, then
\begin{equation}\label{eq:weak-projection}
 c\sum_{i\in I} H_{\{i\}}+\sum_{C\in\calC}(1-8\sqrt{w_C})H_C\le H\,.
\end{equation}
\end{lemma}

\begin{proof}
First we verify~\eqref{eq:part-diag} under every further pinning of whole parts, with
\begin{equation*}
 K_i=2r,\qquad K_C=1+M w_C\,.
\end{equation*}
Retain the original upper bounds on the boundary weights. Center each summand in the current law and omit pinned parts. Write~$R=\sum_{i\in I}u_i(X_i)$. Theorem~\ref{thm:observations} gives~$\Var R\le r\sum_i\Var u_i$ since~$A_i/(A_i-d_i)\le r$. We also need the following consequence of Theorem~\ref{flag:gap}. If changing coordinate~$j$ changes~$g$ by at most~$L_j^\circ$ on the whole product, then
\begin{equation}\label{eq:part-lipschitz}
 \Var g\le r\sum_j(L_j^\circ)^2\,.
\end{equation}
Indeed, give site~$j$ mass~$s'_j=A_j-d_j$. On a tree~$T$ the squared change divided by the mass of~$T$ is at most~$\sum_{j\in T}(L_j^\circ)^2/s'_j$ by Cauchy--Schwarz. For each alternative color~$a$, site~$j$ belongs to at most one such tree and the unused entry must survive its flag, of probability~$h_j(a)$ given the assignment. Summation gives~\eqref{eq:part-lipschitz}.

Write~$\sigma_C^2=\E u_C^2$, $g_C=\E[u_C\mid X_{-C}]$, $h_C^*=u_C-g_C$ and~$G=\sum_C g_C$. All boundary factors of~$C$ are positive, so the conditional formula defines~$g_C$ for every exterior with a fixed internal support. For two exteriors differing only on~$F$, the conditional probabilities have ratios in~$[\ee^{-4p_{CF}},\ee^{4p_{CF}}]$ since~$-\log(1-p)\le2p$ on the boundary. Comparison to the marginal uses~$w_C$ in place of~$p_{CF}$. Hence the change of~$g_C$ is at most~$(\ee^{4p_{CF}}-1)\ee^{2w_C}\sigma_C\le16p_{CF}\sigma_C$. By~\eqref{eq:part-lipschitz},
\begin{equation*}
 \Var G\le256r\sum_j\biggl(\sum_{C:\ j\notin C}p_{C\{j\}}\sigma_C\biggr)^2
     \le256rD\sum_C w_C\sigma_C^2\,.
\end{equation*}
For distinct blocks~$C,F$, orthogonality to exterior functions gives
\begin{equation*}
 \E[u_Cu_F]=\E[g_Cg_F]+\E[g_Ch_F^*],\qquad
 |\E[g_Ch_F^*]|\le16p_{CF}\sigma_C\sigma_F\,.
\end{equation*}
For the estimate, subtract from~$g_C$ a function with the colors on~$F$ fixed. Summing the errors over ordered pairs costs at most~$16\sum_C w_C\sigma_C^2$. The cross term with~$R$ is~$2\E[RG]\le\Var R+\Var G$. These bounds give~\eqref{eq:part-diag}.

\paragraph{From variance to entropy.}
Let~$r_a$ be the coefficient of each part~$a$ in~\eqref{eq:weak-projection}. Independent blocks with~$w_C=0$ factor out and may be omitted until the final step. As in Proposition~\ref{ent:projection}, maximize~$F=\E\prod_aY_a^{r_a}$ over nonnegative functions of the respective variables with mean one. Write~$R_a=\prod_{d\ne a}Y_d^{r_d}$. Compactness and the equality case of H\"older's inequality give
\begin{equation*}
 Y_a^{1-r_a}=\E[R_a\mid X_a]/F,\qquad F\ge\E R_a>0\,.
\end{equation*}
At a single site the ratio of conditional to marginal probabilities is at most~$\ee^{2d_i/S}$ by the same proposition. Indeed removing~$i$ leaves each neighbor~$j$ normalizing mass at least~$S+p_{ij}$, so the mean product of the incident factors for a prescribed color is at least~$\prod_j(1+p_{ij}/S)^{-1}$ by successive conditioning. The ratio is at most~$(A_i/(A_i-d_i))\ee^{d_i/S}$. Thus~$(1-c)\log\max Y_i\le2r$. For a block, Bayes' rule bounds the conditional mean of the nonnegative~$R_C$ between~$\ee^{\pm4w_C}\E R_C$. This gives~$Y_C>0$ and~$\osc\log Y_C\le8w_C/(1-r_C)=\sqrt{w_C}$.

Put~$\rho=1/(16r)$, $z_i=\max(1-\rho,Y_i^\rho)$, $b_i=\rho$ and~$z_C=Y_C$, $b_C=r_C$. For~$0\le t\le1$ take~$y_a=1+t(z_a-1)$ and~$W=\prod_a y_a^{b_a}$. The oscillation of the logarithm of~$y_a^{b_a}$ is largest at~$t=1$. It is at most~$\sqrt{w_C}$ on a block and at most
\begin{equation*}
 -\rho\log(1-\rho)+2rc/(1-c)\le(2+3r)\rho^2\le1/(4r)
\end{equation*}
at a single site. Thus~$K_a^{-1}-\osc\log y_a^{b_a}\ge b_a$, using~$M w_C\le\sqrt{w_C}$. For~$\nu_t$ proportional to~$W\nu$ and~$v_a=b_a(z_a-1)/y_a$, Lemma~\ref{lem:tilt} gives
\begin{equation*}
 \frac{\mathrm d^2}{\mathrm dt^2}\log\E_\nu W
 =\Var_{\nu_t}\biggl(\sum_a v_a\biggr)-\sum_a b_a^{-1}\E_{\nu_t} v_a^2\le0\,.
\end{equation*}
Since~$z_i\le1-\rho+\rho Y_i$, the first derivative at zero is nonpositive. Since~$b_i\rho=c$ and~$z_i\ge Y_i^\rho$, we obtain~$F\le\E_\nu W(1)\le1$. For~$\E_\nu f=1$ take~$Y_a=\E_\nu[f\mid X_a]$ and apply Jensen under~$f\nu$ to the logarithm of~$\prod_aY_a^{r_a}/f$. Homogeneity proves~\eqref{eq:weak-projection}.
\end{proof}

\subsection{Choosing the parts}

\begin{proof}[Proof of Theorem~\ref{thm:swap-entropy}]
It remains to handle~$S<K^2$. The partition will depend on the free edges only. We group small components of the stronger edges when their total interaction with the rest is small enough for Lemma~\ref{lem:weak}. For each other component, deleting single sites must save a fixed fraction of the cost in~\eqref{eq:delete-rule}.

With~$c,M$ from Lemma~\ref{lem:weak}, put~$k=\lceil2/c\rceil$, $L=64/c$. Fix positive~$\tau,\gamma$ and~$J$ by
\begin{equation*}
 \tau=\min(1/256,M^{-2},L^{-2}),\qquad
 J=8/(c\tau),\qquad k^2\gamma=\min(\tau/2,1/J)\,.
\end{equation*}
Use the components~$C$ of the free graph of strong edges~$p_e>\gamma$. Include isolated sites. In addition to~$w_C$, let~$W_C$ count the total penalty of \emph{all} remaining weak edges incident to~$C$, internal ones counted once. If deletion splits~$C$, the boundary weight of a piece can increase, whereas its incident weight cannot.

Each~$C$ with~$|C|\le k$ and~$W_C\le\tau$ forms one block. All other sites form singleton parts. Take the rates of Lemma~\ref{lem:weak}, all at least~$c$. With~$A_0\ge1$ from Lemma~\ref{lem:finite-temp}, put~$A_1=A_0\ee^{L\sqrt\tau}$ and~$A_2=A_1\ee^{JkD}$. A one-part instance has at most~$k$ sites and needs only~$A_0$.

\paragraph{A block.}
For each site~$j$ of the block~$C$ take~$C_j=A_0\ee^{L\sqrt{w_C}}$. Deleting another part~$F$ preserves this block and subtracts~$p_{CF}$ from~$w_C$. If~$w_C>0$, the log cost drops by at least~$Lp_{CF}/(2\sqrt{w_C})$ and at most~$L\sqrt\tau\le1$. Since~$1-\ee^{-u}\ge u/2$ on~$[0,1]$, the rate-weighted fractional saving is at least~$cL\sqrt{w_C}/4\ge8\sqrt{w_C}$. At~$w_C=0$ no saving is required.

\paragraph{A small component with~$W_C>\tau$.}
For~$|C|\le k$ with~$W_C>\tau$ take~$C_j=A_1\ee^{JW_C}$. Deleting a site in~$C$ cannot raise the cost, since the incident weight of the remaining piece cannot increase and a block costs at most~$A_1$. After deleting a part~$F$ outside~$C$ the cost is at most~$A_1\ee^{J(W_C-p_{CF})}$ even if~$C$ becomes a block. Because~$p_{CF}\le k^2\gamma$, we have~$Jp_{CF}\le1$. Internal weak edges contribute at most~$k^2\gamma$, so~$w_C\ge\tau/2$. Thus the fractional saving is at least~$cJw_C/2\ge1$.

\paragraph{A larger component.}
Starting at~$j$, let~$N_j$ count ordered sequences of~$k$ distinct new sites, each joined by a strong edge to the growing set. Take~$C_j=A_2(1+N_j)$. Since~$|C|>k$ and strong degree is at most~$D/\gamma$, we have~$1\le N_j\le(1+kD/\gamma)^k$. Each sequence is lost under exactly~$k$ singleton deletions other than~$j$. If the component becomes small its cost is at most~$A_2$, since then~$W_C\le kD$. Thus the saving is at least~$A_2 ckN_j\ge C_j$.

This proves~\eqref{eq:delete-rule} with costs bounded only in terms of~$r,b$, and hence the entropy assertion.
\end{proof}

\begin{proof}[Entropy bounds in Theorems~\ref{thm:at} and~\ref{thm:uniform-potts}]\phantomsection\label{prf:E}
Take~$\kappa=\varepsilon/(1+\varepsilon)$ and~$r=1/\kappa$. Then~$S\ge\kappa q$. If~$q\ge\Delta+2$ there are no tight sites. If~$q\le\Delta$, then~$\beta\ge\kappa$. In the remaining permitted case~$q=\Delta+1$ and~$\varepsilon\Delta>1$, so
\begin{equation*}
 \beta\ge\frac{\varepsilon-1/\Delta}{1+\varepsilon}
 \ge\frac{\varepsilon-1/(\lfloor1/\varepsilon\rfloor+1)}{1+\varepsilon}>0\,.
\end{equation*}
Choose~$b$ at most the smaller of these lower bounds and~$1/2$. In the last two cases there are no cold edges. Thus~\eqref{eq:ent-cost} uses only single-site entropies throughout.

For proper colorings the explicit estimate~$K_\varepsilon\le\exp(O(\kappa^{-2}\log(2/\kappa)))$ follows directly. For~$S\ge K^2$ use the small individual interactions bound. Otherwise~$q\le K^2/\kappa$. Use singleton rates at least~$c_0$ on each connected component larger than~$k=\lceil2/c_0\rceil$, with the cost~$A_0(1+N_j)$ above and all edges strong. Independent components tensorize. On at most~$k$ sites the law is uniform on at most~$q^k$ states. Normalize~$\E_\pi f=1$. Then~$H\le\Var_\pi f$ and~$e_j\ge\E_\pi\Var_j f/(2q^k)$ by convexity of~$t\log t-t^2/(2q^k)$ on~$[0,q^k]$. By~\eqref{eq:small} one may use~$A_0=k(2q)^k$. Since~$N_j\le(k\Delta)^k$, both cost bounds give the stated estimate.
\end{proof}

\section{Optimal mixing and a matching lower bound}\label{sec:times}

\paragraph{From entropy to time.}
Apply Lemma~\ref{lem:last} with the appropriate value of~$r$. If a reversible step contracts entropy by a factor at most~$1-\lambda/n$, the covered component has entropy at most~$\ee^{-\lambda t/n}(\log 2+n\log r)$ after~$t$ further steps. Total variation squared is at most entropy by Cauchy--Schwarz applied to~$(\sqrt f-1)(\sqrt f+1)$ and the inequality~$(\sqrt f-1)^2\le f\log f-f+1$. Thus~$O_r((n/\lambda)\log(n/\delta))$ further steps suffice. The discarded mass adds at most~$\delta/2$.

\begin{proof}[Proof of Theorem~\ref{thm:fast}]\phantomsection\label{prf:B}
Here~$r\le(1+\varepsilon)/\varepsilon$. For either average~$K$, convexity and~\eqref{eq:metropolis} give
\[
 \Ent_\mu f-\Ent_\mu(Kf)\ge\frac1{nr}\sum_i e_i
     \ge\frac1{nr K_\varepsilon}\Ent_\mu f\,.
\]
Indeed on each fiber the update replaces a fraction at least~$1/r$ of~$f$ by its mean. Theorem~\ref{thm:at} gives the second inequality. Apply the preceding argument.
\end{proof}

\begin{proof}[Mixing in Theorem~\ref{thm:uniform-potts}]\phantomsection\label{prf:G}
Take the same upper bound on~$r$, now using~$D=(1-\beta)\Delta$. Apply the entropy bound in Theorem~\ref{thm:uniform-potts} in place of~\eqref{eq:at}. Resampling a neighbor along with the chosen site can only increase the conditional entropy removed. This gives the same bound for~$P_{\beta,\eta}$ throughout this range, uniformly in~$\eta$.
\end{proof}

\paragraph{A lower bound on each graph.}\phantomsection\label{prf:overlap}
The same projection estimate that drives the upper bound also bounds the random fluctuations in the number of sites that remember their initial color. We prove that in the ranges of Theorems~\ref{thm:fast} and~\ref{thm:uniform-potts} the corresponding mixing times are at least
\[
             c_\varepsilon n\log(n/\delta)
       \qquad (n\ge n_0(\varepsilon),\quad 0<\delta\le1/4)
\]
on \emph{each} graph. For the lower bound alone we can include the exceptional pairs in Theorem~\ref{thm:uniform-potts}. We may also include a neighbor in a heat-bath update, provided that each site belongs to the chosen block with probability at most~$2/n$. All block choices here are independent of the colors. The latter condition holds, for example, on a union of cliques and isolated vertices with the rule of Theorem~\ref{thm:low-temperature}.

Write~$K$ for the kernel and~$\pi$ for its stationary law. Put~$S=q-(1-\beta)\Delta$, using~$\beta=0$ for proper colorings. For a starting configuration~$x$ let~$F_x(y)$ count the sites where~$x$ and~$y$ agree. Color symmetry and the singleton case of~\eqref{eq:sum-local} give
\[
      \E_\pi F_x=n/q,\qquad \Var_\pi F_x\le nq/S\le n(1+\varepsilon)/\varepsilon .
\]

\emph{The signal.} Put~$g_{ia}(y)=\ind_{\{y_i=a\}}-1/q$. The sum~$V$ of their squared norms in~$L^2(\pi)$ is~$n(1-1/q)$. The sum of their Dirichlet forms is exactly the expected Hamming distance in one stationary step, hence at most two. The operator~$K$ is positive semidefinite by conditional expectation and~\eqref{eq:metropolis}. For~$n\ge8$, Jensen's inequality applied to the combined spectral measures gives
\[
 \E_{x\sim\pi}\big[(K^t F_x)(x)-n/q\big]
   =\sum_{i,a}\langle g_{ia},K^t g_{ia}\rangle_\pi
   \ge V(1-2/V)^t\ge (n/2)\exp(-8t/n).
\]
Indeed the measures have total mass~$V$ and first moment at least~$V-2$.

\emph{The noise.} Write~$d$ for Hamming distance. From any two states at distance~$m$ we can couple a step to give expected distance at most~$(1+L/n)m$ with~$L=2+8/\varepsilon$. For Jerrum's chain use the same proposed site and color. Each disagreeing neighbor can change the legality of at most two proposals, and~$2\Delta/q\le2$.

For the heat bath select the same block. Let~$b$ count the edges from the block to exterior disagreements. Deleting those edges gives a common conditional law. Restoring them on either side amounts to accepting a sample with the product of their edge weights. The rejection probability is at most~$b(1-\beta)/S$, since even given the other block colors each individual color has probability at most~$1/S$. The two block laws are therefore within~$2b(1-\beta)/S$ in total variation. A maximal coupling creates at most two discrepancies on failure. Since~$\E b\le 2\Delta m/n$, this gives the asserted bound.

Consequently the Hamming Lipschitz constant of~$K^j F_x$ is at most~$(1+L/n)^j$. Starting at~$x$, expose the steps up to time~$t$. Two possible outcomes of one step differ at at most four sites. The martingale of conditional expectations~$(K^{t-j}F_x)(X_j)$ therefore gives
\[
              \Var_x F_x(X_t)\le 4t\exp(2Lt/n)
\]
by summing the squared conditional ranges divided by four. At~$t=\lfloor n\log n/(64(1+L))\rfloor$ some starting state has a signal at least~$n^{7/8}/2$, whereas both variances are~$o(n^{7/4})$. Testing at the midpoint of the means separates the laws by more than~$1/4$ for large~$n$.

Finally the first-moment bound gives a mean-zero eigenfunction with eigenvalue at least~$1-4/n$. Starting at a point of maximum absolute value gives distance at least~$(1-4/n)^t/2$. This supplies the~$n\log(1/\delta)$ term.

\section{Sharpness on bipartite graphs}\label{sec:sharp}

The weight in~\eqref{eq:si} becomes small when the palette approaches the degree. Could a more precise analysis avoid this loss for the heat bath? Following a pair of colors on a bipartite graph gives a sharp test.

\begin{proposition}\label{prop:sharp}
For integers~$q>d\ge2$, the smallest constant~$R$ such that
\begin{equation*}
 \Var_\mu\biggl(\sum_v u_v(X_v)\biggr)
 \le R\sum_v\Var_\mu u_v(X_v)
\end{equation*}
for every uniform proper~$q$-coloring of every finite~$d$-regular bipartite graph is~$q/(q-d)$. If~$q\ge d+2$, there are arbitrarily large such graphs on which \emph{each} of the two single-site chains needs at least~$(R/40)n\log(n/\delta)$ steps for every~$0<\delta\le1/4$.
\end{proposition}

\begin{proof}
The upper bound follows from~\eqref{eq:sum-local} with singleton weights~$q-d$. For the reverse direction put~$\epsilon_v=1$ on the left and~$-1$ on the right, and take
\begin{equation*}
 u_v(X_v)=\epsilon_v(\ind_{\{X_v=1\}}-\ind_{\{X_v=2\}})\,.
\end{equation*}
As in the correlation argument of Csikv\'ari and Lin~\cite[preprint, proof of Theorem~1.1]{CsLin}, condition on the set of vertices using these two colors and on the exterior coloring. All components of the induced subgraph, including cycles, have independent fair orientations. The signal is a common sign throughout each component. With~$C(v)$ the component containing~$v$ when~$X_v\in\{1,2\}$, this gives
\begin{equation*}
 \frac{\Var_\mu(\sum_v u_v)}{\sum_v\Var_\mu u_v}
 =\frac{\E_\mu\sum_C|C|^2}{2|V|/q}
 =\frac1{|V|}\sum_v \E_\mu[|C(v)|\mid X_v\in\{1,2\}]\,.
\end{equation*}

Pin some left vertices to color~$1$ and some right vertices to color~$2$. At a free left vertex~$v$, color~$1$ is at least as likely as any other color~$a$. Indeed, if~$X_v=a$, its~$\{1,a\}$-component has color~$a$ on the left and~$1$ on the right, so contains no pin. Exchanging these colors throughout this component gives an injection into the extensions with~$X_v=1$. The same holds with the sides and colors interchanged. In particular a neighbor of a pinned site takes its prescribed alternating color with probability at least~$1/(q-1)$.

Starting with either orientation at~$v$, expose the colors along a simple path. By the injection, the probability of continuing the alternation for~$j$ edges is at least~$(q-1)^{-j}$. If the girth exceeds~$2r$, the paths of length at most~$r$ from~$v$ have distinct ends. Hence the last average is at least
\begin{equation*}
 1+\frac d{q-1}\sum_{j=0}^{r-1}\left(\frac{d-1}{q-1}\right)^j
 \ \longrightarrow\ \frac q{q-d}\,.
\end{equation*}
Here is a finite construction. Let~$W$ consist of the words of length at most~$r$ on~$d$ letters. For a letter~$a$, pair~$w$ with~$aw$ whenever~$|w|<r$ and~$w$ does not begin with~$a$. These disjoint transpositions define an involution~$\tau_a$ fixing all unpaired words. Join~$(\sigma,b)\in\mathrm{Sym}(W)\times\{0,1\}$ to~$(\tau_a\sigma,1-b)$ for each~$a$. This is a simple $d$-regular bipartite graph. A nonbacktracking path of length at most~$r$ from~$(\sigma,b)$ to~$(\pi,b')$ is determined by its endpoints. Indeed~$\pi\sigma^{-1}$ sends the empty word to its letters in reverse order. This gives exactly the distinct endpoints used above. For a construction by iterated lifts see Ostrovskii~\cite{Ost}.

\paragraph{From variance to mixing.}
We record the product argument also used for the lower bounds below. It is a form of Wilson's method~\cite{Wil,LPW}. Take~$k$ disjoint copies of an $s$-site system, possibly with isolated sites, for a total of~$n$ sites. Each step updates the copy containing a uniform site. The stationary law is the product of the individual laws. Suppose the reversible chain on one copy has a centered eigenfunction~$h$ of eigenvalue~$1-\gamma$, normalized so that~$\max h=\|h\|_\infty=1$. If~$k^2\ge256n$, $s\gamma\le a$ and~$a>0$, then
\begin{equation}\label{eq:many-copies}
 \mix(\delta)\ge\frac{n}{10a}\log(n/\delta),\qquad 0<\delta\le1/4.
\end{equation}
Indeed start every copy at a maximizer. With~$\lambda=1-s\gamma/n\ge1/2$ and~$u=\lambda^t$, the sum~$Y$ of the copies of~$h$ has mean~$ku$ at time~$t$. Products on two different copies have eigenvalue~$2\lambda-1\le\lambda^2$, so their covariances are nonpositive. Thus~$\Var Y\le k$ both at time~$t$ and in equilibrium. If the distance is at most~$\delta$, testing one copy gives~$u\le2\delta$. Applying Cauchy--Schwarz to the difference of the laws gives~$(ku)^2\le2\delta(2k+(ku)^2)$, hence~$ku^2\le2$. Consequently~$nu^5\le\delta$, and~$-\log\lambda\le2a/n$ gives~\eqref{eq:many-copies}.

For~$q\ge d+2$ choose an $s$-vertex example above with variance ratio at least~$R/2$. For~$f=\sum_v u_v$ the heat-bath Dirichlet form is at most~$s^{-1}\sum_v\Var u_v$. The proposal form is smaller by~\eqref{eq:metropolis}. Thus~$s\gamma\le 2/R$ for either chain. Apply~\eqref{eq:many-copies} with arbitrarily many copies and no isolated sites.
\end{proof}

At~$d=q-2$ the factor~$R$ is~$q/2$. The example also gives a lower bound on the constant in Theorem~\ref{thm:at}. Substitute~$1+t f$ in~\eqref{eq:at} and compare second derivatives at zero. This yields~$\Var f\le K_\varepsilon D(f)$, so taking~$q$ to be the least integer at least~$(1+\varepsilon)d$ and sending~$d$ to infinity gives~\mbox{$K_\varepsilon\ge(1+\varepsilon)/\varepsilon$}.

\clearpage
\part{The Last Proof: Jerrum's Conjecture}\label{part:endpoint}
\section{Localizing the forest energy}\label{sec:endpoint}

How large can a tree be if we sample its flip in proportion to the
squared change of $f$? Cutting the tree leaves branches that can
flip independently. We first count such cuts without using $f$.

On a finite space take labeled moves $e=(x_0,x_1)$ of masses $m_e>0$.
For a real function $f$ write
\begin{equation}\label{eq:mark}
 w_e=m_e(f(x_0)-f(x_1))^2,\qquad [h]=\sum_e w_e h_e .
\end{equation}
Allow specified replacements of the ends by opposite corners $y_z,y_{-z}$
of cubes of states indexed by signs, at nonnegative rates. A point is
allowed. In dimension at least two bound the arriving mass times rate
at each starting sign by a common number and charge that number to
every directed edge. In dimension one charge only the actual arrivals
in each direction. Each charged edge must be a specified move.
Let $F_e$ be the rate out of $e$, $I_e$ its charges divided by $m_e$,
and $L$ the sum of
$m_e\sum_{j=0,1}(f(x_j)-f(y_{(-1)^jz}))^2$ times rate.

Write $h\preceq g$ if $h\le g+F-I$ on every move for some such
replacements. These comparisons add and compose by pooling rates.

\begin{theorem}[Forest energy comparison]\label{lem:cut}
If $t\preceq g$, the same rates give, for every $f$,
\[
 [t]\le[g]+2\sqrt{2L[F]} .
\]
To count a blocked change, charge the site that blocks it.
Suppose sites in disjoint blocks $Y_i$ carry weights $b_v\ge0$
depending on the move, with $\sum_{v\in Y_i}b_v\le K$.
On each move a parameter $P$ specifies $u_v\in[0,1]$ and $a_v,c_{vi}\ge0$
with $K\sum_i c_{vi}\le1/8$ and $\sum_v a_v c_{vi}\le1/8$.
Give each site a price $0\le r_v\le3$ depending only on $P$ and
the weights outside its own block. Set $W_i=\sum_{v\in Y_i} b_v r_v$.
If for all such prices
\begin{equation}\label{eq:cut}
 t+\sum_i W_i\preceq
 g+\sum_v a_v r_v+\sum_v b_v\Big(u_v+\sum_i c_{vi}W_i\Big),
\end{equation}
then one choice gives $t\preceq g+2\sum_v a_v u_v$.
\end{theorem}

\begin{proof}
With weights mass times rate, the squared norm after replacement
is at most $[I]$. Indeed on cubes of dimension at least two
use the common bound and, for uniform signs,
\begin{equation}\label{eq:sign-split}
 \E(f(y_z)-f(y_{-z}))^2\le4\Var f(y_z)
 \le\sum_i\E(f(y_z)-f(y_{z^{(i)}}))^2
\end{equation}
by the \hyperref[prf:bits]{variance bound for independent bits},
where $z^{(i)}$ reverses sign $i$.
Thus $\sqrt{[F]}\le\sqrt{[I]}+\sqrt{2L}$ and $[F-I]\le2\sqrt{2L[F]}$.

On each move solve $V_i=2\sum_{v\in Y_i}b_v(u_v+\sum_j c_{vj}V_j)$.
This contracts by $1/4$ in sup norm, so $0\le V_i\le8K/3$.
For $v\in Y_i$ set $r_v=2(u_v+\sum_j c_{vj}V_j^{(-i)})$, replacing
equation $i$ by $V_i^{(-i)}=0$. This omits the weights in $Y_i$
and $r_v\le8/3$.
By monotonicity and contraction in the other rows,
$\|V-V^{(-i)}\|_\infty=V_i$, giving $3V_i/4\le W_i\le V_i$.
In~\eqref{eq:cut} the two sums on the right cost at most
$2\sum_v a_v u_v+\sum_i V_i/4$ and $\sum_i V_i/2$ respectively.
\end{proof}

\paragraph{A slow test.}
If~\eqref{eq:one} fails take centered tests with $\Var_\mu f=1$ and
$\Etree(f)>2j n^{j+2}\Eone(f)$ as $j\to\infty$.
By~\eqref{eq:tree-both} and~\eqref{eq:single-energy},
$D(f)\le nR\,\Eone(f)<n^{-j}/j$ since $R\le n$. Thus
\begin{equation}\label{eq:regime}
 n\to\infty,\quad q/\log n\to\infty,\quad
 \Delta+2\le q\le2n,\quad D(f)=\epsilon_n,\quad \nu=f^2\mu .
\end{equation}
Here $\epsilon_n$ denotes any quantity smaller in absolute value
than every fixed inverse power eventually. The first two limits follow from $1\le n2^\Delta D(f)$ by~\eqref{eq:small}.
For $q>2n$ use~\eqref{eq:leave-k} with $k=2$, then~\eqref{eq:small}
on pairs or singletons, counting each site at most $n$ times.
This gives $1\le4nD(f)$.

For each unordered color pair $p$ choose a family closed under
connected subsets. Call the holders of $p$ users and mark every whole
tree component $T$ of the users belonging to the family. Sum~\eqref{eq:mark}
over all pairs and marks with moves $(x,x^T)$ of mass $\mu(x)$, $t=|T|$.
For fixed $m$ in Hamming distance,
\begin{equation}\label{eq:station}
 \sum_{d(x,y)\le m}\mu(x)(f(x)-f(y))^2
 \le 2\sum_{|U|\le m}q^{|U|}\E\Var(f\mid X_{V\setminus U})
 \le(nq)^{O_m(1)}D(f)=\epsilon_n
\end{equation}
by counting fillings and using~\eqref{eq:small}.
Hence bounded trees have negligible weight. In $\preceq$ allow
polynomial total rate per move, bounded Hamming changes at each end and an additive
error on the right bounded by a polynomial times an indicator of a
$\nu$-negligible event at both ends. Then $h\preceq g$ gives
$[h]\le[g]+\epsilon_n$ by Theorem~\ref{lem:cut}. Indeed each end
has polynomially many marks, so $[F]\le n^{O(1)}$ and $L=\epsilon_n$.
This works also for $\nu$ with a fixed zero end (test events only at
the first end) and for smaller masses. Write $\av h=\E_\nu h$.

\paragraph{Cutting a tree.}
Write $N[U]=U\cup N(U)$, $N[v]=N[\{v\}]$, $d_U(v)=|N(v)\cap U|$.
Give a set meeting $T$ the same new filling at both ends,
keeping exterior user positions fixed and separating them from new
users. The remaining branches are whole trees. Given one branch and
the old user positions we recover the old component and all branches,
independently of signs. Thus we can sum arrivals for this cube at each
starting corner before taking the maximum. A branch touches a removed
user, whose old color is forced for a single-vertex cut.

Let $P_v=[q]\setminus X(N(v))$, $A_v=|P_v|$.
If $h_c$ neighbors of $v$ use $c$, put
\begin{equation}\label{eq:robust}
 R_v^0=q-d_v+\min_{|p|=2}\sum_{c\notin p}(h_c-1)_+
 \ge A_v-2\max_c h_c .
\end{equation}

\begin{theorem}[Localization]\label{thm:localize}
Suppose $\nu(\exists v\in S:R_v^0<5aq)=\epsilon_n$
for fixed $0<a<1/100$. For any fixed $\theta>0$
there are families of marks with
\begin{equation}\label{eq:localization}
 [1]\ge n^{-C},\qquad s_T\preceq\theta t+C,
 \qquad s_T=|T\cap S|,\quad C=C(a,\theta).
\end{equation}
\end{theorem}

\begin{proof}
Choose $\lambda\le a/100$ and $\zeta>0$ small enough that
$\zeta/a+\lambda/a^2\le\theta$. Sample $D\subseteq S$ at rate
$\lambda/2$. Since $q/\log n\to\infty$, binomial tails give a choice
with $d_D\le\lambda q$ everywhere and $d_D\ge\lambda\zeta q/4$ on
$H=\{v:d_S(v)\ge\zeta q\}$. Retain the trees visiting $J=H\setminus D$
at most $k=\lceil64/(\lambda\zeta)\rceil$ times.

Cut at each $v\in T\cap S$ at rate $1+a^{-1}\ind_{v\in D}$,
choosing uniformly from $P_v\setminus p$. Skip cuts with fewer
than $aq$ choices, when $A_v<aq+2$ at both ends. In reverse $v$ touching a
branch costs its rate divided by $aq$. Thus
\[
 s_T+a^{-1}|T\cap D|\preceq
 (aq)^{-1}\sum_{u\in T}(d_S(u)+a^{-1}d_D(u))
 \le\theta t+a^{-1}(k+|T\cap D|) .
\]
Cancel the visits to $D$. It remains to bound $[1]$ from below.

\section{Erasing sites without revealing the test}\label{sec:orders}
For any $U\subseteq J$ with $|U|\le k$, pin $J\setminus U$.
All active trees avoid the pins and have at least two spares,
so~\eqref{eq:tree} in the original law gives
\begin{equation}\label{eq:pinleft}
 \E\Var(f\mid X_{J\setminus U})\le [1]/4 .
\end{equation}
Write $z=X_{V\setminus D}$. At $i\in D$ compute $R_i$ as
in~\eqref{eq:robust}, keeping $q-d_i$ but omitting slots in $D$.
This costs at most $\lambda q$. Put $E=\{R_i\ge4aq\ \forall i\in D\}$,
$g=\ind_E\E[f\mid z]$. Since $z$ includes $X_J$,
\[
 \E(f-g)^2\le\nu(E^c)+\E\Var(f\mid X_J)\le[1]/4+\epsilon_n .
\]

\paragraph{Reporting a repetition.}
Visit $D$ in uniform random order, skipping pinned sites.
At a live $i$ order its slots once and for all, exterior first.
Present neighbors supply their color, erased ones their ban at $i$
(even if redundant) or an empty slot. The line size $A$ splits into
weights $m_y$ of reports. The base has weight $q-d_i$. Each empty
slot gives a unit report naming it. Each repetition gives one unit
divided as follows.

For a repeated color $c$ at slot $v$, toss independent coins for
earlier holders, fair outside $D$, always heads inside. Report $c,v$
and the last head, falling back to the first holder if all tails.
Include the case in the report. Its probability factors over slots.
Both require the named entries. A last head requires a head at the predecessor
and no heads between. The fallback requires no holder before the
predecessor and tails on every holder before $v$.

Draw $y$ with probability $m_y/A$ and erase $i$. Summing its color
cancels $A$, leaving the product of one-site factors on legal colorings.
Keep pins, pin named holders if present and multiply activities
without rescaling.
A live member of $D$ receives at most one hard ban per erasure.
Call the base and last heads with $v$ exterior \emph{good}. They only
read exterior slots and cost each unpinned neighbor at most half
a unit of activity. Other reports cost at most one. Thus live $j$ has
spare at least
$w_j=q-d_j+\tfrac12\#\{\text{adjacent good erasures}\}$.

\paragraph{How much can one report explain?}\label{sec:scores}
Write $h_t$ for the first $t$ sites and outcomes,
$V_t=\E\Var(g\mid h_t)$. Given the prefix and next live $i$, let
$\rho$ be the law of the remaining colors after the base report.
Then $Y$ and these colors have joint law $m_y\rho/\bar A$,
$\bar A=\rho A$. Write $\pi,\pi_y$ for the color marginal and
conditionals and omit null reports. Put
\[
 d_y=\pi_y g-\pi g,\quad G=\E d_Y^2,\quad
 e_y=\ind_{\{y\ {\rm good}\}},\qquad r=(4aq-R_i)_+^2/q.
\]
We transfer the gain $G$ from all reports to tests centered on the
good ones. Solve for $v$ in $L^2(\rho)$
\begin{equation}\label{eq:score-equation}
 rv+\sum_y m_y(H_y-d_y)=0,\qquad H_y=e_y(v-\pi_yv).
\end{equation}
The operator on $v$ is symmetric with form
$\rho(rv^2)+\bar A\E H_Y^2$. Its kernel lies in the constants by the
base report, and $\E d_Y=0$. Testing with $g$ gives $\E[gH_Y]=G$
since $rg=0$.

Write $\mathcal D_i(v)=\sum_{p,T}(\Delta_T v)^2/k_T$ with flags
as in~\eqref{eq:joint}, all active trees and $k_T=|N(i)\cap T|$.
Omit $k_T=0$, when the slot data in~\eqref{eq:score-equation}
are unchanged and the positive base coefficient fixes $v$.
For $B=\E\mathcal D_i(H_Y)$ under the children,
$B+\Var_\pi v\le(2q/\bar A)\E_\rho\mathcal D_i(v)$.
Indeed $\pi\le(q/\bar A)\rho$ and~\eqref{eq:forest-master} on the base
child gives $\Var_\rho v\le\E_\rho\mathcal D_i(v)/4$ since $|T|\ge k_T$.
Given the colors, reports only thin unused flags, so every surviving
flip has $|\Delta_T H_y|\le|\Delta_Tv|$.

Write primes after a flip and put $\delta_y=(m_y-m'_y)_+$. We have
\[
 \sum_y|m_y-m'_y|\le10 k_T,\qquad
 \sum_{p,T}\delta_y\le3q m_y,\qquad \sum_{p,T} k_T\le q^2 .
\]
Couple the coins across one slot change. For either affected color,
the $l$th later holder can change its report only if the intervening
holders all give tails. Including the slot itself this costs at most
$2(1+2\sum_{l\ge1}2^{1-l})=10$ in $\ell^1$.
Each named slot changes in at most $q-1$ flips. Any other slot can
reduce a report only by acquiring its color, at most once.

Subtract~\eqref{eq:score-equation} at the two ends. The coefficient
of $v-v'$ from common weights is
$\min(r,r')+\sum_y e_y\min(m_y,m'_y)\ge a^2q$.
Indeed the base and exterior reports outside $p$ give at least half
of either robust count. If both counts are below $3aq$ use the penalty.
With $z_y=H_y-d_y$ the remainders are $\sum_y\delta_y z_y+(r-r')_+v$
and their reversals.
By Cauchy--Schwarz and $|\sqrt r-\sqrt{r'}|\le k_T/\sqrt q$,
\[
 \frac{(\Delta_Tv)^2}{k_T}\lesssim_a
 q^{-2}\sum_y\delta_y z_y^2+k_T q^{-3}r v^2+\text{reversed terms}.
\]
Sum and reverse at fixed flags. Testing~\eqref{eq:score-equation}
with $v$ and using $\E[d_Y H_Y]=0$ yields
\[
 B+\Var_\pi v\lesssim_a \frac{\rho(rv^2+\sum_y m_y z_y^2)}{\bar A}
 =G+\E[d_Yv]\le G+\sqrt{G\Var_\pi v}.
\]
Consequently $B\lesssim_a G$.

\paragraph{All insertion positions.}
In $h_t$ mark a good erasure $i$ whose slot, even if empty, is
never named later in this prefix. Move it to position $t$ and call its test there $H_i$.
The report of $i$ reads only exterior slots. An intervening report
can test the slot of $i$ only by banning a color. Before the move the
empty slot passes every such test. After the move the bans reduce
the line size at $i$, which cancels its own denominator when summed
out. All other factors agree. Thus moving
$i$ preserves the joint mass of the prefix and remaining coloring,
including the conditional flags. Every last good erasure has all
$t$ marked insertion positions and $H_i$ remains centered.

Sum these tests to get $H'$, taking zero gains and tests on skips.
The bijection, uniform order and~\eqref{eq:forest-master} yield
\[
 \E[gH']=t\E G,\qquad
 \E[(H')^2]\le\E\sum_{i,p,T}(\Delta_T H_i)^2/k_i(T)
 =t\E B\lesssim_a t\E G .
\]
Here $k_i(T)=|N(i)\cap T|$, omitting zeros. Use masses $w_j$ (one
on pins) and Cauchy--Schwarz
with $\sum_i k_i(T)\le2\sum_{j\in T}w_j$. Conditional centering gives
$(t\E G)^2\lesssim_a V_t\,t\E G$. As the next site is independent of
the coloring given the prefix,
$V_{t-1}-V_t=\E G\lesssim_a V_t/t$.
Thus $\Var g\le(2n)^{O_a(1)}V_{|D|}$ by multiplication.

\paragraph{Forgetting the reports.}\label{sec:lift}
Fix $X$ on $E$ and the order. At a live center the base and exterior
repetitions total $M\ge4aq$, so the good probability is at least
$M/(2A)\ge M/(2M+2\lambda q)>1/3$. Each interior slot has probability
at most $2/A$ of being named, since it can serve as predecessor
only for the next holder.

For $j\in J$ put $B=N(j)\cap D$. Skipping any of $B$ requires
an earlier report naming it. The conditional probabilities of naming
a later member sum to at most
$\sum_{i\in D}d_B(i)/(2aq)\le\lambda |B|/(2a)$.
By coupling each count to independent coins with these bounds,
except with probability $\exp(-\Omega(|B|))$, at least $|B|/4$
visits to $B$ are good erasures or skips and at most $|B|/16$
reports name later members, each naming at most two.
Thus every surviving $j\in J$ has spare at least $|B|/16\ge q/k$
except on negligible $g^2$-mass.

Given the final history $h$, use~\eqref{eq:leave-k} on these live
sites. The other members of $J$ are recorded. Extend the sum over
exceptions to all $U\subseteq J$ of size at most $k$ and forget $h$,
\[
 V_{|D|}\le \sum_U\E\Var(g\mid h,X_{J\setminus U})+\epsilon_n
 \le \sum_U\E\Var(g\mid X_{J\setminus U})+\epsilon_n
 \le(n+1)^k[1]+\epsilon_n
\]
by $\Var(g\mid\cdot)\le2\Var(f\mid\cdot)+2\E((f-g)^2\mid\cdot)$
and~\eqref{eq:pinleft}.
Now $1\le2\Var g+2\E(f-g)^2$ gives the required lower bound.
\end{proof}
\section{Releasing a color on an island}\label{sec:islands}
We seek a set $S$ as in Theorem~\ref{thm:localize} with
\begin{equation}\label{eq:pair-moment}
 t\preceq K s_T \qquad\text{for every choice of families.}
\end{equation}
We will group the other vertices into nearly complete sets called islands.
In what follows we allow negligible additive errors.

An island $Y$ has $m$ rows with $|m-q|,D_v\le q/1000$, where
$D_v=m-1-d_Y(v)$. Pin its exterior. Each row keeps at least $d_Y(v)+2$
colors, missing at most $q/500$. Call a color \emph{heavy} if absent
from at least half these lists and \emph{light} otherwise.
Fewer than $q/200$ are heavy. Put $a_Y=q^{-1}\sum_{v\in Y} A_v$.

\begin{lemma}[Release]\label{lem:release}
For $1\le |p|\le2$ with at least $|p|$ users on $Y$, one can remove
a specified user $v$ from the user set, preserving all other users'
labels, by changing at most three rows. The rate is at least
$(D_v+a_Y)/200$, with inverse rate at most four per old color at $v$.
The new color there was unused or had a unique source on $Y$.
One may exclude $q/100$ colors and $q/100$ sources for this choice.
\end{lemma}
\begin{proof}
Call a row exceptional if it uses $p$, a heavy color or a color
repeated on $Y$. Let $N$ count exceptional rows and $u$ count users.
For $H\subseteq Y$,
\begin{equation}\label{eq:blockers}
 \sum_{z\in H}|P_z\setminus(p\cup\{X_z\})|
 \ge (1-|p|)|H|+N(|H|-1-\max D_v)-m(N-u)/2 .
\end{equation}
The two spares give the first term if we charge every neighbor
one blocked color. Each exceptional row costs at least
$|H|-1-\max D_v$ in this count. Users actually block nothing
outside $p$. Other exceptional rows block at most $m/2$ choices
each on average, since a repeated color blocks at most $m$ in total.

With $p=\varnothing$ and $H=Y$ this also gives
\begin{equation}\label{eq:slack-island}
 \#\{\text{heavy or repeated holders}\},\quad
 \#\{\text{unused light colors}\}\le3a_Y ,
\end{equation}
the latter since an unused light color is available on over half the rows.

Now let $H$ be the $m-N$ ordinary rows. For $N\ge q/4$ give $v$ an
unused light color outside $p$ at rate one per choice. There are at least
$q-q/200-2-|H|-N/2-q/500-q/100\ge q/10$ choices.
Otherwise the left side $qB$ of~\eqref{eq:blockers} satisfies
\[
 qB\ge N(m/2-N-1-\max D_v)\ge qN/5,\qquad
 a_Y\le B+N+3m/q\le B+5N ,
\]
since $mu/2\ge(|p|-1)|H|$.

For distinct $z,w\in H$ pass $X_z$ to $w$ and $X_w$ to $v$.
Give $z$ a counted alternative different from $X_w$ at rate $q^{-2}$,
or give it $X_w$ at rate $q^{-1}$ if $z\not\sim v$.
For each alternative and each such nonneighbor, respectively, lists
and exclusions leave at least $|H|-2-m/2-2q/500-2q/100\ge q/5$ choices
of $w$. This gives rate at least $(B+(D_v-N)_+)/5\ge(D_v+a_Y)/200$.
In reverse specify $w,z$ in the first rotation and only $w$ in
the second, since $z$ is then the sole other holder of the new color
at $v$. The total inverse rate is at most $1+m^2/q^2+m/q<4$.
\end{proof}
\section{Where are many colors available?}\label{sec:geometry}

Set $H_v=N[v]$, $t_v=A_v-1$, $\chi=\eta^4$, $h_0=\chi q$.
Let $e$ count induced or crossing edges. Constants here are absolute.
Fix $b>0$ small, then $\eta>0$ sufficiently small, before taking $n$ large.

\paragraph{One partition.}
Among seeds $v$ with $C(v):=2e(N(v))+d_v\ge(1-\chi)q^2$ choose a maximal
family whose $H_v$ have pairwise intersections of size at most $q/2$.
For each selected $H=H_v$ take
$Y=\{y:|H_y\cap H|\ge(1-3\eta/4)q\}$. These islands are disjoint.
Indeed $|H_y|\le q$, and every seed neighborhood $H$ has
$\sum_{x\in H}(q-|H_x\cap H|)\le\chi q^2$, bounding also its edge boundary.
An unselected seed neighborhood $H'$ meets some selected $H$ in
$>q/2$ rows, one with combined deficit $\le4\chi q$.
Thus $|H\cap H'|\ge(1-4\chi)q$, so its seed is covered.
The boundary gives $|Y\setminus H|\le2\chi q$ and the deficit gives
$|H\setminus Y|\le2\chi q/\eta$. Hence with $S$ the remaining singletons,
\begin{equation}\label{eq:extract}
\begin{gathered}
 \big||Y|-q\big|,D_y\le2\eta q,\quad d_{Y^c}(y)\le\eta q\ (y\in Y),\\
 e(Y,Y^c)\le(3+2/\eta)\chi q^2,\quad d_Y(s)<(1-\eta/2)q\ (s\in S).
\end{gathered}
\end{equation}

\begin{proposition}[Available colors]\label{prop:palette}
Put $\beta_s=\eta^2$ if $d_Y(s)\ge q/100$ for some island (strong)
and $\beta_s=\chi$ otherwise (weak). For small absolute $b>0$
and $a_s=b\beta_s$,
\begin{align}
 \nu(\exists s\in S:A_s<a_s q)&=\epsilon_n,\label{eq:floors}\\
 \sum_{y\in Y}\ell_y&\le L_0q,\qquad
 \ell_y=\sum_{s\in S\cap N(y)}2/(a_s q),\quad L_0=12/b .\label{eq:ell}
\end{align}
\end{proposition}
Indeed at most $2\chi q$ weak sites in $H\setminus Y$ contribute,
each missing $>.9q$ members of $H$. Adding the original boundary
and the new rows gives at most $5\chi q^2$ weak incidences.
Strong ones number at most $\eta^2 q^2$ by~\eqref{eq:extract}.

Fix $0<h\le1$ varying by a factor at most $\ee^2$ under $2\eta^{-2}$
site changes. Write $H=\av h$, $R_v=\av{h/t_v}$. We will show
$\beta_s qR_s\lesssim H$ on $S$.

\paragraph{Strong singletons.}
At most $2A_v$ neighbors of $v$ have a repeated color, by counting
excess occurrences. For $d_Y(s)\ge q/100$ and $A_s\le\eta^2 q$,
swap throughout $Y$ a color unique in $N(s)$ at a neighbor in $Y$
with one occurring in $N(s)$ only outside $Y$. There are at least
$q/200$ and $q-A_s-d_Y(s)\ge\eta q/3$ choices. Excluding colors
with more than $\eta^{-2}$ holders on $Y$ loses at most $2\eta^2 q$
on either side. Each boundary edge forbids at most two pairs,
leaving at least $\eta q^2/2000$ swaps raising $A_s$ by one.
In reverse a repeated neighbor and an available color suffice.
Thus by~\eqref{eq:station},
$\eta q^2\av{(h/t_s)\ind_{\{A_s\le\eta^2 q\}}}
\lesssim\av{hA_s^2/t_s}\lesssim qH$, as required.

\paragraph{One collision estimate.}
At a fixed vertex $v$ put $w=h/t_v$.
For $l\sim v$ let $z_l=\ind_{P_v\cap P_l}/t_l$ and $g_l=1-\|z_l\|_1$.
For \emph{any} subset $\Lambda\subseteq N(v)$, even one depending
on the coloring, we have
\begin{equation}\label{eq:collide}
 \av{w\Big(|\Lambda|+\sum_{l\sim v}g_l\Big)}
 \le O(H)+\sqrt{R_v\av{h\sum_{l\in\Lambda}(1+d_\Lambda(l))/t_l}}.
\end{equation}

Give a neighbor a uniform alternative. It becomes repeated at $v$
with probability $g_l$. For two nonadjacent neighbors $l,r$ the
chance of independent changes to the same color in $P_v$ is
$z_l\cdot z_r$. In reverse there are at most $2A_v$ repeated neighbors
and at most as many ordered pairs with a color occurring exactly twice.
Each costs at most one since the lines are unchanged. We can drop any restriction to $\Lambda$ in these nonnegative sums.
Thus against $w$ the
$g_l$ and all nonedge products together cost $O(\av{wA_v})=O(H)$.

The vectors omit $X_v$ and hence use at most $t_v$ coordinates.
Consequently
\[
 |\Lambda|\le\sum_{l\sim v}g_l+\sqrt{t_v}\Big\|\sum_{l\in\Lambda}z_l\Big\|_2 .
\]
In the squared norm the diagonal and adjacent terms starting at $l$
cost at most $(1+d_\Lambda(l))/t_l$. Separate the nonedge sum $B$
using $\sqrt{t_v B}\le t_v+B$, then apply Cauchy--Schwarz against
$w$ to the remaining square root. This proves~\eqref{eq:collide}.

Draw an arrow $v\to l$ for $l\sim v$ in an island $Y$ with
$v\notin Y$ and $d_Y(v)<q/100$. We claim
\begin{equation}\label{eq:narrow}
 \av{w\sum_{v\to l}\left(\frac{D_l+a_Y}{A_l}+
       \ind_{\{X_l\ {\rm light\ in}\ Y\}}\right)}\lesssim\av{wA_v}.
\end{equation}
Release $l$ from its color by Lemma~\ref{lem:release}, multiplying by
$w(A_l^{-1}+\ind_{\{X_l\ {\rm light}\}}/(D_l+a_Y))$.
If $A_v\le q/100$, exclude $P_v$ and all sources in $N(v)\cap Y$.
Then $l$ becomes repeated at $v$. Otherwise $A_v>q/100-3$
in the image. Either way the image gives $O(A_v)$ choices of $l$.
Its old color belongs to its new line. Of those $A_l$ choices at most
$3a_Y+1+D_l$ are light by~\eqref{eq:slack-island}, since any other
holder must be a nonneighbor. Lightness is unchanged. As $A_l,a_Y$
change by at most three, inverse prices sum to $O(w)$ per $l$.

\paragraph{One maximum.}
Let $d^\to(v)$ count the arrows out of $v$ and put
$U=\max_v d^\to(v)R_v$. Take empty maxima to be zero. We will prove
\begin{equation}\label{eq:arrow}
 h_0\max_{s\in S}R_s\lesssim H+U,\qquad
 \av{h(q-|Y|)_+/a_Y}\lesssim H+U\quad\text{for every island }Y,
\end{equation}
then show that $U\lesssim H$.

Choose $s$ maximizing $R_s$ on $S$ if nonempty. Only the weak
case remains. All its island neighbors are arrow targets.
Apply~\eqref{eq:collide} with $\Lambda=N(s)\cap S$.
The last term is at most $\sqrt{C(s)} R_s$ by maximality. Since
$q-d_s\le A_s$, this gives
\[
 \tfrac12 h_0 R_s\le(q-\sqrt{C(s)})R_s\le O(H)+U .
\]

Put $\rho=(q-|Y|)_+$. At $y\in Y$, $\rho\le A_y+d_{Y^c}(y)$.
Charge each exterior edge $R_y$. Edges to other islands together
cost at most $U$ at $y$. For edges to $s\in S$, use
$1/t_y\le2g_s/t_y+1/t_s$. The first terms cost $O(H)$ per $y$
by~\eqref{eq:collide}, the second $O(q(H+U))$ over $Y$ by the
strong and weak bounds just proved and the incidences in~\eqref{eq:ell}.
Summing gives $\rho\sum_{y\in Y}R_y\lesssim q(H+U)$.
Use $1/a_Y\le(q/m^2)\sum_{y\in Y}1/t_y$.

\paragraph{Closing the estimate.}
Take $v$ attaining $U$ and write $d=d^\to(v)$. Let $\Lambda$ consist of targets
$v\to l$ holding heavy colors with $t_l\ge K(D_l+a_Y)$,
where $Y=Y(l)$ is the island of $l$ and $K\ge1$. The others cost $O(KH)$ against $w$
by~\eqref{eq:narrow}. For $l\in\Lambda$,~\eqref{eq:slack-island} and
$d_{Y^c}(l)\le D_l+(q-|Y|)_+$ give
$(1+d_\Lambda(l))/t_l\le(3+(q-|Y|)_+/a_Y)/K$.
Sum this bound over all $d$ fixed targets and apply~\eqref{eq:arrow}
in~\eqref{eq:collide} to get
\[
 U\lesssim KH+\sqrt{R_v d(H+U)/K}
          =KH+\sqrt{U(H+U)/K}.
\]
Fix $K$ large to obtain $U\lesssim H$.

Thus $\beta_s q R_s\lesssim H$. Take
$h=\exp(-\eta^2(A_s-a_s q)_+)$, so
$2b\beta_s qR_s\ge H-\exp(-\eta^2 a_s q)$.
Choosing $b$ small gives $H=\epsilon_n$, proving~\eqref{eq:floors}.
\section{How often can a tree visit the islands?}\label{sec:support}\label{sec:contacts}
Fix $p$. Let $Z$ be its island users and $Z_U=|Z\cap U|$.
For tree marks use $U=N[T]$, so $Z_U=t-s_T$ since $T$ is a whole
component. Separately take $T=\varnothing$ and any fixed $|U|\le q$.
Use moves $(x,\dagger)$ with $f(\dagger)=0$ and masses $\mu(x)\Phi(x)$
for $\Phi=\exp(-\eta(\xi q-Z_U)_+)$, $\xi>0$ fixed.
In both cases we claim, with $C$ depending only on $b$,
\begin{equation}\label{eq:contacts}
 Z_U\preceq CG,\qquad G=s_T+\eta t+\ind_{T=\varnothing}.
\end{equation}
Writing $A$ for the union of islands missing $T$, we have
$|A\cap U|\le qG$ by~\eqref{eq:extract}.

\paragraph{At most two anchors.}
Scan each island in order of increasing $D_v$ with fixed ties.
Keep a user as an anchor if adjacent to every earlier anchor.
They form a clique of size at most two. Put $b_v=1$ on anchors,
$8000/(D_v+1)$ on all later nonneighbors of anchors, including nonusers,
and zero elsewhere. Each anchor $u$ has at most $D_u$ later nonneighbors,
so $\sum_{v\in Y_i} b_v\le K=16002$.

Use the island rows as sites in Theorem~\ref{lem:cut}, with $P=T$
and $u_v=\ind_{\{v\in U\}}$. Write $d_{vi}=d_{Y_i}(v)/q$ outside
$Y_i$ and $d_{vi}=\eta$ inside. For any allowed prices put
\[
 B_i=\sum_{v\in Z\cup(T\cap S)}d_{vi},\qquad p_v=\sum_i d_{vi}W_i .
\]
For any fixed $l\ge0$,
\begin{equation}\label{eq:contact-price}
 Z_U+l\sum_i B_i W_i\preceq O(lG)+\sum_{v\text{ on islands}}b_v(u_v+l p_v).
\end{equation}
Indeed $l\sum_{v\in T}p_v=O(lG)$ by~\eqref{eq:extract} and $W_i\le3K$.
Pay anchors directly. Release each skipped user at rate $u_v$ on
$T$ and $u_v+l p_v$ off it by normalizing Lemma~\ref{lem:release}.
The anchors and $b$ are unchanged. Before weighting, the inverse rate is
at most $2\cdot4\cdot200/(D_v+1)$ since $a_Y\ge1$.
Off $T$ the mark and prices persist and the tilt costs at most $\ee$.
On $T$ the choices ignore the two user labels, so we cut at both
ends. Every branch still has $v$ in its closed neighborhood.
The two charges fit together since $1600(1+\ee)<8000$.

\paragraph{Switching an island.}
At the first end $x$ exchange the two colors of $p$ in fixed order on
$Y_i$ with a uniform ordered pair of distinct other colors. Reject if
either user set there exceeds $1/\eta$, new users see exterior users
or old users receive exterior neighbors' colors. Use this filling at
both ends, changing at most $2/\eta$ sites each.
At attempt rate $W_i$, with acceptance $\alpha_i$, we have
\[
 h:=\sum_i W_i\alpha_i\preceq O\Big(G+q^{-1}\sum_{v\in A}r_v\Big).
\]
Indeed at each starting corner the ordered pair determines the
old filling. Its current holders are the old users, so a specified
row costs at most $2/(q-2)$. For a cut drop $W_i\le3K$.
The image branch misses $Y_i$ and touches an old user there.
Thus all cuts cost $O(|A\cap U|/q)$. Otherwise the mark persists
and the caps bound the tilt ratio by $\ee$. The prices on $Y_i$
ignore changes there, and in reverse $b_v$ costs $O(1/q)$
since a later nonneighbor requires one of its $D_v$ nonneighbors
to have been a user.

\paragraph{Estimating acceptance.}
Sweep $S\setminus T$ by uniform updates forbidding $p$ next to $T$.
Each step fixes $\Phi,W_i,B_i$ and preserves mass at fixed mark.
For any such step $Q$, replacing $e$ by the edge $e'$ at rate
$Q(e,e')h'(e')$ gives $F-I=Qh'-h'$ for $h'\ge0$.
Thus $Qh'\preceq h'$, also for the sweep by working backwards.
The common line loses at most two colors. If its length is below
$a_s q/2$, stop and pay $3Kn$ in place of the final $h$.
Since both ends then violate~\eqref{eq:floors}, the same backwards
comparison gives $H\preceq h$ for the expected payment.
Put $p$ first on independent uniform draws. Each new singleton user
requires a draw at most $4/(a_s q)$, called a flag.

The proposed new users $A'$ are independent of the draws given the
initial coloring. Each row belongs with probability at most $2/(q-2)$,
so $\E|A'|\le3$ and $\E\sum_{v\in A'}\ell_v\le3L_0$ by~\eqref{eq:ell}.
The probability of passing the new size cap and seeing no adjacent flags
is at least
$\E\exp(-4\sum_{v\in A'}\ell_v)-3\eta\ge\exp(-12L_0)-3\eta$
by independence, $1-u\ge e^{-2u}$ for $0\le u\le1/2$, and Jensen.
Given the swept state other conflicts cost at most $2/(q-2)$ per edge.
There are at most $qB_i$ such edges by counting outward at old
users and inward from $Z\cup(T\cap S)$. The old cap fails only
if $B_i>1$.

Since stopping pays at least $\sum_i W_i$, for small $\eta$ we get
$\beta\sum_i W_i\preceq h+4\sum_i B_i W_i$
with $\beta=\tfrac12\exp(-12L_0)$.
Divide by $\beta$ and add~\eqref{eq:contact-price} with $l=4/\beta$.
Cancelling $l\sum_i B_i W_i$ yields~\eqref{eq:cut} with size $Z_U$, $g=MG$,
$a_v=M\ind_{\{v\in A\}}/q$ and $c_{vi}=M d_{vi}$ for large $M=M(b)\ge l$.
Indeed on island rows $d$ has row and column sums at most
$4\eta$ and $4\eta q$ by~\eqref{eq:extract}.
Take $4M(K+M)\eta\le1/8$
and use $|A\cap U|\le qG$ to get~\eqref{eq:contacts}.

\paragraph{Two consequences.}
For a tree $Z_U=t-s_T$. Absorb $C\eta t$ to get~\eqref{eq:pair-moment}.

For $T=\varnothing$ take $U=N(v)$. By~\eqref{eq:contacts},
$[Z_U]\le C[1]+\epsilon_n$. Splitting at $\xi q/2$ gives
$\nu(Z_U\ge\xi q)\le[1]=\av\Phi=\epsilon_n$.
Let $J_0$ indicate that fewer than $\xi q$ singleton neighbors use $p$.
Sweep with $\Phi=1$, paying $J_0$ at the end and one on stopping.
The payment has expectation at least $1-\epsilon_n$ from every start
by the flag tail (mean at most $4/(b\chi)$). Comparing backwards gives
$1-\epsilon_n\preceq J_0$, so $\av{1-J_0}=\epsilon_n$.
Take $\xi=b\chi/8$ and sum over vertices and pairs. Thus every
$h_c\le b\chi q/4$ except on negligible $\nu$-mass.
By~\eqref{eq:floors} and~\eqref{eq:robust} we obtain the hypothesis
of Theorem~\ref{thm:localize} with $a=b\chi/10$.
\section{The size of a random tree}\label{sec:route}

\begin{proof}[Proof of Theorem~\ref{thm:main}]\phantomsection\label{prf:A}
By the \hyperref[prf:reduce]{reduction in Section~\ref*{sec:comparison}}
we need only~\eqref{eq:one}. Suppose it fails.
Take the slow tests of Section~\ref{sec:endpoint} and the constant
$K\ge1$ in~\eqref{eq:pair-moment}. By Theorem~\ref{thm:localize}
with $\theta=1/(2K)$ there are marks with $[1]\ge n^{-C}$ and
\[
 t\preceq K s_T\preceq\tfrac12t+KC.
\]
Sample a mark $e$ with probability $w_e/[1]$ and call its tree $T_j$.
By Theorem~\ref{lem:cut}, $\E|T_j|=[t]/[1]\le2KC+o(1)$. Yet by~\eqref{eq:station},
$\Prb(|T_j|\le m)\le n^C\epsilon_n=o(1)$ for every fixed $m$.
The same random trees cannot satisfy both
\[
 \E|T_j|=O(1)
 \qquad\text{and}\qquad
 |T_j|\xrightarrow{\mathbb P}\infty .\qedhere
\]
\end{proof}

\clearpage

\appendix
\phantomsection
\addcontentsline{toc}{part}{Appendix. Further Developments of the Theory}
\label{nav:appendix}\label{part:branching}
\begingroup
\definecolor{folium}{RGB}{22,52,43}
\hypersetup{linkcolor=folium}
\setlength{\parindent}{0pt}
\newcommand{\appentry}[2]{\noindent\hyperref[#1]{\makebox[2em][l]{\ref*{#1}}#2\hfill\pageref*{#1}}\par}
\newcommand{\appthm}[1]{\hyperref[#1]{\makebox[1.44em][c]{\ref*{#1}}}}
\newcommand{\appsep}{\hspace{.13em}{\color{folium!56}\textperiodcentered}\hspace{.13em}}
\newcommand{\apphead}[2]{\par\vspace{1em}{\large\bfseries #1}\hfill{\small #2}\par\nobreak\smallskip}
\begin{center}
{\Large\scshape\color{folium} Appendix\par}
\vspace{.56em}
{\LARGE\bfseries Further Developments of the Theory\par}
\end{center}
\setlength{\parskip}{2.5pt}
The appendix begins with a single edge whose endpoints can exchange colors even though neither can change color alone. It ends with counting results in which the non-backtracking spectral radius replaces the maximum degree. Their proofs are in a companion paper.

\apphead{Applications of forest curvature}{Theorems \appthm{thm:serial-parallel}\appsep\appthm{thm:low-temperature}\appsep\appthm{thm:robust}}
On~$K_q$ with~$q$ colors, every coloring is frozen under single-site moves, yet edge swaps generate all permutations. How far does this observation extend? The \hyperref[thm:swap-entropy]{entropy inequality with exchanges} gives mixing bounds for both serial flips and parallel rounds. We trace the cost of an exchange down to zero temperature and study the effect of weak interactions on overlapping sets.

\smallskip
\appentry{sec:serial}{Serial flips, pair updates and the low-temperature limit}
\appentry{sec:parallel}{Parallel exchanges}
\appentry{sec:perturb}{Overlapping interactions and forbidden groups}

\apphead{Beyond the maximum degree}{Theorems \appthm{thm:branching}\appsep\appthm{thm:field-branch}\appsep\appthm{thm:balanced}\appsep\appthm{thm:three}}
Adding leaves can make the maximum degree arbitrarily large without changing the non-backtracking spectral radius. When does a bound on this radius suffice for approximate counting? We state the answers. Their proofs appear in a companion paper.

\smallskip
\appentry{sec:beyond}{Counting beyond the maximum degree}

\vfill
{\small\hyperref[sec:lean]{Formal proofs\enspace\pageref*{sec:lean}}\hfill
\hyperref[sec:references]{References\enspace\pageref*{sec:references}}}
\endgroup
\clearpage

% Nest each theorem under its section in the PDF outline.
\makeatletter
\def\toclevel@section{2}
\def\toclevel@subsection{4}
\def\toclevel@appresult{3}
\makeatother
\hypersetup{bookmarksdepth=3,bookmarksnumbered=true}
\newcommand{\appresult}[1]{\addcontentsline{toc}{appresult}{Theorem #1}}

% The letters I--K follow H, which is stated in the last section of the appendix.
\setcounter{mainthm}{8}

\pdfbookmark[1]{Applications of forest curvature}{group.serial}
\section{Serial flips and pair updates}\label{sec:serial}\label{sec:intro-exchanges}

Return to the frozen clique in Figure~\ref{fig:routing}. A swap along one edge already allows two vertices to change. We ask how rapidly a chain can mix when it can use only singletons and edges. We consider two update rules.

\begin{itemize}
\item In a \emph{serial} step use the chain of Theorem~\ref{thm:tree}, or use flip dynamics~\cite{Vig00,CV25}. The latter chooses a uniform vertex and a uniform color from~$[q]$. It exchanges the resulting two-color component of size~$j$ with probability~$P_j/j$ if the colors differ and all new colors belong to their lists. Here~$0\le P_j\le1$.
\item In a \emph{parallel} round choose a uniform unordered pair of distinct colors. Exchange each component of the pair independently with probability~$1/2$ if both orders respect the lists. This is the Wang--Swendsen--Koteck\'y (WSK) update at zero temperature~\cite{WSK,LS}.
\end{itemize}

In either rule one may leave every component of size greater than two unchanged. We call this the truncated rule. A round counts as one transition regardless of how many components change.

\begin{mainthm}[Serial and parallel exchanges]\label{thm:serial-parallel}\appresult{I. Serial and parallel exchanges}
Let~$L_i\subseteq[q]$ with~$q\ge2$ and~$S=\min_i(|L_i|-\deg(i))\ge1$. For the uniform law on proper list colorings the following bounds hold, including for both truncated rules.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If~$1+\Delta/S\le r$, the serial chains satisfy
\begin{equation*}
 \mix(\delta)\le C_{r,\alpha}\,n\,\frac qS\log(n/\delta)\,,
\end{equation*}
where flip dynamics requires~$\min(P_1,P_2)\ge\alpha>0$. The tree-flip bound depends only on~$r$ in its constant.
\item The parallel chain satisfies~$\mix(\delta)\le C_q\log(n/\delta)$.
\end{enumerate}
\end{mainthm}

For ordinary colorings with~$q\ge(1+\varepsilon)\Delta$ and~$q\ge\Delta+1$, part~\textup{(i)} gives~$O_\varepsilon(n\log(n/\delta))$ for fixed flip parameters with~$\min(P_1,P_2)>0$. At~$q=\Delta+1$ and fixed~$\Delta$ this includes graphs with frozen colorings. The factor~$q/S$ in the list bound accounts for proposals outside the chosen list. The parallel bound is proved in Section~\ref{sec:parallel}.

For a proper coloring a legal exchange on an edge is exactly a flip of a whole two-vertex component. An external neighbor of either endpoint in those two colors would create a conflict before or after the exchange. This identifies the exchange term in Theorem~\ref{thm:swap-entropy} with a transition of each serial chain.

\begin{proof}[Proof of Theorem~\ref{thm:serial-parallel}\textup{(i)}]\phantomsection\label{prf:Iserial}
All edges are cold. Put~$a=\min(\alpha,1/2)$, using~$a=1/2$ for tree flips. Write~$K$ for any of the four serial kernels, $P_i^{\rm site}$ for single-site heat bath and~$Q_{ij}$ for resampling the order of the two colors on~$ij$ given their multiset and the exterior. All kernels are reversible. In flip dynamics a component of size~$j$ has exactly~$j$ representations, so its transition probability is~$P_j/(nq)$ in either direction~\cite[Section~2.3]{CV25}. Here the scalar~$P_j$ is the flip parameter. For tree flips the rank test gives probability~$1/(2nq)$.

Each legal singleton change or adjacent exchange therefore has probability at least~$a/(nq)$. We have the entrywise bound
\begin{equation}\label{eq:serial-entry}
 K\ \ge\ \frac{a}{2nq}\biggl(S\sum_i P_i^{\rm site}+\frac1r\sum_{ij\in E_*} Q_{ij}\biggr)\,.
\end{equation}
Indeed the number of available colors at~$i$ is at least~$S$. If~$E_*$ is nonempty, $S=1$ and~$\Delta\le r-1$. Hence the diagonal on the right is at most~$3a/(4q)$, covered by proposing the current color. Off the diagonal each indicated change uses just one summand.

The remaining matrix, after division by its constant row sum, preserves the uniform law. Convexity of entropy and~\eqref{eq:ent-cost} give
\begin{equation*}
 \Ent_\mu f-\Ent_\mu(Kf)
 \ge\frac{a}{2nq}\biggl(S\sum_i e_i+\frac1r\sum_{ij\in E_*}u_{ij}\biggr)
 \ge c_r\,\frac{aS}{nq}\Ent_\mu f\,,
\end{equation*}
where the final inequality uses~$S=1$ whenever exchanges are charged.

\emph{A large palette.} We remove a possible~$\log\log q$ from a point start. Put~$T=32n^2\log(8n/\delta)/(a\delta)$. If~$q\le T$, the initial entropy is at most~$n\log T$. Otherwise put~$M=\max(S,T)$ and run
\begin{equation*}
 t_0=\left\lceil\frac{nq}{aM}\log(8n/\delta)\right\rceil
\end{equation*}
steps. Couple to a chain that ignores neighbors and accepts any in-list proposal with the singleton probability, including a refresh to the present color. Until the first discrepancy use the same vertex, color and coin. A discrepancy requires a proposal of a neighbor's color, so its probability by time~$t_0$ is at most~$t_0\Delta/q\le\delta/4$. Each site of list size at least~$M$ has refreshed by then except for an event of total probability at most~$\delta/8$, by a union bound.

Given the refresh times and sites in the independent chain, the last refreshed labels are independent and uniform in their respective lists. Thus the probability of any target together with coverage of the long lists and agreement of the chains is at most~$\prod_{\ell_i\ge M}\ell_i^{-1}$. Conditioning on success gives density at most~$2\prod_{\ell_i<M}\ell_i\le2T^n$ relative to~$\mu$, since~$M=S$ leaves no short lists. Another~$O_{r,\alpha}((nq/S)\log(n/\delta))$ steps suffice by the entropy contraction and the total variation estimate of Section~\ref{sec:times}.
\end{proof}

\paragraph{The cost of a size limit.}
Restrict either serial rule to components of size at most~$l\ge1$. For~$q>d\ge2$ put~$R=q/(q-d)$ and choose the $s$-vertex bipartite example of Section~\ref{sec:sharp} with~$\Var f\ge sR/q$. A trial can change the contrast~$f$ only if the chosen vertex or the proposed color uses one of the two marked colors. This has probability at most~$4/q$ in equilibrium. A component of size~$j\le l$ changes~$f$ by at most~$2j$ and flips with probability at most~$1/j$ after averaging over the~$j$ possible choices of its proposed vertex. Thus the Dirichlet form is at most~$\tfrac12(4/q)\cdot4l=8l/q$. By~\eqref{eq:many-copies}, the same arbitrarily large graphs require at least
\[
 \frac{nR}{80l}\log(n/\delta)
\]
steps for every size limit and every choice of flip probabilities, at~$0<\delta\le1/4$. This includes~$q=d+1$.

\begin{corollary}[A nearby second spare]\label{cor:nearby-spare}
Fix~$q,L$. Suppose all sites have a spare and every tight site is within graph distance~$L$ of a site with at least two spares. The single-site heat bath and uniform proposals from~$[q]$ with rejection mix in~$O_{q,L}(n\log(n/\delta))$ steps.
\end{corollary}

\begin{proof}
Enlarge each edge of~$E_*$ by a shortest path from one endpoint to such a site. After any exterior pinning this connected set still has one spare everywhere and two at the end of the path. Lemma~\ref{lem:root-swap} gives single-site connectivity. Its conditional entropy is thus bounded by~$C_{q,L}$ times the sum of the single-site entropies there. Indeed there are at most~$q^{L+2}$ equiprobable states, so the path variance bound and bounded-density argument of Lemma~\ref{lem:finite-temp} apply. The set entropy dominates~$u_{ij}$ on averaging, and each site is used a bounded number of times since~$\Delta<q$. Apply~\eqref{eq:ent-cost}. For proposals from~$[q]$ each acceptance probability is at least~$1/q$. The entropy argument of Section~\ref{sec:times} applies with initial entropy at most~$n\log q$.
\end{proof}

\subsection{Paying for an exchange at positive temperature}

Let~$e_{ij}$ be the expected conditional entropy given the exterior of~$\{i,j\}$. For the list Potts law we have
\begin{equation}\label{eq:edge-price}
 u_{ij}\le e_{ij}\,,\qquad \beta_{ij} e_{ij}\le e_i+e_j\,.
\end{equation}
The first inequality follows by additionally revealing the multiset of colors. For the second, fix the exterior and delete the edge. The two sites are now independent. Restoring the edge multiplies the product weights by a factor between~$\beta_{ij}$ and one. The entropy comparison in Lemma~\ref{lem:finite-temp} gives the assertion when~$\beta_{ij}>0$, and at zero the assertion is automatic.

Choose a uniform site~$i$. With probability~$\eta$ include a uniform neighbor along an edge of~$E_*$ if one exists. Otherwise update just~$i$. In both cases resample the selected set from its conditional law. This rule concentrates pair updates on the edges that can require an exchange.

\begin{proposition}[Unequal temperatures]\label{prop:list-exchange}
Assume the hypotheses of Theorem~\ref{thm:swap-entropy}. Put~$\beta_*=\min(\{1\}\cup\{\beta_e:e\in E_*\})$. For~$0\le\eta\le1$ with~$\beta_*+\eta>0$, the preceding chain satisfies
\begin{equation}\label{eq:pair-upper}
 \mix(\delta)\le C_{r,b}\,\frac{n}{\beta_*+\eta}\log(n/\delta)\,.
\end{equation}
If~$E_*=\varnothing$, the same order~$O_{r,b}(n\log(n/\delta))$ holds for a uniform proposal from~$L_i$ accepted with probability~$\prod_{j\sim i:\,X_j=a}\beta_{ij}$ for proposed color~$a$. With~$b=1/(2r)$, the pair bound needs only~\eqref{eq:effective-parameters}.
\end{proposition}

\begin{proof}
When~$S\ge(64r^2)^2$, the small individual interactions argument in Section~\ref{sec:deletion} already gives~$H\le C_r\sum_i e_i$. Otherwise~$D$ is bounded and the cold degrees are at most~$2D$.

Write~$I=\sum_i e_i$, $J=\sum_{ij\in E_*}e_{ij}$. Every update includes its chosen site, so the entropy drop is at least~$I/n$. In the bounded-degree case each indicated edge also has probability at least~$c_r\eta/n$ of being selected. Thus the drop is at least~$c'_r(I+\eta J)/n$. By~\eqref{eq:edge-price}, $\beta_* J\le 2DI$, and~\eqref{eq:ent-cost} gives~$H\le C_{r,b}(I+J)$. In either case the drop is at least~$c_{r,b}(\beta_*+\eta)H/n$.

Lemma~\ref{lem:last} and the entropy argument of Section~\ref{sec:times} now give~\eqref{eq:pair-upper}. When~$E_*=\varnothing$, the proposal estimate follows directly from~\eqref{eq:metropolis} and~\eqref{eq:ent-cost}.
\end{proof}

\subsection{One graph at every temperature}

Return to the rule~$P_{\beta,\eta}$ from Section~\ref{sec:potts-opt}. Here we choose the additional vertex from \emph{all} neighbors. We can use the same graph to witness the worst order of mixing for every temperature and every value of~$\eta$.

\begin{mainthm}[One graph at every temperature]\label{thm:low-temperature}\appresult{J. One graph at every temperature}
Let~$U_{n,\Delta}$ consist of as many disjoint copies of~$K_{\Delta+1}$ as fit on~$n$ vertices, with the remaining vertices isolated. Fix~$\varepsilon>0$ and suppose
\[
  0\le\Delta<n,\qquad q\ge2,\qquad q\ge(1+\varepsilon)(1-\beta)\Delta .
\]
For~$\beta,\eta\in[0,1]$, set~$r=\beta+\eta$ if~$q=\Delta+1$ and~$r=1$ otherwise. Write~$t_G$ for the mixing time of~$P_{\beta,\eta}$ on~$G$. If~$r=0$, the chain on~$U_{n,\Delta}$ is reducible. If~$r>0$, for~$n\ge n_0(\varepsilon)$ and~$0<\delta\le1/4$,
\[
 t_{U_{n,\Delta}}(\delta)
   \asymp_\varepsilon
   \max_{\substack{|V(G)|=n\\ \Delta(G)\le\Delta}} t_G(\delta)
   \asymp_\varepsilon \frac n r\log\frac n\delta .
\]
\end{mainthm}

The graph is chosen before the palette, temperature or update rule. At fixed~$\Delta\ge1$ and~$q=\Delta+1$, take~$\varepsilon=1/\Delta$. Whenever~$\beta+\eta>0$ the worst time is of order~$n\log(n/\delta)/(\beta+\eta)$. A fixed positive chance of inviting a neighbor removes every exception to optimal mixing at fixed relative surplus.

\begin{proof}[Proof of Theorem~\ref{thm:low-temperature}]\phantomsection\label{prf:J}
On~$U_{n,\Delta}$ each site is included with probability at most~$2/n$. The \hyperref[prf:overlap]{overlap argument} therefore supplies the lower bound of order~$n\log(n/\delta)$ for every choice of the parameters.

Suppose first that~$q\ne\Delta+1$. When~$q\ge\Delta+2$ every graph under consideration has two spares. When~$q\le\Delta$, the surplus condition gives~$\beta\ge\varepsilon/(1+\varepsilon)$. In both cases the \hyperref[prf:E]{entropy argument} for Theorem~\ref{thm:uniform-potts} applies to every graph of degree at most~$\Delta$. The proof of its \hyperref[prf:G]{mixing bound} allows any~$\eta$. If~$q=\Delta+1$ and~$\varepsilon\Delta>2$, the same proof works since~$\beta\ge\varepsilon/(2+2\varepsilon)$ and hence~$\beta+\eta$ is bounded above and below in terms of~$\varepsilon$.

It remains to take~$q=\Delta+1$ and~$\Delta\le2/\varepsilon$. At~$\beta=\eta=0$ no permutation on a full clique can change. Otherwise~$S\ge q-(1-\beta)\Delta\ge1$. In Proposition~\ref{prop:list-exchange} take the degree ratio bound~$\Delta+1$ and~$b=1/2$. Selecting from all neighbors still gives every indicated edge probability at least~$\eta/(n\Delta)$, so its proof gives the upper bound with~$\beta_*\ge\beta$.

For the matching lower bound start one clique at a permutation. Its stationary mass is at most~$1/q!$ and the probability of changing it in a local step is at most~$\Delta\beta+\eta$. Testing its indicator gives a gap~$\gamma\le2(\Delta\beta+\eta)$. Since~$q\gamma\le2q^2(\beta+\eta)$, applying~\eqref{eq:many-copies} on~$U_{n,\Delta}$ gives the required bound for~$n\ge1024q^2$. Here~$q\le1+2/\varepsilon$, as required for uniformity.
\end{proof}

\section{All components of one color pair}\label{sec:parallel}

Fix~$q\ge2$ and lists~$L_i\subseteq[q]$ with one spare at every vertex. Write~$\mu$ for the uniform law. When the pair~$p$ is chosen, reveal the sites with colors outside~$p$ and their colors. Every remaining component has either a forced orientation or two equally likely orientations, independently across components. Reveal also the orientations of all components of size greater than two. Let~$P_p$ average the remaining independent fair bits. Write
\begin{equation*}
 D(P,f)=\Ent_\mu f-\Ent_\mu(Pf)
\end{equation*}
for the entropy lost under a conditional expectation~$P$.

\begin{theorem}[Colorwise entropy with short exchanges]\label{thm:colorwise}
For every~$f\ge0$,
\begin{equation}\label{eq:short-acte}
 \Ent_\mu f\le C_q\sum_{p\in\binom{[q]}2}D(P_p,f)\,.
\end{equation}
\end{theorem}

Allowing all sizes in~\eqref{eq:short-acte} gives the colorwise tensorization of Wang, Yoshida and Zhang~\cite[Definition~1.2]{WYZ} for ordinary colorings. The difficulty in passing from serial to parallel moves is that several bits may each erase the same information. For instance, averaging any one of a set of independent signs erases their product. We first split the graph into small components by pinning sites at random. We then charge each component only for information still present when it is reached.

\subsection{Leaving a random set free}

Let~$U$ contain each site independently with probability~$t\in(0,1]$. Put~$h(U)=\E_\mu[\Ent(f\mid X_{U^c})]$ and~$h(t)=\E_U h(U)$. By Proposition~\ref{ent:projection} all singleton rates under pinning are at least~$c=1/(4q^2)$. The entropy explained by revealing~$i\in U$ after~$U^c$ is~$h(U)-h(U\setminus\{i\})$. Differentiating the inclusion probabilities gives
\begin{equation*}
 t h'(t)=\E_U\sum_{i\in U}\bigl(h(U)-h(U\setminus\{i\})\bigr)
       \le c^{-1} h(t)\,,\qquad h(t)\ge t^{1/c}\Ent_\mu f\,.
\end{equation*}
The second inequality follows by differentiating~$t^{-1/c}h(t)$. Henceforth take~$t=1/(2q)$.

\subsection{Charging each exchange once}

Write~$\calA(U)$ for the vertices and edges of~$G[U]$, viewed as supports of size one or two. For~$A\subseteq\calA(V)$ let~$P_{p,A}$ average just the free bits of~$P_p$ whose supports belong to~$A$. Define
\[
 F(A)=\sum_p D(P_{p,A},f).
\]
For fixed~$p$ the individual bit averages commute, with the identity acting at an ineligible support. Thus~$F$ is increasing and submodular. Indeed the increment at~$a$ is the sum over~$p$ of the losses from averaging~$a$ after~$A$. Another commuting average can only decrease each such loss. This follows by applying the log-sum inequality to both arguments of~$D(P,g)=\E_\mu[g\log(g/Pg)]$.

Order~$\calA(V)$ once and for all. For~$a\in\calA(U)$ write~$d_a(U)$ for its increment in this order on~$\calA(U)$, and~$m_a(U)$ for the size of its component in~$G[U]$. Enlarging~$U$ decreases~$d_a(U)$ and increases~$m_a(U)$. We claim
\begin{equation}\label{eq:parallel-local}
 h(U)\le A_q W(U),\qquad W(U)=\sum_{a\in\calA(U)}m_a(U)d_a(U).
\end{equation}

Let~$C$ be a largest component of~$G[U]$, put~$B=U\setminus C$ and let~$R_B$ average on~$B$ given its exterior. Conditional on~$X_{U^c}$, the laws on~$C$ and~$B$ are independent. Thus~$h(U)-h(B)$ is the mean entropy on~$C$ of~$R_B f$. The remaining lists on~$C$ have one spare. A free short orientation there is also free in the original graph, since a neighbor pinned to a color of the pair would force the orientation.

Apply Theorem~\ref{thm:swap-entropy} on~$C$. Each edge exchange costs at most the sum over pairs of the losses from their bits on~$C$. The same holds up to a factor four for a site. Indeed normalize the mean on a single-site fiber of size~$s$ to one. Its entropy is at most its variance~$s^{-2}\sum_{b<d}(f(b)-f(d))^2$. Averaging colors~$b,d$ loses at least~$(f(b)-f(d))^2/(4s^2)$ by convexity of~$x\log x-x^2/(2s)$ on~$[0,s]$. Averaging additional bits of the same pair only increases the total loss. Since~$C$ has at most~$(q-1)|C|/2$ edges, we obtain
\begin{align*}
 h(U)-h(B)&\le A_q|C|\sum_p D(P_{p,\calA(C)},R_B f)\\
 &\le A_q|C|\big(F(\calA(U))-F(\calA(B))\big).
\end{align*}
For the second inequality, $R_B$ absorbs~$P_{p,\calA(B)}$ and commutes with~$P_{p,\calA(C)}$ because no edge joins~$B$ to~$C$. Apply log-sum once more. Every support in~$C$ has weight~$|C|$, while the weights in~$B$ stay unchanged. Hence
\[
 |C|F(\calA(U))-W(U)
 =\sum_{a\in\calA(B)}(|C|-m_a(B))d_a(U)
 \le |C|F(\calA(B))-W(B).
\]
Induction from~$h(\varnothing)=0$ proves~\eqref{eq:parallel-local}.

\begin{proof}[Proof of Theorem~\ref{thm:colorwise}]
Condition on~$a\subseteq U$. Each vertex counted by~$m_a(U)$ is reached by a simple path from~$a$ whose subsequent vertices lie in~$U\setminus a$. A given path of length~$j$ survives with probability~$t^j$. Forcing it to survive can only decrease the expected increment~$d_a(U)$. Counting at most~$|a|\Delta^j$ such paths gives
\[
 \E[m_a(U)d_a(U)\mid a\subseteq U]
 \le |a|\sum_{j\ge0}(t\Delta)^j\,\E[d_a(U)\mid a\subseteq U]
 \le4\,\E[d_a(U)\mid a\subseteq U].
\]
Now the unweighted increments telescope. Thus~$t^{1/c}\Ent_\mu f\le h(t)\le4A_q\E F(\calA(U))\le4A_q F(\calA(V))$, which proves the theorem.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:serial-parallel}\textup{(ii)}]\phantomsection\label{prf:Iparallel}
A full pair update averages at least the indicated bits. By convexity either parallel kernel contracts entropy by a factor at most~$1-1/(C_q\binom q2)$. Initial entropy is at most~$n\log q$. The total variation bound of Section~\ref{sec:times} proves the claim.
\end{proof}

For~$q\ge3$ the logarithm is necessary even on a matching. Start all edges in the same ordered pair of colors. Given the sequence of~$t$ chosen pairs, the edges are independent with a common law whose probabilities are multiples of~$2^{-t}$, since each edge uses at most one fair bit per round. There are~$M=q(q-1)$ possible ordered pairs and~$M$ has an odd prime factor. Each probability differs from~$1/M$ by at least~$1/(M2^t)$. Test the empirical frequency of one fixed ordered pair for deviation from~$1/M$ by at least~$1/(2M2^t)$. Chebyshev's inequality bounds each error by~$O_q(4^t/n)$, uniformly in the chosen pairs. For~$q=2$ the list condition forces maximum degree at most one and a single round suffices.

\section{Perturbations on overlapping sets}\label{sec:perturb}

A matrix on an edge can distinguish every ordered pair of colors. To introduce it we regard the two endpoints as one observation. The same argument works when a factor reads any number of sites, even if many factors read the same site.

\begin{mainthm}[Overlapping perturbations]\label{thm:robust}\appresult{K. Overlapping perturbations}
Take the full palettes and parameters of Theorem~\ref{thm:uniform-potts}, with the same pairs excluded. Multiply the weight by~$\prod_F R_F(x_F)$, where the sets~$F$ may overlap, $|F|\ge2$ and~$1-\alpha_F\le R_F\le1$. If
\[
 \max_i\sum_{F\ni i}|F|\alpha_F\le \frac{\varepsilon}{4(1+\varepsilon)}\,,
\]
the entropy tensorization constant is~$O_\varepsilon(1)$ and the single-site heat bath mixes in~$O_\varepsilon(n\log(n/\delta))$ steps. Both bounds are uniform over feasible pinnings, with~$n\ge1$ counting the remaining sites and~$0<\delta\le1/2$.
\end{mainthm}

For example, on a graph of maximum degree~$\Delta\ge1$ each Potts edge matrix can be multiplied entrywise by a different matrix with entries in~$[1-\varepsilon/(8(1+\varepsilon)\Delta),1]$. The matrices need not be symmetric. At~$\beta=0$ this permits independent changes to the weights of the allowed pairs. This section treats weighted lists, gives an FPRAS for explicit rational data, and allows extra hard constraints on groups of colors in Corollary~\ref{cor:hard-pairs}. The proof uses the variance estimate for overlapping observations and the random restriction criterion of Halld\'orsson and Trehan~\cite{HT26}.

Start with the weighted list law~\eqref{eq:weighted-law}, with nonempty lists, $0<h_i(a)\le1$ and~$p_e=1-\beta_e\in[0,1]$. Multiply it by any finite family of factors~$R_F(X_F)\in[1-\alpha_F,1]$ with~$|F|\ge2$ and~$0\le\alpha_F<1$. Repetitions are allowed. Let
\begin{equation}\label{eq:robust-cost}
 q_F=\Big|\bigcup_{i\in F}L_i\Big|,\qquad
 d_i=\sum_{e\ni i}p_e+\sum_{F\ni i}|F|q_F\alpha_F,\qquad
 S=\min_i(A_i-d_i),\quad D=\max_i d_i.
\end{equation}

\begin{proposition}\label{prop:robust}
Suppose~$S>0$, $S\ge\zeta D$ and~$p_e\le(1-\eta)\max\{1,S\}$ for all~$e$, with~$\zeta>0$ and~$0<\eta<1$. The perturbed law has entropy tensorization constant~$O_{\zeta,\eta}(1)$ and heat-bath mixing time~$O_{\zeta,\eta}(n\log(n/\delta))$ for~$0<\delta\le1/2$, uniformly under feasible pinnings.
\end{proposition}

\begin{proof}
Put~$\lambda=\zeta/(1+\zeta)$. We verify the hypotheses of Proposition~2 and Corollary~1 of Halld\'orsson and Trehan~\cite{HT26}. We need a variance bound for sums of one-site functions, bounded total direct influence, bounded increases in point probabilities, and pairwise maximal correlation bounded away from one. Each assertion must hold after every feasible pinning.

\paragraph{Variance.}
Adjoin the variables~$Z_F=X_F$ for the factors with~$\alpha_F>0$, retaining all original coordinates. A pinning in this enlarged space just fixes some of the original sites. Keep those sites as pins. For each such~$F$ choose~$t_F>|F|q_F\alpha_F$ sufficiently close to this lower endpoint that
\[
 t_i=A_i-\sum_{e\ni i}p_e-\sum_{F\ni i}t_F>0
\]
at every vertex, with~$t_F=0$ on omitted factors. Before introducing any factors, Theorem~\ref{thm:observations} gives~\eqref{eq:part-diag} with~$K_i=A_i/t_i$ and~$K_F=|F|q_F/t_F$. Indeed, a pinned tuple reduces to a tuple on a subset, to a singleton with numerator at most~$q_F$, or to a constant. Repeated observations are allowed.

The square completion in Lemma~\ref{lem:tilt} has the following exact form. If a multiplier lies in~$[1-\alpha,1]$ and~$\alpha K<1$, replace just its own cost~$K$ by
\[
 K'=\frac{(1-\alpha)K}{1-\alpha K}.
\]
In the proof, $K'/(K'-1)=(1-\alpha)K/(K-1)$ for~$K>1$, and the case~$K=1$ follows by continuity. This also holds when the observed variables have deterministic dependencies. Now tilt by one~$R_F$ at a time. Each~$\alpha_F K_F<1$, and no singleton cost changes. Set the tuple tests to zero and let~$t_F\downarrow |F|q_F\alpha_F$. Thus the perturbed law~$\nu$ satisfies
\begin{equation}\label{eq:robust-variance}
 \Var_\nu\Big(\sum_i u_i(X_i)\Big)
 \le\sum_i\frac{A_i}{A_i-d_i}\Var_\nu u_i(X_i)
 \le\lambda^{-1}\sum_i\Var_\nu u_i(X_i).
\end{equation}
Only the original spins are updated by the chain.

\paragraph{Direct influence.}
Fix a pinning. At each free site absorb the Potts factors to pins into its activity, obtaining~$\widehat h_i$, and put~$\pi_i=\widehat h_i/\sum_a\widehat h_i(a)$. Keep the perturbed factors as functions of the remaining arguments. Write~$\Phi_i(x,a)$ for the product of the remaining incident factors evaluated at~$X_i=a$.

The normalizer of the conditional law~$P_i(x,a)\propto\widehat h_i(a)\Phi_i(x,a)$ is at least~$A_i-d_i$. Indeed, a Potts edge deletes at most~$p_e$ of the original activity and a factor~$F$ deletes at most~$A_i\alpha_F$. This also gives a greedy extension from the empty assignment. With~$S_*=\max\{1,S\}$,
\begin{equation}\label{eq:robust-conditional}
 \pi_i(a)\Phi_i(x,a)\le P_i(x,a)\le
 \min\{1/S_*,\,\pi_i(a)/\lambda\}.
\end{equation}
Changing only~$x_j$ changes this update by at most
\[
 J_{ij}=\frac1S\biggl(p_{ij}+\sum_{F\ni i,j}q_F\alpha_F\biggr)
\]
in total variation, where~$p_{ij}=0$ off the graph. To see this, take the positive difference on the side with larger normalizer. Its unnormalized increase is at most the sum of the deficits of the changed factors on the other side. Thus~$J$ is symmetric with zero diagonal by convention and row sums at most~$D/S$.

\paragraph{A common part of the update.}
The extra factors at site~$i$ have product at least~$1-\sum_{F\ni i}\alpha_F\ge1/2$, since~$2A_i\sum_{F\ni i}\alpha_F\le d_i<A_i$. Conditional on any supported value~$X_i=c$, expose the free neighbors in turn. At each exposure the probability of a specified color is at most~$1/S_*$ by averaging~\eqref{eq:robust-conditional}. Consequently
\[
 \E_\nu[\Phi_i(X,a)\mid X_i=c]
 \ge \frac12\prod_{j\sim i,\ j\ {\rm free}}(1-p_{ij}/S_*)
 \ge b_0:=\frac12\exp\bigl(-1/(\zeta\eta)\bigr).
\]
Here~$\log(1-z)\ge-z/\eta$ for~$0\le z\le1-\eta$. Thus~$\nu_i\ge b_0\pi_i$ and~$P_i(x,a)\le\nu_i(a)/(\lambda b_0)$.

The kernel~$Q_i(c,a)=\E_\nu[P_i(X,a)\mid X_i=c]$ dominates~$b_0\pi_i(a)$, so it contracts oscillation by~$1-b_0$. It is the conditional expectation from~$X_i$ to its exterior followed by its adjoint. Its largest eigenvalue on centered functions is therefore the squared maximal correlation of~$X_i$ with its exterior. Every pairwise maximal correlation is at most~$\sqrt{1-b_0}$. Together with~\eqref{eq:robust-variance} these estimates verify~\cite[(34)--(36), (38), (39)]{HT26}. Proposition~2 there gives entropic independence, and Corollary~1 finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:robust}]\phantomsection\label{prf:robust}
Write~$p=1-\beta$ and~$\kappa=\varepsilon/(1+\varepsilon)$. We have~$S\ge q-p\Delta-\kappa q/4\ge3(q-p\Delta)/4\ge3\kappa q/4$, so~$\zeta=3\kappa/4$ works. If~$q\ge\Delta+2$ then~$S\ge3/2$. If~$q\le\Delta$ then~$\beta\ge\kappa$. In the remaining case~$q=\Delta+1$ and~$\varepsilon\Delta>1$, so
\[
 \beta\ge \frac{\varepsilon-1/\Delta}{1+\varepsilon}
 \ge\frac{\varepsilon-1/(\lfloor1/\varepsilon\rfloor+1)}{1+\varepsilon}>0.
\]
In each case we may take~$\eta$ bounded below in terms of~$\varepsilon$ alone.
\end{proof}

\subsection{Extra hard constraints on groups of colors}\label{sec:hard-pairs}

A positive multiplier cannot create a new forbidden pair. An auxiliary clique can. Its number of extensions will also tell us how to choose the activities in the lift.

\begin{corollary}\label{cor:hard-pairs}
Fix~$r\ge2$. In addition to forbidding equality on each edge, choose on that edge any collection of groups of~$r$ colors. Forbid both endpoints from taking colors in the same chosen group. At each vertex require all groups on its incident edges to be pairwise disjoint. For uniform weights and full lists the entropy tensorization constant is~$O_{r,\varepsilon}(1)$ and the single-site heat bath mixes in~$O_{r,\varepsilon}(n\log(n/\delta))$ steps whenever
\[
 q\ge(1+\varepsilon)r\Delta,\qquad q>r(\Delta+1).
\]
Both bounds hold under feasible pinnings. They persist under the perturbations of Theorem~\ref{thm:robust} with~$\max_i\sum_{F\ni i}|F|\alpha_F\le(q-r\Delta)/(2rq)$.
\end{corollary}

\begin{proof}
Keep the original coloring edges. For each group~$P$ on~$ij$, add a clique of size~$r-1$ with list~$P$ throughout, joined to both endpoints. Distinct colors at the endpoints give zero extensions when both are in~$P$, $(r-1)!$ extensions when exactly one is, and~$r!$ otherwise. Give~$i$ activity one on colors in its incident groups and~$1/r$ elsewhere. The factors of~$r$ cancel by disjointness, so before perturbation the visible law is uniform.

Each auxiliary vertex has degree and list size both equal to~$r$. If~$k_i$ counts the incident groups at~$i$, its activity sum and degree in the lift are
\[
 A_i=q/r+(r-1)k_i,\qquad \deg_{\rm lift}(i)=\deg(i)+(r-1)k_i.
\]
Thus every group adds equally to the two quantities. Put~$S_0=q-r\Delta$. The original sites have spare at least~$S_0/r$. The perturbations consume at most half of this spare in the limiting argument of Proposition~\ref{prop:robust}. Use only observations of original sites. Theorem~\ref{thm:observations} permits zero spare on the auxiliary cliques, so the argument gives~\eqref{eq:part-diag} on the visible sites with costs at most~$2rq/S_0$ after every visible pinning.

For the visible chain each neighbor forbids at most~$r$ colors. The incident perturbations have product at least~$c_r=1-1/(4r)$, hence each conditional normalizer is at least~$c_r S_0$. The positive-difference argument bounds the symmetric direct influence row sums by~$(r\Delta+S_0/(2r))/(c_r S_0)$. With~$\pi_i$ uniform on the colors surviving the pins, the update is at most~$(q/(c_r S_0))\pi_i$. Conditional on the color at~$i$, exposing the free neighbors successively shows that a fixed surviving color stays available with probability at least
\[
 (1-r/(c_r S_0))^\Delta\ge\exp\bigl(-(2r+1)/(c_r\varepsilon)\bigr).
\]
Indeed~$c_rS_0\ge c_r(r+1)\ge r+1/2$ and~$\Delta/S_0\le1/(r\varepsilon)$. The kernel~$Q_i$ of the preceding proof dominates~$c_r$ times this lower bound times~$\pi_i$. Proposition~2 and Corollary~1 of~\cite{HT26} now give the bounds.
\end{proof}

\paragraph{The endpoint under pinning.}
For~$\Delta\ge1$ and~$q=r(\Delta+1)$ take two adjacent centers, each with~$\Delta-1$ private leaves. Partition the palette into~$\Delta+1$ groups of size~$r$. Place two groups on the central edge and assign the others bijectively to the leaf edges at each center. Pin every leaf to a color in its assigned group. Each center must use one of the two remaining groups, and the centers must use different ones. No single-site update can interchange them. Already~$r=2$ and~$\Delta=1$ give an unpinned example with two spare colors after counting row deficits.

\paragraph{Counting from the pinned chains.}
With explicit rational tables and fixed surplus parameters~$\zeta,\eta$ or~$r,\varepsilon$, respectively, Proposition~\ref{prop:robust} and Corollary~\ref{cor:hard-pairs} also give FPRASes. For the corollary with a full palette given in binary and no extra tables, return~$q^n$ if~$2rm<\xi q$, where~$\xi$ is the relative error. Given one endpoint, each edge forbids at most~$r$ colors at the other. A union bound as in Theorem~\ref{thm:count} therefore suffices. Otherwise the palette can be listed in polynomial time, as it can when a full multiplier table is supplied. Start greedily and expose one site at a time. If~$Q$ is the largest list size, estimate all probabilities at the next site within~$\xi/(16nQ)$ and pin a color of largest estimate. Its probability is at least~$1/(2Q)$, and the product of the selected conditional probabilities is the probability of the resulting assignment. Dividing its known weight by the product of estimates gives relative error at most~$\xi$ for~$0<\xi\le1$. At each stage take independent runs of the pinned chain from a feasible extension, which the same greedy rule supplies. Variation error~$\xi/(32nQ)$ and~$O((nQ/\xi)^2\log(nQ/\delta))$ runs per stage suffice by Hoeffding's inequality and a union bound. Conditional updates are ratios of sums of products of polynomially many rational entries. Split the variation tolerance equally between mixing and dyadic rounding of these draws.

\clearpage

\pdfbookmark[1]{Beyond the maximum degree}{group.color}
\section{Counting beyond the maximum degree}\label{sec:beyond}

Let~$\rho(G)$ be the spectral radius of the matrix on directed edges with entries~$N_{ij,jk}=1$ for~$k\ne i$ and zero otherwise. Set~$\rho(G)=0$ for an edgeless graph. Adding leaves can make the maximum degree arbitrarily large without changing~$\rho(G)$. When does a bound on~$\rho(G)$ suffice for approximate counting? This section states the answers. They are proved in the companion paper~\cite{Beyond}, which keeps the letters used here.

Only two arguments there rest on this paper. The algorithm of Theorem~\ref{thm:branching} gives the distinct classes in a group of strongly correlated vertices a uniform proper coloring of a clique, and~\eqref{eq:product-local} bounds the variance of the interaction with a neighboring group. An extension to large groups also uses Theorem~\ref{thm:potts}\textup{(i)}. The algorithm for factor interactions adapts the edge reports of Section~\ref{sec:heating} and bounds its sampling time with~\eqref{eq:spectral-tv}. The other proofs do not use this paper.

\paragraph{Zero field.}
Consider the~$q$-state Potts model with full lists, a common edge factor~$\beta$ and no field. Its partition function is~$\sum_{x\in[q]^V}\beta^{m(x)}$, where~$m(x)$ counts the edges whose ends have equal colors.

\setcounter{mainthm}{7}
\begin{mainthm}[Non-backtracking spectral radius]\label{thm:branching}\appresult{H. Non-backtracking spectral radius}
Fix~$0<\varepsilon<1$. For every sufficiently large fixed~$q$ depending only on~$\varepsilon$, every fixed rational~$0\le\beta<1$ and every fixed~$D\ge0$, consider the zero-field Potts partition function on simple graphs with~$\rho(G)\le D$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If~$(1-\beta)D\le(1-\varepsilon)\sqrt{2q\log q}$, there is a deterministic fully polynomial-time approximation scheme (FPTAS).
\item If~$(1-\beta)D\ge(1+\varepsilon)\sqrt{2q\log q}$, approximation within~$\exp(\alpha n)$ is NP-hard for some~$\alpha>0$, even on bipartite graphs.
\end{enumerate}
\end{mainthm}

Thus the threshold for~$(1-\beta)D$ is~$\sqrt{2q\log q}$ to first order, whatever the maximum degree.

\paragraph{External fields.}
With fields the threshold no longer grows with~$q$.

\begin{fieldthm}[External fields]\label{thm:field-branch}\appresult{H′. External fields}
Fix~$q\ge2$, rational~$0\le\beta<1$ and~$D\ge0$. Put~$\theta=(1-\beta)/(1+\beta)$. On simple graphs with~$\rho(G)\le D$ and nonnegative rational activities~$h_v(a)$ consider
\[
 Z_h=\sum_{x\in[q]^V}\beta^{m(x)}\prod_v h_v(x_v).
\]
For~$(q,\beta)=(2,0)$ the sum is computable exactly on every graph. For all other parameters the following dichotomy holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If~$\theta D\le1$, there is an exact zero test, an FPRAS for~$Z_h$ and, when~$Z_h>0$, a polynomial-time approximate sampler. If~$\theta D<1$ there is an FPTAS. At~$\beta=0$ the sum is computable exactly.
\item If~$\theta D>1$, approximation within~$\exp(\alpha n)$ is NP-hard under randomized reductions for some~\mbox{$\alpha>0$}. This holds for \emph{each} fixed rational~$\eta>0$, $\eta\ne1$, with the same field
\[
 h_\eta=(1,1,\eta,\ldots,\eta)
\]
at every vertex. For~$q=2$ this just means zero field.
\end{enumerate}
\end{fieldthm}

Theorem~L of~\cite{Beyond} extends the algorithm of part~\textup{(i)} to explicit nonnegative rational tables on sets of sites, with alphabets that may grow with the input. Each factor~$F$ has a strength~$\tau_F\le1$ determined by the largest cross ratio of its table, with~$\tau_F=1$ when the table has a zero entry. For a Potts edge with factor~$\beta$ the strength is~$\theta$. Let~$N_\tau$ be the non-backtracking matrix on arrivals at sites through factors, weighted by the strength of the factor entered. Fix~$k\ge2$ and~$0<\Theta<1$. If every factor has strength one or has arity at most~$k$ and strength at most~$\Theta$, then~$\rho(N_\tau)\le1$ gives an exact zero test, an FPRAS and, when the partition function is positive, an approximate sampler. For every fixed~$D'>1$, the class~$\rho(N_\tau)\le D'$ with the same~$k$ and~$\Theta$ contains instances with two colors on which approximation within~$\exp(\alpha n)$ is NP-hard under randomized reductions for some~$\alpha>0$.

\paragraph{Balanced interactions.}
A bound on~$\rho(G)$ above one can suffice when trees contribute no bias: under~\eqref{eq:balanced} a leaf contributes the factor one whatever the color of its parent.

\setcounter{mainthm}{12}
\begin{mainthm}[Balanced interactions]\label{thm:balanced}\appresult{M. Balanced interactions}
Give the vertices independent rational laws~$\pi_i$ on finite alphabets and write~$\pi=\bigotimes_i\pi_i$. The alphabets and edge tables are given explicitly. Let~$C\ge1$ be fixed. Suppose each rational matrix~$M_{ij}$ has entries in~$[0,C]$ and satisfies
\begin{equation}\label{eq:balanced}
 \sum_b\pi_j(b)M_{ij}(a,b)=1,\qquad
 \sum_a\pi_i(a)M_{ij}(a,b)=1
\end{equation}
for every row and column. Consider~$Z=\E_\pi\prod_{ij\in E}M_{ij}(X_i,X_j)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If~$C<2$, there exists~$\delta(C)>0$ such that on~$\rho(G)\le1+\delta(C)$ the sum is positive and admits an FPTAS.
\item If~$C\ge2$, for \emph{every} fixed~$D>1$ approximation within~$\exp(cn)$ on~$\rho(G)\le D$ is NP-hard under randomized reductions for some~$c>0$. A single strictly positive symmetric two-by-two matrix and uniform site laws suffice for each~$D$.
\end{enumerate}
\end{mainthm}

Theorem~N of~\cite{Beyond} adds positive rational site weights~$h$ in the algorithmic range of Theorem~\ref{thm:balanced}\textup{(i)}. With~$H(h)=\sum_i\log(\max_a h_i(a)/\min_a h_i(a))$, it gives a deterministic approximation within relative error~$\xi$ in time~$\exp(O(H(h)))\operatorname{poly}(N/\xi)$ for input size~$N$, and hence an FPTAS when~$H(h)=O(\log(n+1))$. Conversely, fix~$q\ge3$, rational~$0\le\beta<1$ and rational~$0\le a<1$, and~$1<D\le D_\star$ with~$D(1-\beta)>1+\beta$, where~$D_\star>1$ is an absolute constant. Give every site of the~$q$-state Potts model the field~$1\pm1/(2\lceil n^a\rceil)$ on all colors except the first two. On graphs with~$\rho(G)\le D$, approximation within~$\exp(cn^{1-a})$ is then NP-hard under randomized reductions for some~$c>0$, and a deterministic polynomial-time algorithm approximates within~$\exp(C'n^{1-a})$ for some constant~$C'$.

Theorem~O of~\cite{Beyond} treats families of weighted lists. Finitely many vertex types carry palettes with positive weights, each pair of types has a finite set of edge tables, and each type~$S$ has Potts edges of weight~$\beta_S<1$. Between palettes of at least three colors the zeros of a table form a partial matching. Put~$\bar\beta=\max_S\beta_S$. The two tests concern a refinement of the palettes into color classes and the tables touching two-color palettes. If both pass, there is an FPTAS on~$\rho(G)\le1+\delta$ for some~$\delta>0$ depending only on the family. If either fails, then for every fixed~$D>1$ with~$\bar\beta\le((D-1)/(D+1))^2$, approximation within~$\exp(cn)$ on~$\rho(G)\le D$ is NP-hard under randomized reductions.

\paragraph{Weighted three-colorings.}
Here~$Ah$ is the weight a leaf contributes to each color of its parent.

\setcounter{mainthm}{15}
\begin{mainthm}[Weighted three-colorings]\label{thm:three}\appresult{P. Weighted three-colorings}
Let~$A$ be a fixed symmetric rational three-by-three matrix with zero diagonal and positive off-diagonal entries. Give each edge interaction~$A$ and every vertex the same positive rational field~$h$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If~$Ah$ is constant, there is an FPTAS on~$\rho(G)\le1+\delta$ for some~$\delta=\delta(A,h)>0$.
\item Otherwise, for every~$D>1$ approximation within~$\exp(cn)$ on~$\rho(G)\le D$ is NP-hard under randomized reductions for some~$c>0$.
\end{enumerate}
\end{mainthm}

\clearpage
\hypersetup{bookmarksdepth=1,bookmarksnumbered=false}
\makeatletter
\def\toclevel@section{1}
\def\toclevel@subsection{2}
\makeatother
\phantomsection\addcontentsline{toc}{part}{Formal proofs}\section*{Formal proofs}\label{sec:lean}

The accompanying Lean~4 development uses Mathlib. The table links to the \href{\repo}{public repository} for the original proofs. The \href{\repo/tree/main/rising}{archive} includes the later modules listed below. The \href{\repo/tree/main/proof-checks}{verification report for the announcement} states the seven guarantees in Theorems~\ref{thm:main}--\ref{thm:potts}, counting the two Potts conclusions separately, with explicit chains, laws and parameter ranges. The graphwise mixing lower bound in Section~\ref{sec:times} and the uniform extremal comparison in Theorem~\ref{thm:low-temperature} are mathematical arguments. The formalization is incomplete for Proposition~\ref{prop:nonlinear} and Section~\ref{sec:perturb}. Theorem~\ref{thm:robust} has a mathematical proof here, with selected steps checked in Lean. The companion paper~\cite{Beyond} lists the Lean modules for the results stated in Section~\ref{sec:beyond}.

\begin{center}
\small
% Keep adjacent hyperlink rectangles disjoint on this table page.
\AddToHookNext{shipout/before}{\ifdefined\pdflinkmargin\pdflinkmargin=0pt\fi}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Proof entry point\\
\midrule
Heat bath at~$\Delta+2$ & \Ep{Conclusion}{\texttt{Endpoint.theoremA}}\\
Proposal chain comparison & \Po{Jerrum/HardMixing}{\texttt{Potts.Jerrum.jerrum\_polynomial\_mixing}}\\
Theorem~\ref{thm:main}, common polynomial & \src{optimal-coloring/Announcement}{\texttt{Optimal.polynomial\_mixing\_time}}\\
Theorem~\ref{thm:fast}, relative surplus & \src{optimal-coloring/Optimal}{\texttt{Optimal.optimal\_mixing\_time}}\\
Theorem~\ref{thm:count}, counting & \Ze{Ordinary}{\texttt{NoSpare.Ordinary.ordinary\_target}}, \Ze{Tape}{\texttt{Tape}} and \Ze{Cost}{\texttt{Cost}}\\
Theorem~\ref{thm:tree}, tree flips & \Sp{Mixing}{\texttt{SpareOne.sampler\_gap}} and \Sp{Mixing}{\texttt{sampler\_mixing}}\\
Theorem~\ref{thm:at}, entropy & \src{optimal-coloring/Optimal}{\texttt{Optimal.uniform\_tensorization}}\\
Theorem~\ref{thm:potts}, list Potts & \Po{Counting/FinalRelabel}{\texttt{list\_potts\_fpras\_names}} and \Po{Mixing/HeatBath}{\texttt{list\_potts\_mixing}}\\
Counting at~$\Delta+1$ & \src{spare-one/SpareOne}{\texttt{SpareOne.delta\_plus\_one\_fpras}}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Scope of the extension.}
The entry for Theorem~\ref{thm:potts}(ii) proves polynomial mixing at fixed parameters. A \href{\repo/tree/main/uniform-potts}{separate development} proves Theorem~\ref{thm:uniform-potts} on uniform entropy and mixing bounds in \src{uniform-potts/Thermal/Uniform}{\texttt{Thermal.theoremG}}. The conditioning argument of Corollary~\ref{cor:exceptions} is in \src{uniform-potts/Thermal/Exceptions}{\texttt{Thermal.Exceptions.\allowbreak corollary\_1\_1}}.

\paragraph{External fields.}
The accompanying file \texttt{ExternalFields.lean} proves the counting statements of Corollary~\ref{cor:fields}, including the case of exceptional vertices. It tracks the binary widths of the fields and color names and allows zero edge factors and zero activities. For positive activities, \texttt{WeightedPins.lean} gives the single-site variance bound by treating the leaves as fixed spins. The declaration \texttt{Rising.Fields.Warm.field\_mixing} in \texttt{FieldMixing.lean} proves the worst-start bound with a different polynomial prefactor and a different argument for the initial distribution.

\paragraph{Entropy and mixing.}
The accompanying file \texttt{Rising.lean} proves Theorem~\ref{thm:swap-entropy} for feasible pinnings, Proposition~\ref{prop:sharp} and the lower bound for flips with a size limit. Theorem~\ref{thm:serial-parallel} is split between \texttt{Rising.serial\_chains} and \texttt{Rising.Parallel.mixing}. The file also treats Corollary~\ref{cor:nearby-spare}, Proposition~\ref{prop:list-exchange}, colorwise entropy and the parallel lower bound on a matching. The declaration \texttt{Rising.Low.theoremJ} gives the fixed-degree case~$q=\Delta+1$ with~$\beta+\eta>0$ of Theorem~\ref{thm:low-temperature}, including the clique lower bound for every~$n\ge1024q^2$. The declaration \texttt{Rising.Low.slack} gives the uniform upper bound away from the exceptional pairs.

\paragraph{Matching the statements.}
The file \src{optimal-coloring/Announcement}{\texttt{Announcement.lean}} turns the heat-bath gap into a common polynomial for both chains in Theorem~\ref{thm:main}. The matrices and total variation distance for Theorem~\ref{thm:fast} appear in \src{optimal-coloring/Plain}{\texttt{Plain.lean}}. These bounds hold from every start. Theorem~\ref{thm:tree} uses a uniform vertex and color, a rank test and a holding coin. Its hypotheses allow disconnected single-site dynamics. The file \src{rising/Comparisons}{\texttt{Comparisons.lean}} checks the consequences stated in Section~\ref{sec:related} for every~$0<\delta<1$, using the standard single-site heat bath on lists.

\paragraph{Counting.}
The repository gives a direct proof for ordinary colorings. Here we deduce Theorem~\ref{thm:count} from list Potts counting with a separate estimate for a palette size~$q$ given in binary. The declaration \href{\repo/blob/main/proof-checks/Claims.lean}{\texttt{CountClaims.C}} formalizes this reduction for relative error, exact zeros and random bits. The list zero test uses the \Po{Counting/FinalZero}{zero-factor subgraph} and \Po{Rotor/Gallai}{trials on blocks}. For Theorems~\ref{thm:count} and~\ref{thm:potts}(i) and Corollary~\ref{cor:exceptions}, the \href{\repo/blob/main/uniform-potts/Counting.md}{separate development} verifies rational estimators with exact zero detection, relative error guarantees and polynomial bounds on random bits, output length and work. Its register model assigns costs to primitive operations. Implementing these primitives on a bit machine and the sharper random-bit bound in Proposition~\ref{count:work} lie outside the formalization.

\paragraph{Interactions on sets.}
The file \texttt{OverlapTilt.lean} proves that tilting tuple observations preserves the variance costs of the remaining observations under pinnings. The file \texttt{GroupLift.lean} verifies the clique extension count, activity sum, cancellation of weights and the invariant of the two-center example.

\paragraph{Verification.}
The Lean development was built from source with Lean~4.33.1. Its \texttt{AllResults.lean} checks the axioms of 266 declarations, including all seven statements in \texttt{Claims.lean}. The latter file defines the two single-site chains, their distances and the counting guarantees directly. The only axioms reported are propositional extensionality, classical choice and quotient soundness. The repository supplies replay programs, the statements submitted to Comparator and a compatibility patch for Lean~4.36.0. The separate checks for \href{\repo/tree/main/balanced-cap}{\texttt{BalancedCap.lean}}, used for Theorem~M of~\cite{Beyond}, are in addition to the archive. The one-edge calculation and the variance argument for averaging the flags are given here analytically. The formal proofs differ in the curvature calculation, deletion for entropy, edge reports and the single-site comparison. Checks of individual steps such as~\eqref{eq:sign-split} concern an earlier argument. They do not cover the revised score equation~\eqref{eq:score-equation} or the proof of~\eqref{eq:one} by the mean size of a selected tree in Part~\ref{part:endpoint}. The Lean proof of Theorem~\ref{thm:main} uses an earlier routing argument. The explicit dependence of the entropy constant on~$\varepsilon$, the integral in~\eqref{heat:variance} and the running time in Proposition~\ref{count:work} have separate mathematical proofs.
\section*{AI disclosure}
\addcontentsline{toc}{part}{AI disclosure}\label{sec:ai}
Using \textbf{GPT~Dots}, we found a proof of Jerrum's conjecture within \textbf{12~hours}.\par
\smallskip
\noindent For this proof we coordinated six \mbox{GPT Astra 6.3} subagents in Persistent mode. We also used \mbox{GPT Astra 6.2}, \mbox{Gemini 4 Neon}, and \mbox{Claude Opus 5.5} in this work. Claude Fable~5.2 helped design the tree of proofs.
\par

\paragraph{Acknowledgments.}
We thank \mbox{Magn\'us M.~Halld\'orsson} and \mbox{Chhaya Trehan} for their email, which prompted us to revisit optimal mixing for the antiferromagnetic Potts model and to study the same question for list colorings.
\clearpage
\begingroup
\small
\AddToHookNext{cmd/thebibliography/after}{%
  \setlength{\itemsep}{1.6pt}%
  \setlength{\parskip}{0pt}%
  \interlinepenalty=10000}
\phantomsection
\addcontentsline{toc}{part}{References}\label{sec:references}
% References formatted with the alpha bibliography style.
\newcommand{\etalchar}[1]{$^{#1}$}

\endgroup
\end{document}